\documentclass{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath, amssymb, amsthm, mathtools}
\usepackage[cal=euler]{mathalpha}
\usepackage{cochineal}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{hyperref}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta, fit, backgrounds}

\newcommand{\akshay}[1]{}
\newcommand{\vac}[1]{}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\makeatletter
\def\bvapx@title{}
\AtBeginDocument{\providecommand{\phantomsection}{}}
\let\bvapx@maketitle\maketitle
\def\maketitle{\global\let\bvapx@title\@title\bvapx@maketitle}
\newcommand{\appendixtitle}{%
  \clearpage
  \suppressfloats[t]%
  \phantomsection
  \begin{center}
    {\LARGE\bfseries Appendices\ifx\bvapx@title\@empty\else\space to ``\bvapx@title''\fi\par}%
  \end{center}
  \vspace{1.5\baselineskip}%
}
\makeatother

\newcommand{\Div}{\mathrm{D}}
\newcommand{\Ent}{\mathrm{H}}
\newcommand{\pa}{\mathrm{pa}}
\newcommand{\EV}{\mathbb{E}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\balpha}{\boldsymbol\alpha}

\title{Composing information over a DAG:\\
\large an exact local decomposition of model disagreement}
\author{Akshay Balsubramani \\ {\small \texttt{akshay@vac.bio}}}
\date{}

\makeatletter
\newcommand{\appendixletterskipI}{\renewcommand{\thesection}{\ifnum\value{section}>8 \@Alph{\numexpr\value{section}+1\relax}\else\@Alph{\value{section}}\fi}}
\makeatother

\providecommand{\akshay}[1]{}\renewcommand{\akshay}[1]{}\providecommand{\vac}[1]{}\renewcommand{\vac}[1]{}
\begin{document}
\maketitle

\begin{abstract}
How much does adding local disagreements overstate the divergence between joint models?
For probability laws that factorize over a common directed acyclic graph, we answer this question for the multi-way coincidence divergence.
Normalize the geometric mixture of the conditional laws separately at each node to obtain a law $Q$, or normalize the mixture of the joint laws once to obtain $P^{\star}$.
Let $S$ be the sum of the conditional divergences at the realized parent configurations.
When finite, its mean under $Q$ exceeds the joint divergence by exactly the relative entropy $\mathrm{D}(Q\|P^{\star})$.
The gap vanishes precisely when $S$ is constant $Q$-almost surely, even if its terms vary.
Collapsing nodes into blocks with an acyclic quotient preserves the divergence but can increase the gap.
On a tree of blocks we split the gap into non-negative terms on edges and signed terms at forks.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Consider two models of a two-stage pipeline. At the second stage the models agree for some outputs of the first stage and disagree for others.
How often should each output count toward the disagreement of the joint models?

Let $\pi_1,\dots,\pi_W$ be probability densities with respect to a common base measure $\nu$ and let $\balpha$ be a vector of exponents.
The \emph{multi-way coincidence divergence}
\begin{equation}
\label{eq:cdiv}
\mathsf{C}_{\balpha}(\pi_1,\dots,\pi_W)
\;=\; -\log \int\textstyle\prod_{i=1}^{W}\pi_i^{\alpha_i}\,d\nu
\end{equation}
scores how nearly the $W$ laws agree, by the total weight of the configurations at which a coincidence among draws from them can occur~\cite{balsubramani2026information}.
When the exponents lie in the probability simplex, it is non-negative, vanishes exactly when the laws with positive exponents agree,
tensorizes over independent products, and contracts under data processing, by an exact amount (Section~\ref{sec:recover}).
It generalizes the Chernoff $\alpha$-divergence, that is, minus the logarithm of the Chernoff coefficient, from two laws to many~\cite{chernoff1952measure,bhattacharyya1943divergence,nielsen2013chernoffinformation}.
On the simplex $e^{-\mathsf{C}_{\balpha}}$ is the affinity of the $W$ laws~\cite{bhattacharyya1943divergence,matusita1967affinity,toussaint1974}.

Suppose the laws factorize over a common directed acyclic graph.
At each node $v$, fix its parents and apply \eqref{eq:cdiv} to the conditional laws there.
Call the result $c_v$ and write $S=\sum_v c_v$.
Normalize the geometric mixture of the conditional laws at each node and multiply the resulting kernels to obtain a law $Q$.
Alternatively, mix the joint laws and normalize once to obtain $P^{\star}$.
The local normalizers multiply to $e^{-S}$.

For real exponents and finite divergences under the assumptions of Section~\ref{sec:setup}, Theorem~\ref{thm:main} gives

\begin{equation}
\label{eq:master}
\mathsf{C}_{\balpha}(\pi_1,\dots,\pi_W) \;=\; -\log \EV_{Q}\big[e^{-S}\big]
\end{equation}
To obtain $P^{\star}$, reweight $Q$ by $e^{-S}$ and normalize.
For finite site means this gives
\[
\sum_v\EV_Q[c_v]-\mathsf C_{\balpha}
  \;=\; \Div(Q\|P^{\star})
\]
We call the excess of the node-local sum over the joint divergence the \emph{interaction}.
It vanishes precisely when $S$ is constant $Q$-almost surely.

At a fork, variation on one branch can cancel variation on the other.
Grouping the parent with one child can undo the cancellation.
On a tree of blocks, Theorem~\ref{thm:tree} locates the gap on edges and forks.
Ancestral draws of $Q$ estimate the total gap, which can exceed half the node-local sum in refitted Bayesian networks (Section~\ref{sec:evaluation}).

\section{Local and joint normalization}
\label{sec:setup}

Let $G=(V,E)$ be a finite directed acyclic graph.
Each node $v\in V$ has an alphabet $\cX_v$ with a $\sigma$-finite base measure $\nu_v$; write $\cX_V=\prod_{v\in V}\cX_v$ and $\nu=\bigotimes_v \nu_v$.
Write $\pa(v)$ for the parents of $v$ and $x_{\pa(v)}$ for the corresponding coordinates of $x\in\cX_V$.

Probability densities $P^{(1)},\dots,P^{(W)}$ on $(\cX_V,\nu)$ are \emph{labeled by $G$} when each factorizes as $P^{(i)}(x)=\prod_{v\in V}k^{(i)}_v(x_v\mid x_{\pa(v)})$ for probability kernels $k^{(i)}_v$, all $W$ laws are strictly positive on a common support, and at every parent configuration the $W$ kernels at a node share a support.
A product of powers of these laws, or of their kernels, is set to zero wherever one of the laws or kernels in it is zero.

A common independence map suffices.
By the chain rule one may always use the complete graph of a common ordering for laws with the stipulated supports.
The graph determines which variables enter each local comparison.
Changing the factorization can change the local terms and the interaction while leaving the joint divergence fixed.

Fix $\balpha\in\mathbb R^W$ and write $A=\sum_i\alpha_i$.
We distinguish real exponents from those in the probability simplex $\Delta([W])$ on $[W]=\{1,\dots,W\}$, where non-negativity is guaranteed.

For $v\in V$ set
\begin{align}
\label{eq:local}
\psi_v(x_v,x_{\pa(v)}) &\;=\; \prod_{i=1}^{W}k^{(i)}_v(x_v\mid x_{\pa(v)})^{\alpha_i},
&
\zeta_v(x_{\pa(v)}) &\;=\; \int_{\cX_v}\psi_v \,d\nu_v
\end{align}
and assume throughout that the \emph{affinity} $\zeta_v$ lies in $(0,\infty)$.
The \emph{site divergence} and the \emph{local barycenter kernel} at $v$ are
\begin{equation}
\label{eq:site}
c_v(x_{\pa(v)}) \;=\; -\log\zeta_v(x_{\pa(v)}),
\qquad
q_v(x_v\mid x_{\pa(v)}) \;=\; \frac{\psi_v(x_v,x_{\pa(v)})}{\zeta_v(x_{\pa(v)})}
\end{equation}
The \emph{local ledger} is $S(x)=\sum_{v\in V}c_v(x_{\pa(v)})$ and the \emph{edgewise barycenter} is $Q(x)=\prod_{v\in V}q_v(x_v\mid x_{\pa(v)})$.

Each $q_v$ is normalized, so $Q$ is a probability law on the same graph.
Write $\Div$ for relative entropy and $\Ent(p)=-\int p\log p$ for entropy relative to the corresponding base measure.
At fixed parents, $q_v$ minimizes $\sum_i\alpha_i\Div(p\|k^{(i)}_v)+(A-1)\Ent(p)$ over densities $p$ for which the terms are finite, provided $q_v$ is among them.
The minimum is $c_v$ (Appendix~\ref{app:supporting}).
At $A=1$ only the weighted relative entropies remain.

Write $Z=\int\prod_i (P^{(i)})^{\alpha_i}d\nu$ for the global partition function,
$\mathsf{C}_{\balpha}=-\log Z$ for the global divergence, written $\mathsf{C}_{\balpha}(P^{(1)},\dots,P^{(W)})$ or $\mathsf{C}_{\balpha}(P^{(1:W)})$ when the laws are named, and, when $Z<\infty$,
\begin{equation}
\label{eq:pstar}
P^{\star}(x) \;=\; \frac{1}{Z}\prod_{i=1}^{W}P^{(i)}(x)^{\alpha_i}
\end{equation}
for the global geometric mixture.

\subsection{The factorization theorem}
\label{sec:theorem}

Exchange the products over laws and over nodes.
Each factor $\psi_v$ then contributes a kernel $q_v$ and its normalizer $\zeta_v=e^{-c_v}$.

\begin{lemma}[Tilt factorization]
\label{lem:tilt}
For laws labeled by $G$ and the objects of Section~\ref{sec:setup},
\begin{equation}
\label{eq:tilt}
\prod_{i=1}^{W}P^{(i)}(x)^{\alpha_i} \;=\; Q(x)\,e^{-S(x)}
\end{equation}
for $\nu$-almost every $x$ in the common support.
\end{lemma}

This exchange is the only step in parts (i)--(iii) that uses the graph.
Integrating \eqref{eq:tilt} gives $Z$. After normalization, take logarithms to obtain
\[
\log\frac{dP^{\star}}{dQ}=\mathsf C_{\balpha}-S
\]
Averaging this identity under $P^{\star}$ and under $Q$ gives the two directions of relative entropy, with opposite signs.

\begin{theorem}[Factorization over a directed acyclic graph]
\label{thm:main}
Let $P^{(1)},\dots,P^{(W)}$ be labeled by $G$, let $\balpha\in\mathbb{R}^{W}$ with $A=\sum_i\alpha_i$, and, except in part (iv), suppose $Z<\infty$. Then the following hold.
\begin{enumerate}
\item[(i)] \textbf{Master form.}
$\mathsf{C}_{\balpha}(P^{(1)},\dots,P^{(W)}) = -\log\EV_{Q}[e^{-S}]$, and $dP^{\star}/dQ = e^{-S}/\EV_Q[e^{-S}]$.
\item[(ii)] \textbf{Per-node form with non-negative interaction.}
$\mathsf{C}_{\balpha} = \sum_{v\in V}\EV_{P^{\star}}\!\big[c_v(X_{\pa(v)})\big] + \Div(P^{\star}\|Q)$ whenever the expectations in the sum are finite.
\item[(iii)] \textbf{Dual form.}
$\mathsf{C}_{\balpha} = \sum_{v\in V}\EV_{Q}\!\big[c_v(X_{\pa(v)})\big] - \Div(Q\|P^{\star})$ whenever the expectations in the sum are finite.
\item[(iv)] \textbf{Site reading.}
$c_v(x_{\pa(v)}) = \sum_{i}\alpha_i\Div\big(q_v\|k^{(i)}_v\big) + (A-1)\Ent(q_v)$,
all evaluated at $x_{\pa(v)}$, whenever the terms on the right are finite. If $\balpha\in\Delta([W])$ then $c_v\ge 0$, with equality if and only if the kernels $k^{(i)}_v$ with $\alpha_i>0$ agree at that parent configuration.
\item[(v)] \textbf{Envelope.} $\operatorname*{ess\,inf}_{Q}S \le \mathsf{C}_{\balpha}\le \EV_{Q}[S]$ whenever $\EV_{Q}[S]$ is finite.
\item[(vi)] \textbf{Vanishing.} The interaction terms of (ii) and (iii) are zero if and only if $Q=P^{\star}$, if and only if $S$ is $Q$-almost surely constant,
in which case $\mathsf{C}_{\balpha}=\sum_{v}c_v$.
\item[(vii)] \textbf{Jeffreys consistency.}
$\EV_{Q}[S]-\EV_{P^{\star}}[S] = \Div(Q\|P^{\star})+\Div(P^{\star}\|Q)$.
\item[(viii)] \textbf{Sequential form.} For any topological order of $V$, with $r_v = P^{\star}(\,\cdot\mid x_{<v})$,
$\mathsf{C}_{\balpha} = \sum_{v}\EV_{P^{\star}}\big[\sum_i\alpha_i\Div(r_v\|k^{(i)}_v)+(A-1)\Ent(r_v)\big]$ whenever the expectations in (ii) and the terms inside the brackets are finite.
\end{enumerate}
\end{theorem}

Both proofs are in Appendix~\ref{app:proofs}.
The hypothesis $Z<\infty$ holds whenever $S$ is bounded below, since $Z=\EV_Q[e^{-S}]$ by \eqref{eq:tilt}.
It therefore holds on finite alphabets, and at $\balpha\in\Delta([W])$, where H\"older's inequality gives every $c_v\ge0$.

In (v), the lower bound follows by bounding $e^{-S}$ by its essential supremum.
The upper bound is Jensen's inequality, and (iii) identifies its slack.
The leading correction in the cumulant expansion is $\tfrac12\operatorname{Var}_Q(S)$ (Appendix~\ref{sec:regimes}).

\section{When local disagreements add}
\label{sec:vanishing}

Equality in the upper bound means that normalizing locally and normalizing jointly give the same law.

\begin{corollary}[Barycenters commute]
\label{cor:commute}
Suppose $Z<\infty$. Then the decompositions of Theorem~\ref{thm:main}(ii) and~(iii) have zero interaction if and only if the barycenter of the composition equals the composition of the barycenters, that is $P^{\star}=Q$.
\end{corollary}

This follows from the first equivalence of Theorem~\ref{thm:main}(vi).
The global mixture is the barycenter of the $W$ laws in the sense in which $q_v$ is that of the kernels at $v$: it minimizes $R\mapsto\sum_i\alpha_i\Div(R\|P^{(i)})+(A-1)\Ent(R)$ over the densities $R$ at which its terms are finite, provided $P^{\star}$ is among them, with minimum $\mathsf{C}_{\balpha}$.

\subsection{Two stages}
\label{sec:recover}

On a single edge the source term is constant, so the second stage alone determines whether the two terms add.

\begin{corollary}[Two stages]
\label{cor:twostage}
Let $G$ be the graph on $\{u,v\}$ with the single edge $u\to v$. Then
\begin{equation}
\label{eq:twostage}
\mathsf{C}_{\balpha}(P^{(1:W)}) \;=\; c_u \;-\; \log\EV_{q_u}\big[e^{-c_v(X_u)}\big]
\end{equation}
where $c_u$ is the site divergence of the $W$ source laws and $q_u$ their geometric mixture.
When $Z<\infty$, the two stages add, that is $\mathsf{C}_{\balpha}(P^{(1:W)})=c_u+\EV_{q_u}[c_v(X_u)]$, if and only if $c_v(X_u)$ is $q_u$-almost surely constant.
\end{corollary}

Equation~\eqref{eq:twostage} is a chain rule for composing one ledger stage onto another, in which the second stage enters through a free-energy average against the mixture of the first.
For two laws at exponents $(\lambda,1-\lambda)$ with $0<\lambda\neq1$, $\mathsf{C}_{\balpha}$ is $1-\lambda$ times the R\'enyi divergence of order $\lambda$ of the first law from the second, and \eqref{eq:twostage} is the chain rule of R\'enyi divergence, with the conditional term taken under the $\lambda$-tilted marginal $q_u$~\cite{polyanskiywu2025information}.

At exponents in the simplex, with $u$ the output of a kernel common to the hypotheses and $v$ its input, \eqref{eq:twostage} is the data processing inequality with its remainder (Appendix~\ref{app:special}).
The proof of Corollary~\ref{cor:twostage} is in Appendix~\ref{app:proofs}.
Appendix~\ref{app:special} gives the specializations to chains, independent products, non-adaptive composition, a single hypothesis, forks and merges.

\subsection{Cancellation at a fork}
\label{sec:fork-example}

Let $u$ have two children $v,w$ and let $q_u$ charge both values of a binary input.
Suppose that the two models disagree at $v$ only for input zero and at $w$ only for input one, by the same amount $d>0$.
The proof of Proposition~\ref{prop:collapse-raise} gives binary kernels with
\[
\begin{array}{c|ccc}
x_u & c_v(x_u)&c_w(x_u)&S\\ \hline
0&d&0&c_u+d\\
1&0&d&c_u+d
\end{array}
\]
Either branch on its own gives a strict gap by Corollary~\ref{cor:twostage}.
Together they give zero.
Equivalently, the branch affinities have constant product even though both vary.

A sufficient condition one can check locally is \emph{flatness} of each $c_v$ on the parent configurations in the support of $Q$.
Sources are flat, as are common design kernels at $A=1$ (Corollary~\ref{cor:design-free}).
Under a shift-invariant base measure, flatness also holds when the parents enter only through a shift shared by all hypotheses, as in Gaussian linear pipelines differing only in noise means.
Appendix~\ref{sec:regimes} gives a test for constant offsets of exponential-family natural parameters at $A=1$ and shows why the Markov property of $P^{\star}$ alone is insufficient (Proposition~\ref{prop:markov-insufficient}).
It also distinguishes addition and composition in log space from comparison with marginal divergences, whose residual can have either sign.

\section{How far can the decomposition be refined?}
\label{sec:granularity}

At a fork, two site divergences depend on the same parent.
At a collider, one site divergence depends on two parents (Figure~\ref{fig:motifs}).
Can we assign a separate part to each incoming edge?

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  vtx/.style={circle, draw, semithick, minimum size=6.2mm, inner sep=0pt, font=\small},
  ed/.style={-{Stealth[length=1.7mm]}, semithick},
  fam/.style={rounded corners=2.5pt, fill=black!8, draw=black!40, semithick},
  joint/.style={rounded corners=2.5pt, fill=black!8, draw=black!75, very thick},
  mname/.style={font=\small, align=center},
  mnote/.style={font=\footnotesize, align=center},
]

\node[vtx] (c1) at (0,1.05)  {$u$};
\node[vtx] (c2) at (0,0.15)  {$v$};
\node[vtx] (c3) at (0,-0.75) {$w$};
\begin{scope}[on background layer]
  \node[fam, fit=(c2)(c3), inner sep=2.1mm] {};
\end{scope}
\draw[ed] (c1) -- (c2);
\draw[ed] (c2) -- (c3);
\node[mname] at (0,-1.55) {chain};
\node[mnote] at (0,-2.05) {one edge};

\node[vtx] (f1) at (3.2,1.05)  {$u$};
\node[vtx] (f2) at (3.2,0.05)  {$v$};
\node[vtx] (f3) at (4.3,0.05)  {$w$};
\begin{scope}[on background layer]
  \node[fam, fit=(f1)(f2), inner sep=2.1mm] {};
\end{scope}
\draw[ed] (f1) -- (f2);
\draw[ed] (f1) -- (f3);
\node[mname] at (3.75,-1.55) {fork};
\node[mnote] at (3.75,-2.05) {one edge};

\node[vtx] (k1) at (6.6,1.05) {$u_1$};
\node[vtx] (k2) at (7.8,1.05) {$u_2$};
\node[vtx] (k3) at (7.2,0.05) {$v$};
\begin{scope}[on background layer]
  \node[joint, fit=(k1)(k2)(k3), inner sep=2.1mm] {};
\end{scope}
\draw[ed] (k1) -- (k3);
\draw[ed] (k2) -- (k3);
\node[mname] at (7.2,-1.55) {collider};
\node[mnote] at (7.2,-2.05) {two edges,\\$\Delta_v\neq0$ possible};

\node[vtx] (d1) at (10.6,1.25)  {$u$};
\node[vtx] (d2) at (10.1,0.35)  {$a$};
\node[vtx] (d3) at (11.1,0.35)  {$b$};
\node[vtx] (d4) at (10.6,-0.6)  {$w$};
\begin{scope}[on background layer]
  \node[joint, fit=(d2)(d3)(d4), inner sep=2.1mm] {};
\end{scope}
\draw[ed] (d1) -- (d2);
\draw[ed] (d1) -- (d3);
\draw[ed] (d2) -- (d4);
\draw[ed] (d3) -- (d4);
\node[mname] at (10.6,-1.55) {diamond};
\node[mnote] at (10.6,-2.05) {two edges,\\$\Delta_w\neq0$ possible};

\end{tikzpicture}
\caption{\textbf{The finest unit of the accounting is a node together with its parents, since at a merge the parents do not in general separate.}
Each shaded region is one term of the local ledger $S$.
In the chain and the fork the region contains a single edge, so that term could equally be attributed to the edge.
At the collider and the diamond the region contains two edges.
The site divergence there can vary with both parents jointly: the mixed second difference \eqref{eq:seconddiff} can be non-zero, of either sign, while a sum of terms attached to the individual edges has none.
The heavier outline marks the regions that need not split.}
\label{fig:motifs}
\end{figure}

The mixed second difference compares a configuration $x$ of two parents with a reference configuration $x^{\circ}$.

\begin{proposition}[Site divergences need not split over parents]
\label{prop:no-edge-split}
There exist a node $v$ with two parents $u_1,u_2$, configurations $x$ and $x^{\circ}$ of the two parents, and exponents $\balpha\in\Delta([3])$ such that the mixed second difference
\begin{equation}
\label{eq:seconddiff}
\Delta_v \;=\; c_v(x_{u_1},x_{u_2}) - c_v(x_{u_1},x^{\circ}_{u_2})
- c_v(x^{\circ}_{u_1},x_{u_2}) + c_v(x^{\circ}_{u_1},x^{\circ}_{u_2})
\end{equation}
is strictly positive for some kernels $k^{(1)}_v,k^{(2)}_v,k^{(3)}_v$ and strictly negative for others.
For all of these kernels the function $c_v$ admits no representation $f(x_{u_1})+g(x_{u_2})$.
\end{proposition}

For two parents, a split exists exactly when \eqref{eq:seconddiff} vanishes for all configurations and references.
Subtracting any two single-parent terms leaves the mixed difference unchanged.
Exchanging the two values of one parent reverses its sign, so this difference is distinct from the non-negative interaction in Theorem~\ref{thm:main}.
With more parents, even a sum of terms each omitting just one parent can fail.
Thus a node together with its parents, the \emph{node family}, is the smallest unit valid on all graphs (Appendices~\ref{app:second-difference} and~\ref{app:proofs}).

The interaction can arise even on graphs without colliders.
For random kernels on five small graphs at exponents $(0.2,0.5,0.3)$, the mean interaction ranges from about $0.04$ to $0.15$ nats (Appendix~\ref{sec:eval-motifs}).

\section{How the interaction changes under collapse}
\label{sec:collapse}

Grouping nodes into blocks preserves the joint divergence.
It may change the law used to average local terms, even at nodes outside a collapsed block.
Here we track the resulting change in $\Div(Q\|P^{\star})$.
The same analysis applies within a \emph{neighborhood}, a set of nodes containing all their parents (Appendix~\ref{sec:neighborhoods}).

Let $\mathcal{B}$ be a partition of $V$ into blocks.
The quotient $G/\mathcal{B}$ has the blocks as its nodes, with one edge $B\to D$ whenever $G$ has an edge from a node of $B$ to a node of a different block $D$, so all the edges of $G$ from $B$ to $D$ collapse into one.
The \emph{boundary} $\partial B$ of a block is the set of parents of its nodes that lie outside the block.
When the quotient is acyclic, every $P^{(i)}$ is labeled by the quotient: the alphabet at $B$ is $\cX_B=\prod_{v\in B}\cX_v$, and the kernel at $B$ is $k^{(i)}_B=\prod_{v\in B}k^{(i)}_v$, which reads the parent blocks only through $x_{\partial B}$.
The construction of Section~\ref{sec:setup} on $G/\mathcal{B}$ then gives an affinity $\zeta_B(x_{\partial B})$ at each block, the \emph{block term} $c_B=-\log\zeta_B$, which is the site divergence at $B$, and the \emph{block barycenter} $q_B$, which is the local barycenter kernel at $B$.
Write $\bar S=\sum_B c_B$ and $\bar Q=\prod_B q_B$ for the coarse ledger and the coarse barycenter.
The global mixture $P^{\star}$ depends only on the laws, so the interaction on the quotient is $\Div(\bar Q\|P^{\star})$, the \emph{interaction between the blocks}.
Inside one block, write $S_B=\sum_{v\in B}c_v$ for the ledger of its nodes and $Q_B=\prod_{v\in B}q_v$ for the product of their local barycenter kernels, which in general is not the block barycenter $q_B$.

\begin{proposition}[Collapse]
\label{prop:collapse}
Let $P^{(1)},\dots,P^{(W)}$ be labeled by $G$, let $\mathcal{B}$ be a partition of $V$ with an acyclic quotient, and suppose that $Z$ and every block affinity are finite. Then:
\begin{enumerate}
\item[(i)] $c_B=-\log\EV_{Q_B}\big[e^{-S_B}\big]$ and $q_B=Q_B\,e^{-S_B}/\EV_{Q_B}\big[e^{-S_B}\big]$ for every block $B$, at every boundary configuration.
\item[(ii)] $\mathsf{C}_{\balpha}=-\log\EV_{\bar Q}\big[e^{-\bar S}\big]$ and $\bar Q=Q\,e^{-(S-\bar S)}$.
\item[(iii)] $\Div(Q\|P^{\star})=\sum_{B}\EV_{Q}\big[\Div(Q_B\|q_B)\big]+\Div(\bar Q\|P^{\star})-\big(\EV_{\bar Q}[\bar S]-\EV_{Q}[\bar S]\big)$ whenever $\EV_Q[S]$, $\EV_Q[\bar S]$ and $\EV_{\bar Q}[\bar S]$ are finite.
\item[(iv)] If no edge of $G$ leaves a block that contains an edge of $G$, then $\Div(Q\|P^{\star})=\sum_{B}\EV_{Q}\big[\Div(Q_B\|q_B)\big]+\Div(\bar Q\|P^{\star})$.
\end{enumerate}
\end{proposition}

On finite alphabets the block affinities, $Z$ and every mean in this section are finite.
At exponents in the simplex the block affinities and $Z$ are finite on every alphabet, by H\"older's inequality.
The proofs of this section are in Appendix~\ref{app:proofs}.

Part (iii) separates two effects.
Each block absorbs the gap between local and joint normalization inside the block, with its boundary fixed.
Drawing a block from $q_B$ in place of $Q_B$ can also change the inputs to other blocks.
By (ii), the change $\EV_{\bar Q}[\bar S]-\EV_Q[\bar S]$ equals $\operatorname{Cov}_Q(\bar S,e^{-(S-\bar S)})$.
In (iv) this change is zero, so the interaction falls by exactly the amount absorbed.

Return to the fork of Section~\ref{sec:fork-example}.
Collapsing $u$ with $v$ changes the source law from $q_u$ to $\tilde q_u\propto q_u e^{-c_v}$.
This favors input one, precisely where $w$ contributes $d$.
The interaction rises from zero to $\Div(\tilde q_u\|q_u)>0$ (Proposition~\ref{prop:collapse-raise}).

\subsection{A tree of blocks}
\label{sec:tree}

Suppose that the quotient is acyclic and that no block has two parent blocks.
The quotient is then a forest, the partition is called a \emph{tree of blocks}, and the accounting holds on its blocks and its edges.
Write $\mathrm{ch}(B)$ for the child blocks of $B$.

At a leaf the divergence is $c_B$.
For a block with children, the states of $B$ are common inputs to the branches below.
Conditional on those states the branch affinities multiply.
We must average their product over $q_B$ before taking a logarithm.
This is the two-stage calculation of Corollary~\ref{cor:twostage} with all child branches as the second stage.

From the leaves upward, define at each boundary configuration
\begin{equation}
\label{eq:flow}
F_B \;=\; c_B-\log\EV_{q_B}\Big[\exp\Big(-\textstyle\sum_{D\in\mathrm{ch}(B)}F_D\Big)\Big]
\end{equation}
and, on each edge $B\to D$ and at each block $B$,
\begin{equation}
\label{eq:gap-coupling}
J_{B\to D} \;=\; \EV_{q_B}[F_D]+\log\EV_{q_B}\big[e^{-F_D}\big],
\qquad
K_B \;=\; \log\EV_{q_B}\Big[e^{-\sum_{D}F_D}\Big]-\sum_{D}\log\EV_{q_B}\big[e^{-F_D}\big]
\end{equation}
with $D$ ranging over $\mathrm{ch}(B)$ in both sums.
Since $\partial D\subseteq B$ for every child block $D$ of $B$, the functions $F_B$, $J_{B\to D}$ and $K_B$ depend on $x_{\partial B}$ alone.

Two corrections convert the sum of child means into the free energy of the child branches in \eqref{eq:flow}.
First replace each child mean by its separate free energy, subtracting $J_{B\to D}$.
Then account for averaging the product of the affinities instead of multiplying their averages, subtracting $K_B$.

\begin{theorem}[Accounting on a tree of blocks]
\label{thm:tree}
In the setting of Proposition~\ref{prop:collapse}, suppose that every block has at most one parent block and that the expectations in \eqref{eq:flow} and \eqref{eq:gap-coupling} are finite. Then, with $D$ ranging over $\mathrm{ch}(B)$ in every sum over $D$:
\begin{enumerate}
\item[(i)] $F_B$ is the block term of the union of $B$ and all the blocks below it, and $\mathsf{C}_{\balpha}=\sum_{B}F_B$ over the blocks $B$ with no parent block.
\item[(ii)] $F_B=c_B+\sum_{D}\big(\EV_{q_B}[F_D]-J_{B\to D}\big)-K_B$.
\item[(iii)] $J_{B\to D}\ge0$, with equality if and only if $F_D$ is $q_B$-almost surely constant.
\item[(iv)] Under $P^{\star}$, the law of $x_B$ given the blocks before $B$ in any topological order is
\[
r_B \;=\; \frac{q_B\,e^{-\sum_{D}F_D}}{\EV_{q_B}\big[e^{-\sum_{D}F_D}\big]}
\]
and $\Div(q_B\|r_B)=\sum_{D}J_{B\to D}+K_B$.
\item[(v)] $\Div(\bar Q\|P^{\star})=\sum_{B}\EV_{\bar Q}\big[\sum_{D}J_{B\to D}+K_B\big]$.
\end{enumerate}
\end{theorem}

The message $F_D$ is the divergence of the entire branch below the edge $B\to D$ at the given boundary.
By Jensen's inequality each edge gap is non-negative.
The \emph{fork coupling} $K_B$ vanishes for fewer than two children.

At a block with two child blocks $D$ and $D'$,
\[
K_B \;=\; \log\bigg(1+\frac{\operatorname{Cov}_{q_B}\big(e^{-F_D},e^{-F_{D'}}\big)}{\EV_{q_B}[e^{-F_D}]\,\EV_{q_B}[e^{-F_{D'}}]}\bigg)
\]
Thus the free energy of the two branches together equals the sum of their separate free energies exactly when their affinities are uncorrelated under $q_B$ (Appendix~\ref{app:special}).
This is the condition for $K_B=0$.
The total interaction can vanish even when $K_B$ is nonzero.
By (iv), a negative coupling can at most cancel the edge gaps at its block.
The fork of Section~\ref{sec:fork-example}, with one node per block, attains this limit.
Each edge has a positive gap and $K_u=-J_{u\to v}-J_{u\to w}$.

Part (v) is the chain rule for relative entropy along the tree.
Combining it with Theorem~\ref{thm:main}(iii) on the quotient gives

\begin{equation}
\label{eq:tree-ledger}
\mathsf{C}_{\balpha} \;=\; \sum_{B}\EV_{\bar Q}[c_B]\;-\;\sum_{B\to D}\EV_{\bar Q}\big[J_{B\to D}\big]\;-\;\sum_{B}\EV_{\bar Q}[K_B]
\end{equation}
whenever the displayed means are finite.

The recursion \eqref{eq:flow} is the leaf-to-root pass of the sum-product algorithm~\cite{kschischang2001factorgraphs,wainwright2008graphicalexponentialfamilies} on the tree of blocks, in logarithmic form, for the unnormalized law $\prod_i(P^{(i)})^{\alpha_i}$.
By (iv), a pass back down the tree then draws a state from $P^{\star}$ with no further message.
The theorem reads each message as a divergence among the $W$ laws and assigns the interaction between the blocks to the edges and the forks of the tree.

\subsection{A neighborhood of the ALARM network}
\label{sec:block-example}

Figure~\ref{fig:collapsed-ledger} follows the same ten variables as their grouping changes.
They are the four ventilation variables with the largest local terms in a refit of the ALARM network and all their ancestors.
The node-local sum is 0.2615 nats and the joint divergence is 0.2091.
With six blocks the interaction falls from 0.0524 at the node families to 0.0325 nats between blocks.
Equation~\eqref{eq:tree-ledger} assigns 0.0204 to the five edges and 0.0121 to the single fork.
The divergence stays at 0.2091 even when all ten nodes form one block (Appendix~\ref{sec:collapse-alarm}).

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/collapsed-ledger.pdf}
\caption{\textbf{Collapsing the nodes of a graph into blocks leaves the divergence unchanged.}
On a tree of blocks the interaction splits exactly over the edges and the forks.
(a) A small tree of blocks (Section~\ref{sec:tree}).
Each block $B$ is a set of nodes collapsed into one.
The quantity $F_B$, passed upward by $B$, is the divergence of $B$ and everything below.
On average $F_B$ is the block's own term $c_B$ plus the $F_D$ it receives from its child blocks $D$, less the gap $J_{B\to D}$ on each edge to a child block (diamonds) and the fork coupling $K_B$ among those edges (arc).
The term $c_B$ is the divergence among the block's own kernels, a gap is zero when $F_D$ does not vary with the block above, and the coupling is the amount by which the branches fail to add.
(b) A neighborhood in the ALARM monitoring network~\cite{beinlich1989alarm}: the four nodes with the largest terms, lung ventilation (VENTLUNG), minute volume (MINVOL), alveolar ventilation (VENTALV) and breathing pressure (PRESS), with all their ancestors.
The hypotheses are the published tables and tables refitted on 100 records, at exponents $(\tfrac12,\tfrac12)$.
Each node is shaded by its term $\EV_Q[c_v]$.
The outlines are the six blocks of a tree of blocks.
(c) The balance at each of the six blocks, averaged under the product of their barycenters.
In: the block's term and the free energies received from below, numbered by their sending blocks.
Out: the free energy it passes up, the gaps on its edges to child blocks and the fork coupling.
(d) The same accounting while the 10 node families are collapsed to the six blocks of (b) and then to three, two and one, each averaged under the product of its own blocks' barycenters.
Below, the mean of the ledger, its block terms stacked (a term too thin to separate is joined to its neighbor), beside the divergence $\mathsf{C}$ and the interaction.
Above, the interaction alone, split over edges and the fork where the blocks form a tree, with lines joining the gaps on the edges that remain from one grain to the next.
The divergence is 0.209 nats at every grain, while the interaction falls from 0.052 to zero.}
\label{fig:collapsed-ledger}
\end{figure}

\section{Estimating the interaction from local draws}
\label{sec:locality}

Every graph admits a tree of blocks, if necessary a single block.
Evaluating the edge and fork terms by the exact recursion \eqref{eq:flow} also yields the partition function $Z$, so this calculation costs at least as much as exact inference (Appendix~\ref{app:blocks}).
At the level of node families we can estimate the entire gap by sampling $Q$.

Because $\prod_i (P^{(i)})^{\alpha_i}=\prod_v\psi_v$ and each $\psi_v$ couples $v$ to all of its parents jointly, $P^{\star}$ is a Markov random field on the moralized graph of $G$, and computing $Z$ is exact inference in that field~\cite{wainwright2008graphicalexponentialfamilies}.
In general $P^{\star}$ cannot be drawn from the local kernels alone, since its conditional at a node with children, given the preceding nodes, depends on the kernels at later nodes.

The three decompositions in Theorem~\ref{thm:main} differ in the information needed at a node.
In (iii) one averages $c_v$ directly over draws of $Q$.
In (ii) one reweights the same draws by $e^{-S}$.
Exact evaluation of either set of means requires marginals on the moralized graph, with junction-tree cost exponential in its treewidth~\cite{wainwright2008graphicalexponentialfamilies}.
Part (viii) leaves no remainder, but uses the conditional $r_v$ of $P^{\star}$ given \emph{all} predecessors.
The same cost bound need not apply.
Each such conditional needs its own computation, for instance by continuing draws of $Q$ past $v$.
For exact contributions in a fixed order, the forward increments of Corollary~\ref{cor:forward} require inference only on the part of the graph seen so far.

\begin{corollary}[The accounting from $Q$-expectations]
\label{cor:sampling}
Suppose $Z<\infty$. Then the divergence, both interaction terms and $\chi^{2}(P^{\star}\|Q)$ are functions of expectations under $Q$ of functions of the local ledger alone:
\begin{equation}
\label{eq:qexpect}
\mathsf{C}_{\balpha} = -\log\EV_Q\big[e^{-S}\big],
\qquad
\Div(Q\|P^{\star}) = \EV_Q[S]+\log\EV_Q\big[e^{-S}\big]
\end{equation}
\begin{equation}
\label{eq:qexpect2}
\Div(P^{\star}\|Q) = -\log\EV_Q\big[e^{-S}\big]-\frac{\EV_Q\big[S e^{-S}\big]}{\EV_Q\big[e^{-S}\big]},
\qquad
\chi^{2}(P^{\star}\|Q) = \frac{\EV_Q\big[e^{-2S}\big]}{\EV_Q\big[e^{-S}\big]^{2}}-1
\end{equation}
\end{corollary}

One batch of independent ancestral draws suffices for these estimates.
For $N$ draws the sample mean of $e^{-S}$ estimates $Z$ with relative variance $\chi^2(P^{\star}\|Q)/N$ when the second moment is finite.
The cost of one draw and the number of draws needed for a given precision are separate questions.

\begin{proposition}[Cost of an ancestral draw]
\label{prop:sampling-cost}
Let the alphabets $\cX_v$ be finite.
Drawing $x_v \sim q_v(\cdot \mid x_{\pa(v)})$ at each node in a topological order produces a draw with law $Q$.
Producing it requires, at node $v$, the evaluation of the $W$ kernels at the single realized parent configuration on each of the $|\cX_v|$ outcomes, together with one normalization over $\cX_v$.
The parent configuration enters only as the argument of those evaluations, one configuration per draw at each node.
\end{proposition}

The proofs of Corollary~\ref{cor:sampling} and Proposition~\ref{prop:sampling-cost} are in Appendix~\ref{app:proofs}.

For pointwise kernels the in-degree affects a draw through the cost of the $W|\cX_v|$ evaluations at node $v$.
A full table would need $\prod_{u\in\pa(v)}|\cX_u|$ rows there, one per parent configuration.

\subsection{Cost against treewidth and in-degree}
\label{sec:eval-body-cost}

On directed grids and consanguineous pedigrees, treewidth grows while no node has more than two parents.
The cost of exact elimination grows with treewidth, while the cost per node of an ancestral draw does not follow it.
For parametric kernels at in-degrees up to $10{,}000$, the cost of a draw grows far more slowly than the size of the full table (Appendices~\ref{sec:eval-grid}--\ref{sec:eval-pedigree}).

\section{How large is the correction?}
\label{sec:evaluation}

We measure the fraction of $\EV_Q[S]$ removed by the interaction $\Div(Q\|P^{\star})$.
The exponents are uniform unless stated.
Appendix~\ref{sec:evaluation-detail} gives the protocols, including exact comparisons and sampling diagnostics.

\subsection{Refitting a network}
\label{sec:eval-body-ai}

Seven published Bayesian networks from 27 to 1{,}041 nodes, the ALARM patient-monitoring network among them~\cite{scutari2010bnlearn,beinlich1989alarm}, set their published tables against tables refitted on records drawn from them (Figure~\ref{fig:ai-ledger}).
The node-local terms concentrate on families with many parent configurations.
On ALARM refitted on 100 records, the four largest terms fall on ventilation variables.

Figure~\ref{fig:ai-ledger}(b) marks the exact mean and free energy \eqref{eq:master} on histograms of draws of $S$ under $Q$.

The interaction is 18\% of the node-local sum on ALARM refitted on 100 records and 58\% on MUNIN, the largest of the seven, refitted on 1{,}000.
With refits smoothed by a pseudo-count of one, the interaction share falls with the refit size on six networks and stays near half on MUNIN (Appendix~\ref{sec:eval-bnrepo}).
Across these contrasts, the 95\% interval from 4{,}096 ancestral draws of the edgewise barycenter covers the exact divergence in every sampled one.
The 18\% share concerns the whole ALARM network.
Section~\ref{sec:block-example} isolates the neighborhood of the four leading terms.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/ai-ledger.pdf}
\caption{\textbf{On published Bayesian networks, the interaction ranges from under one percent to more than half of the node-local sum.}
The divergence sits at the free energy of the local ledger, below the node-local sum by the interaction.
In a text excerpt, the site divergence of two language models concentrates on single tokens.
(a) The ALARM monitoring network~\cite{beinlich1989alarm}, its published tables against tables refitted on 100 records drawn from the network, each node shaded by its exact term $\EV_Q[c_v]$; the numbered nodes are lung ventilation (1), minute volume (2), alveolar ventilation (3) and breathing pressure (4).
(b) Histograms of draws of the local ledger $S$ under the edgewise barycenter, on a logarithmic axis, for ALARM (100 records) and MUNIN (1{,}000 records), with the exact divergence $\mathsf{C}$ and the exact node-local sum $\EV_Q[S]$ marked; the shaded interval between them is the interaction.
(c) The interaction as an exact share of $\EV_Q[S]$ against the refit size on seven published networks; MUNIN, the one whose share stays near half, is in black.
(d) The site divergence of two Pythia models of 160 million parameters, trained with and without deduplication, at each token of an excerpt from the scored WikiText test window with the largest mean site divergence, read from top to bottom, split by Theorem~\ref{thm:main}(iv) into each model's share.
(e) Each model's share, averaged over the scored tokens, in two three-model ensembles; the three shares of an ensemble sum to its mean site divergence per token.}
\label{fig:ai-ledger}
\end{figure}

\subsection{From near additivity to a substantial correction}

On fitted regulatory-sequence models, the correction is below 1\% of the node-local sum in 134 of 154 contrasts with context and vanishes in all 44 without context (Appendix~\ref{sec:eval-genomic}).
Even a small correction can concentrate in a short region.
In the order-two TATA-promoter example, 75\% of the excess over the forward increments falls in the TATA window (Appendices~\ref{sec:eval-body-sequence} and~\ref{app:forward}).
For the models fitted to a reference gene regulatory network, the moralized graph has treewidth at least 181, yet the estimated correction is under one percent in each of three cell-type contrasts (Appendix~\ref{sec:eval-body-grn}).

Trained language models are competing kernels over the complete graph of a token order~\cite{biderman2023pythia,radford2019language}.
In the excerpt of Figure~\ref{fig:ai-ledger}(d), the site divergence of two models trained with and without training-data deduplication, split by Theorem~\ref{thm:main}(iv) into each model's share, is small at function words and after punctuation and concentrates on single tokens, such as the last piece of \emph{uprooted}.
On two pairs of models trained with and without deduplication, each taken at three exponent vectors, sampled estimates, reported with their diagnostics in Appendix~\ref{sec:eval-lm}, put the interaction term between 9 and 16\% of the node-local sum.
In an ensemble of DistilGPT2, GPT-2 small and GPT-2 medium, the barycenter sits nearest GPT-2 small, which is both the middle model in size and the model DistilGPT2 was distilled from (Appendix~\ref{sec:eval-lm}).

Recorded retrosynthesis routes are trees of in-degree at most one and treewidth one.
On them, two single-step policies~\cite{genheden2022paroutes} disagree most, on average, at steps where a molecule is split into three or more precursors; the interaction is not measured there (Appendix~\ref{sec:eval-retro}).

\section{Grouping hypotheses}
\label{sec:grouping}

Collapsing nodes leaves all $W$ laws intact.
A different question is how much divergence survives if a group of laws is replaced by its geometric mixture.

\begin{proposition}[Grouping]
\label{prop:grouping}
Let $P^{(1)},\dots,P^{(W)}$ be probability densities on $(\cX_V,\nu)$ that are strictly positive on a common support, let $\balpha\in\mathbb{R}^{W}$, and partition $[W]$ into groups $g$ with $A_g=\sum_{i\in g}\alpha_i\neq0$.
Let $\mathsf{C}_g$ be the divergence and $M_g$ the global mixture of the laws of $g$ at the exponents $(\alpha_i/A_g)_{i\in g}$, let $\mathbf{A}=(A_g)_g$, and suppose that $Z$ and the partition function of every group are finite.
\begin{enumerate}
\item[(i)] $\mathsf{C}_{\balpha}\big(P^{(1:W)}\big)=\sum_{g}A_g\,\mathsf{C}_g+\mathsf{C}_{\mathbf{A}}\big((M_g)_g\big)$, and the global mixture of the laws $M_g$ at the exponents $\mathbf{A}$ is $P^{\star}$.
\item[(ii)] If $\balpha\in\Delta([W])$, then every divergence in (i) is non-negative.
\item[(iii)] If $\balpha\in\Delta([W])$, the laws are labeled by $G$, and every two parents of a node of $G$ are joined by an edge of $G$, then the laws $M_g$ are labeled by $G$.
\end{enumerate}
\end{proposition}

The proof is in Appendix~\ref{app:proofs}.
At exponents in the simplex, the sum in (i) is lost when every group is treated as one law, and the last divergence is kept.
For laws on a finite alphabet at positive exponents that sum to one, (i) is known.
It is a law of total variance around the normalized geometric mean~\cite{gupta2022ensembles}.
It is also the split of Bregman information into a part within clusters and a part between them~\cite{banerjee2005journal}, for the natural parameters $\log\big(P^{(i)}/P^{(i)}(x_0)\big)$, with $x_0$ fixed in the support, and their log-partition function.

Grouping can be repeated.
At positive exponents that sum to one, joining the groups $g$ and $h$ loses $A_g+A_h$ times the divergence of $M_g$ and $M_h$ at the exponents $A_g/(A_g+A_h)$ and $A_h/(A_g+A_h)$.
So every join in a hierarchy loses an exact amount.
The amounts lost by all the joins, from the $W$ laws down to one, add up to $\mathsf{C}_{\balpha}$.

By (iii), Theorem~\ref{thm:main} applies to the part kept and to each part lost, on any graph in which every two parents of a node are joined, such as a tree.
The logarithmic opinion pool, which is the global mixture at exponents in the simplex, keeps every Markov network shared by the pooled laws and need not keep a shared directed graph~\cite{pennock2013graphical}.
In part (iii) the two kinds of graph agree.
At a node with two unjoined parents, the mixture of a group can couple them, as $P^{\star}$ does on the collider (Appendix~\ref{app:second-difference}).

Appendix~\ref{sec:grouping-knockdowns} applies this split to gene knockdowns grouped by co-essentiality.
With a quarter as many groups as knockdowns and after adjustment for strength, the gain over matched shuffles clears the prespecified margin by two standard errors in both K562 screens and in one of three primary T-cell runs.
The other two runs miss this criterion for one of six types of shuffle.
The gain also falls short among the 396 knockdowns scored only in the second K562 screen and in the smaller H1 and RPE1 screens.

\section{Relation to existing decompositions}
\label{sec:related}

Theorem~\ref{thm:main} specifies a law $Q$ and a log weight for comparing models on a common graph.
This choice links geometric pooling, variational bounds and message passing.

The edgewise barycenter $Q$ is a product of geometric mixtures taken one node at a time.
Geometric pooling of several laws is classical, and the normalizing constant of such a pool obstructs closed-form treatment~\cite{genest1986combining,hinton2002trainingproductsofexperts}.
The obstruction is that the global pool $P^{\star}$ need not be the node-wise pool $Q$.
In the global pool, the affinity $\zeta_v$ that normalizes $q_v$ reweights the configurations of the parents of $v$, and where $v$ has several parents it can couple them even when each pooled hypothesis leaves them free.
Theorem~\ref{thm:main} settles the discrepancy exactly, as the tilt relating the node-wise pool $Q$ to the global pool $P^{\star}$, with the local ledger as sufficient statistic.
Pooling each conditional table by itself, called \emph{family aggregation}, does not in general give the logarithmic opinion pool of the joint laws, which can couple parents that are independent in every pooled network~\cite{pennock2013graphical}.
The conditional tables of that global pool can be computed from the last node back~\cite{pennock2013graphical}.

For the unnormalized law $\prod_i(P^{(i)})^{\alpha_i}=Q\,e^{-S}$, part (iii) of Theorem~\ref{thm:main} is the evidence lower bound on $\log Z$ at the trial law $Q$, closed exactly by $\Div(Q\|P^{\star})$~\cite{jordan1999introvariationalbayes,wainwright2008graphicalexponentialfamilies}, and part (ii) is the matching upper bound $\log Z\le-\EV_{P^{\star}}[S]$, closed exactly by $\Div(P^{\star}\|Q)$.
Part (i) is the importance-sampling identity for $Z$ with proposal $Q$.
Estimating the $P^{\star}$-expectations of Theorem~\ref{thm:main}(ii) from draws of $Q$, as in Corollary~\ref{cor:sampling}, is self-normalized importance sampling.
The factorization contributes the trial law: $Q$ is built node by node from the kernels, and its log-weight against the global mixture, $\log(dP^{\star}/dQ)=\mathsf{C}_{\balpha}-S$, is a constant minus a sum of node-local site divergences.

Exact inference in graphical models is organized by the junction tree, which propagates local messages among the cliques of the triangulated moralized graph~\cite{lauritzen1988localcomputations}, at a cost exponential in the treewidth~\cite{wainwright2008graphicalexponentialfamilies}.
Belief propagation~\cite{pearl1988probabilisticreasoning} and its statement on factor graphs as the sum-product algorithm~\cite{kschischang2001factorgraphs} perform inference by local messages, exactly on trees and approximately in the presence of cycles.
All of this machinery computes marginals and partition functions of a single law.
The present accounting needs that machinery for exact evaluation, where a term of Theorem~\ref{thm:main}(ii) or~(iii) needs marginals of a law on the moralized graph and the junction-tree cost applies; Corollary~\ref{cor:sampling} estimates the divergence and both interaction terms from ancestral draws of $Q$ without that machinery.
On a tree of blocks the leaf-to-root pass of that machinery is the recursion \eqref{eq:flow}, whose messages are read as divergences among the $W$ laws by Theorem~\ref{thm:tree}.
At $W=2$ the junction tree has also been used to evaluate $Z$ itself~\cite{jebara2004probability,lee2023computing} (Appendix~\ref{app:related}).

Appendix~\ref{app:related} gives further comparisons, including earlier work on grouping distributions and on gene networks.

\section{Discussion}
\label{sec:discussion}

For a fixed graph, the quantity that controls additivity is the variation in the \emph{total} conditional disagreement.
In the binary fork, inspecting either branch alone misses exact cancellation.
In the ALARM neighborhood, adding the edge gaps alone misses the positive contribution of the fork.
Both effects are visible in the same identity.
Ancestral draws of $Q$ estimate the total gap using only local kernels.
On a tree of blocks, the exact recursion for its edge and fork terms also computes the joint normalizer.

\clearpage
\appendix
\appendixletterskipI
\appendixtitle

\section{Further special cases}
\label{app:special}

This appendix extends Section~\ref{sec:recover}.
Proofs are in Appendix~\ref{app:proofs}.

\begin{corollary}[Chains]
\label{cor:chain}
Let $G$ be a path $v_1\to\cdots\to v_T$ with kernels $K^{(i)}$ at every step, so that the affinities \eqref{eq:local} at the nodes after $v_1$ are one function $\zeta$.
Then $Z_{t+1}=Z_t\,\EV_{P^{\star}_t}[\zeta(X_t)]$ whenever $Z_t$ is finite, where $Z_t$ is the partition function of the length-$t$ prefix laws and $P^{\star}_t$ is their geometric mixture, and the increment $-\log\EV_{P^{\star}_t}[\zeta(X_t)]$ is non-negative for $\balpha\in\Delta([W])$, vanishing if and only if the kernels $K^{(i)}(x,\cdot)$ with $\alpha_i>0$ agree for $P^{\star}_t$-almost every $x$.
\end{corollary}

The master form \eqref{eq:master} and this recursion are two expressions for the same number.
The recursion is nested: each increment is minus the logarithm of an expectation against the global object $P^{\star}_t$, the geometric mixture of the $W$ prefix laws of length $t$, so the recursion must be unrolled in order.
The master form is minus the logarithm of a single expectation, against one law assembled from node-local kernels, of the exponential of one additive functional.
That form needs no total order.
The recursion extends to any graph along a topological order (Corollary~\ref{cor:forward}), with increments that depend on the order chosen.

\begin{corollary}[Tensorization]
\label{cor:tensor}
If $G$ has no edges, then $S$ is constant and $\mathsf{C}_{\balpha}(P^{(1:W)})=\sum_{v}c_v$.
In particular, for product densities on $\cX^{n}$ with identical factors,
$\mathsf{C}_{\balpha}(\pi_1^{\otimes n},\dots,\pi_W^{\otimes n})
= n\,\mathsf{C}_{\balpha}(\pi_1,\dots,\pi_W)$.
\end{corollary}

\begin{corollary}[Non-adaptive composition]
\label{cor:nonadaptive}
Let $G$ be a path and suppose the kernels at each node do not depend on the parent, so that $k^{(i)}_v(\cdot\mid x_{\pa(v)})=m^{(i)}_v(\cdot)$.
Then every site divergence is flat, the interaction vanishes, and $\mathsf{C}_{\balpha}=\sum_v \mathsf{C}_{\balpha}(m^{(1)}_v,\dots,m^{(W)}_v)$.
\end{corollary}

For two laws $\pi_1,\pi_2$ at exponents $(\lambda,1-\lambda)$, $-\mathsf{C}_{\balpha}$ is the cumulant generating function of $\log(\pi_1/\pi_2)$ under $\pi_2$, evaluated at $\lambda$.
Corollary~\ref{cor:nonadaptive} states that the cumulant generating function is exactly additive under non-adaptive composition of mechanisms.
When the composition is adaptive, the kernels depend on the history, the site divergences need not be flat, and the accounting is Theorem~\ref{thm:main}(i).
The failure of the node-local sum $\EV_Q[S]$ to be exact in that case is the interaction term of (iii).

At $W=1$ the exponent vector is the single number $A$, so Corollary~\ref{cor:design-free} reaches only the order $A=1$.
At every other order the site divergence is a multiple of the R\'enyi entropy of the node's kernel.

\begin{proposition}[The accounting at one hypothesis]
\label{prop:renyi-lane}
Let $W=1$, so that $\balpha=(A)$, and let $P$ be labeled by $G$ with kernels $k_v$.
Write $\Ent_A$ for the R\'enyi entropy of order $A$.
Then, for $A \ne 1$,
\begin{equation}
\label{eq:renyi}
\mathsf{C}_{(A)}(P) = (A-1)\Ent_A(P),
\qquad
c_v(x_{\pa(v)}) = (A-1)\Ent_A\big(k_v(\cdot \mid x_{\pa(v)})\big),
\qquad
q_v \propto k_v^{A}
\end{equation}
and Theorem~\ref{thm:main} holds with these objects whenever $\int P^{A}\,d\nu<\infty$.
At $A=1$ every $\zeta_v$ equals $1$, so every site divergence vanishes, $q_v = k_v$, and $\mathsf{C}_{(1)}(P)=0$.
When $\nu_v$ is counting measure, a site divergence vanishes at any other $A$ exactly when its kernel is deterministic.
\end{proposition}

The proof is in Appendix~\ref{app:proofs}.

The accounting therefore decomposes a single law's R\'enyi functional of order $A$ over node families with an exact interaction term.
The accounting reaches single-model quantities of the form $-\log \int P^{A}\,d\nu$, among them collision entropy and, through a monotone transform, effective diversity.
The multifractal exponents of a measure are limits of such quantities, evaluated on its masses at scale $r$ and divided by $\log(1/r)$ as $r\to0$.
By the chain rule a law with a density factorizes over the complete directed acyclic graph of any ordering of its coordinates, as an autoregressive sequence model does by construction, and the accounting applies whenever $\int P^{A}\,d\nu$ and the resulting site integrals $\zeta_v$ are finite.
A co-information and the code length of a single outcome fall outside the accounting, since neither has the form $-\log\int P^{A}\,d\nu$ or arises as its limit as $A\to1$ after division by $A-1$.
In this single-hypothesis reading the accounting reaches an expectation of a logarithm only as that normalized limit, at the order $A=1$, where $\mathsf{C}_{(A)}$ is zero for every law.
On finite alphabets, as $A\to1$ the quotient $\mathsf{C}_{(A)}(P)/(A-1)$, which is $\Ent_A(P)$ by \eqref{eq:renyi}, tends to $\Ent(P)$, and the per-node sums of Theorem~\ref{thm:main}(ii) and~(iii), divided by $A-1$, tend to $\sum_{v\in V}\EV_{P}\big[\Ent\big(k_v(\cdot \mid X_{\pa(v)})\big)\big]$.
There \eqref{eq:cumulant} applies near $A=1$ and makes the interaction second order in $A-1$, so the two limits are equal, which is the entropy chain rule.

With the output of a processing step first, Corollary~\ref{cor:twostage} is the data processing inequality with its remainder.
Let $\balpha\in\Delta([W])$, let $X$ have the $W$ laws being compared, and let $Y$ be drawn given $X$ from a kernel common to the hypotheses.
By Corollary~\ref{cor:design-free} on the edge $X\to Y$, the divergence of the laws of $(X,Y)$ is that of the laws of $X$.
The same laws factorize over $Y\to X$, so taking $u=Y$ and $v=X$ in \eqref{eq:twostage} splits it into $c_u$, the divergence of the laws of $Y$, and the remainder $-\log\EV_{q_u}[e^{-c_v(Y)}]\ge0$, where $c_v(y)$ is the divergence of the $W$ laws of $X$ given $Y=y$.

Forks and merges also fall under Theorem~\ref{thm:main}, with one term per node family (Section~\ref{sec:granularity}).
A fork $u\to\{v,w\}$ contributes $c_v(X_u)+c_w(X_u)$ to the ledger. The two branches enter the divergence additively exactly when their affinities are uncorrelated under $q_u$, that is when $\operatorname{Cov}_{q_u}\big(e^{-c_v},e^{-c_w}\big)=0$.
This is weaker than either branch being flat. It is also a different condition from the one that makes the ledger constant.
A merge node with parents $u_1,\dots,u_m$ contributes a single site divergence $c_v(x_{u_1},\dots,x_{u_m})$ that can depend on all of them jointly, so at a merge the accounting can stop being per-edge.
Collapsing nodes into blocks recovers an accounting on edges, in which a signed term at each fork measures how far its branches fail to add (Section~\ref{sec:tree}).

\section{Composition regimes and a criterion}
\label{sec:regimes}

This appendix extends Sections~\ref{sec:theorem}, \ref{sec:vanishing} and~\ref{sec:recover}.
Proofs are in Appendix~\ref{app:proofs}.

Expanding the free energy in cumulants makes the size of the interaction explicit.
By Theorem~\ref{thm:main}(i), whenever the series below converges, as it does when $\operatorname*{ess\,sup}_{Q}S-\operatorname*{ess\,inf}_{Q}S<\pi$,
\begin{equation}
\label{eq:cumulant}
\mathsf{C}_{\balpha} \;=\; \EV_Q[S] - \tfrac{1}{2}\operatorname{Var}_Q(S) + \tfrac{1}{6}\kappa_3^{Q}(S) - \cdots
\end{equation}
so the departure from the node-local sum is governed at leading order by the dispersion of the local ledger under the edgewise barycenter.
The condition on the range of $S$ keeps $t\mapsto\EV_Q[e^{tS}]$ free of zeros for complex $|t|\le1$, so its logarithm is analytic on a disk of radius greater than one and the series converges at $t=-1$.

Theorem~\ref{thm:main} covers an exactly tensorizing regime, in which contributions add, and a free-energy regime, in which they combine in log space.

The master form \eqref{eq:master} is the free-energy composition; exact tensorization is its degenerate case: by Theorem~\ref{thm:main}(vi) and the cumulant expansion \eqref{eq:cumulant},
contributions add exactly when the local ledger has zero dispersion under $Q$,
and combine in log space otherwise.
Against the node-local sum $\EV_Q[S]$ the departure from additivity is always a deficit, of exactly $\Div(Q\|P^{\star})$ by part (iii).

A comparison with another baseline falls outside Theorem~\ref{thm:main}, and its residual has no fixed sign.
It measures a joint divergence against a sum of divergences computed from marginal laws, whereas the site divergences of Section~\ref{sec:setup} are computed from conditional kernels.
The difference between a conditional and a marginal accounting is signed, in the same way that conditioning may raise or lower a mutual information.
Over $3{,}000$ random draws of three laws on a pair of ternary variables at exponents $(0.2,0.5,0.3)$, the joint divergence minus the sum of the two marginal divergences ranges from $-0.343$ to $+1.474$ nats.
Each law is obtained by adding $0.0001$ to nine independent Gamma weights of shape $0.35$ and scale $1$, one for each pair of values, and normalizing.

\subsection{A criterion checkable at one node}

For exponential-family kernels the check of Section~\ref{sec:vanishing} has a closed form.

\begin{proposition}[Site divergence as a Jensen gap]
\label{prop:jensen}
Suppose the kernels at $v$ lie in an exponential family with sufficient statistic $T$, log-partition function $\Lambda(\cdot)$, and natural parameters $\theta_v(x_{\pa(v)})+\beta_i$ differing across hypotheses only by the offsets $\beta_i$, and let $A=1$.
Then, with $\bar\beta=\sum_i\alpha_i\beta_i$ and $\operatorname{Var}_{\balpha}(\beta)=\sum_i\alpha_i(\beta_i-\bar\beta)^{2}$,
\begin{equation}
\label{eq:jensengap}
c_v(x_{\pa(v)}) \;=\; \sum_{i=1}^{W}\alpha_i \Lambda\big(\theta_v(x_{\pa(v)})+\beta_i\big)
- \Lambda\big(\theta_v(x_{\pa(v)})+\bar\beta\big)
\end{equation}
which is the Jensen gap of $\Lambda$ at the points $\{\theta_v+\beta_i\}$ under the weights $\balpha$.
For a scalar parameter $\theta=\theta_v(x_{\pa(v)})$ in the interior of the natural parameter space, the derivative of $c_v$ in $\theta$ is $\tfrac{1}{2}\Lambda'''(\theta)\operatorname{Var}_{\balpha}(\beta)+O(\|\beta\|^{3})$.
\end{proposition}

The hypothesis $A=1$ confines the exponents only to an affine hyperplane: \eqref{eq:jensengap} holds at the non-simplex vector $(+1,+1,-1)$.
Off $A=1$ it fails in general, by an amount that does not vanish as the offsets shrink, because the carrier is then raised to the power $A$ and the pooled natural parameter becomes $A\theta_v+\bar\beta$.

The Jensen gap of a quadratic function is translation invariant, so \eqref{eq:jensengap} is flat when $\Lambda$ is quadratic and is flat to the extent $\Lambda$ is locally quadratic over the range of $\theta_v(X_{\pa(v)})$.
This gives the criterion a quantitative form: to leading order, half the third derivative of the log-partition function, times the variance of the hypothesis offsets, is the rate at which the site divergence changes with $\theta_v$.

\begin{corollary}[Gaussian linear pipelines that differ only in noise means are exactly additive]
\label{cor:gaussian}
Let $G$ have a linear structural model $X_v=\sum_{u\in\pa(v)}B_{vu}X_u+\varepsilon_v$ with independent Gaussian noises $\varepsilon_v$ of variances $\sigma_v^2$, in which $B$ and $\sigma$ are shared across hypotheses and only the noise means $m^{(i)}_v$ differ, let every $\nu_v$ be Lebesgue measure, and let $A>0$.
Then every site divergence is flat and the interaction vanishes; if moreover $A=1$,
\begin{equation}
\mathsf{C}_{\balpha}(P^{(1:W)}) \;=\; \sum_{v\in V}\frac{1}{2\sigma_v^2}\sum_{i=1}^{W}\alpha_i\big(m^{(i)}_v-\bar m_v\big)^2
\end{equation}
with $\bar m_v=\sum_i\alpha_i m^{(i)}_v$.
\end{corollary}

Group-covariant kernels give a wider class: if the parent enters only through a shift, $k^{(i)}_v(\cdot\mid x_{\pa(v)})=m^{(i)}_v(\cdot-f_v(x_{\pa(v)}))$ with $f_v$ shared across hypotheses and $\nu_v$ invariant under the shifts, then the affinity at $v$ is parent-independent and $c_v$ is flat.
In both classes the differences among the hypotheses are not modulated by the parent.

\subsection{Design nodes}

A node whose $W$ kernels agree is precisely a node whose mechanism does not depend on which hypothesis holds. An experimental design is such a mechanism: its rule for selecting what to measure next reads the data collected so far, but the hypothesis under test is not among its inputs.

\begin{corollary}[Design nodes are free]
\label{cor:design-free}
Let $D \subseteq V$ be a set of nodes at which all $W$ kernels coincide, and let $A = \sum_i \alpha_i = 1$.
Then $c_v \equiv 0$ for every $v \in D$, each such node is flat, and the local ledger is $S = \sum_{v \notin D} c_v$.
The factorization of Theorem~\ref{thm:main} therefore holds for the reduced sum whenever $Z<\infty$, whatever the kernels at $D$ are and however they depend on their parents.
\end{corollary}

An adaptive design is free however strongly its selection rule depends on the data, because that dependence is a property of the common kernel $\delta_v$ at those nodes, and $c_v \equiv 0$ there for every $\delta_v$. For $\balpha\in\Delta([W])$, a design whose kernels with $\alpha_i>0$ differ is not free. By Theorem~\ref{thm:main}(iv), the site divergence at its nodes is zero at the parent configurations where those kernels agree and positive at the others. A free design node contributes nothing to $S$, but it can change the law of $S$ through the parent configurations of other nodes. The design can then move both interaction terms although it has no term of its own in the node-local sum. When the remaining site divergences are themselves flat, $S$ is constant whatever the design, so the interaction vanishes and a sequence of any number of experiments composes exactly, stage by stage, under any design whose kernel is common to the hypotheses.

The hypothesis $A = 1$ is necessary here: off that hyperplane the site divergence of a design node is $-\log\int_{\cX_v}\delta_v^{A}\,d\nu_v$, which is $A-1$ times the R\'enyi entropy of order $A$ of the design's own kernel.
That cost measures the randomness of the design and is blind to the hypothesis. Under counting measure it vanishes only for a deterministic design.

\subsection{A Markov mixture with positive interaction}

The interaction need not vanish even when the global mixture $P^{\star}$ is Markov with respect to $G$, a property of each of the $W$ hypotheses but generally not of their mixture.

\begin{proposition}[Markovness of the mixture is insufficient]
\label{prop:markov-insufficient}
Let $G$ be the collider $u_1\to v\leftarrow u_2$.
There exist exponents $\balpha\in\Delta([W])$ and laws $P^{(1)},\dots,P^{(W)}$ labeled by $G$ such that $P^{\star}$ is Markov with respect to $G$ and $\Div(Q\|P^{\star})>0$.
\end{proposition}

The construction is in Appendix~\ref{app:proofs}.
The one constraint of the collider $u_1\to v\leftarrow u_2$ is that the two parents are independent.
Kernels at $v$ whose site divergence is a sum of one term per parent make the marginal of $P^{\star}$ on the parents a product, so $P^{\star}$ is Markov with respect to the collider, while the interaction is positive unless that sum is almost surely constant.
On a graph of two nodes joined by an edge, Markovness of the mixture is vacuous, since that graph imposes no conditional independence.
The interaction on that graph is again positive unless the site divergence of the child is almost surely constant.
Corollary~\ref{cor:commute} is the correct statement: the requirement is that $P^{\star}$ factorize over $G$ with the local barycenter kernels, a stronger property than factorizing over $G$ at all.

\section{Supporting results}
\label{app:supporting}

This appendix extends Sections~\ref{sec:setup}, \ref{sec:theorem} and~\ref{sec:granularity}.

The proof of Theorem~\ref{thm:main}(viii) uses the chain rule for relative entropy along a topological order, stated here with the chain rule for entropy and proved in Appendix~\ref{app:proofs}.

\begin{lemma}[Chain rules along a topological order]
\label{lem:chainrule}
Let $R$ be any probability density on $\cX_V$ and let $P$ be labeled by $G$ with kernels $k_v$.
Fix a topological order of $V$ and write $r_v=R(\cdot\mid x_{<v})$.
Then
\begin{equation}
\Div(R\|P) = \sum_{v\in V}\EV_{R}\big[\Div\big(r_v \,\big\|\, k_v(\cdot\mid X_{\pa(v)})\big)\big],
\qquad
\Ent(R) = \sum_{v\in V}\EV_{R}\big[\Ent(r_v)\big]
\end{equation}
where the second identity holds whenever $\Ent(R)$ and the terms on its right are finite.
\end{lemma}

The mixed coincidence identity of~\cite{balsubramani2026information} is used at a single node throughout, in the form
\begin{equation}
\label{eq:mixed-local}
-\log\zeta_v + \Div(p\|q_v) = \sum_{i=1}^{W}\alpha_i\Div\big(p\|k^{(i)}_v\big) + (A-1)\Ent(p)
\end{equation}
valid for every density $p$ on $\cX_v$ for which the terms are finite, with $\zeta_v$ and $q_v$ as in Section~\ref{sec:setup}.

\subsection{The mixed second difference}
\label{app:second-difference}

Any per-edge decomposition of a site divergence leaves a remainder whose mixed second difference is all of $\Delta_v$ (Section~\ref{sec:granularity}).
Nothing asked of the per-edge terms changes this: terms of either sign, with or without data processing or additivity on products, contribute no mixed second difference.

The sign of $\Delta_v$ rules out reading it as a divergence.
A divergence among the $W$ kernels, meaning a functional that vanishes when they agree and is non-increasing under data processing, is non-negative, since a channel that sends every outcome to one point makes the kernels agree.
The mixed second difference reverses its sign when the two values of one parent are exchanged, so whenever it is non-zero it takes both signs, and no such functional reproduces $\Delta_v$.
The interaction of Theorem~\ref{thm:main}(ii), by contrast, is a relative entropy.
Writing \eqref{eq:seconddiff} in terms of affinities,
$e^{-\Delta_v}$ is a cross-ratio $\zeta_v(x_{u_1},x_{u_2})\zeta_v(x^{\circ}_{u_1},x^{\circ}_{u_2})/
\big(\zeta_v(x_{u_1},x^{\circ}_{u_2})\zeta_v(x^{\circ}_{u_1},x_{u_2})\big)$,
a product of four affinities with exponents $\pm1$ that sum to zero.
On the collider $u_1\to v\leftarrow u_2$ itself, the same cross-ratio describes $P^{\star}$: its marginal on the parents is proportional to $q_{u_1}(x_{u_1})\,q_{u_2}(x_{u_2})\,e^{-c_v(x_{u_1},x_{u_2})}$, whose cross-ratio at the four configurations is $e^{-\Delta_v}$, while every law labeled by the collider leaves its two parents independent.

In general, an exact split of $c_v$ needs a term that depends on all the parents.
At exponents in the interior of the simplex, when the kernels at $v$ agree except at one configuration of its $m$ parents, the $m$-fold mixed difference of $c_v$ is not zero, while any sum of terms that each omit a parent has mixed difference zero.

\section{Blocks and neighborhoods}
\label{app:blocks}

This appendix extends Section~\ref{sec:collapse}.
Proofs are in Appendix~\ref{app:proofs}.

\subsection{A collapse that raises the interaction}

\begin{proposition}[A collapse can raise the interaction]
\label{prop:collapse-raise}
There exist laws labeled by the fork $u\to\{v,w\}$, at exponents in $\Delta([2])$, with $\Div(Q\|P^{\star})=0$, for which the partition $\{\{u,v\},\{w\}\}$ has $\Div(\bar Q\|P^{\star})>0$.
\end{proposition}

The construction takes branch kernels whose site divergences both vary with $x_u$ while their sum does not, so that $S$ is constant (Section~\ref{sec:vanishing}).
Collapsing $u$ with $v$ tilts the law of $x_u$ by $e^{-c_v}$, and the site divergence of the branch $w$ is then averaged under the tilted law.
On the fork $u\to\{v,w\}$ with $u$ and $v$ collapsed, the change in the mean of the coarse ledger is $\operatorname{Cov}_{q_u}(c_w,e^{-c_v})/\EV_{q_u}[e^{-c_v}]$, which is negative when $c_v$ and $c_w$ rise and fall together and positive when one rises as the other falls.

\subsection{The cost of the accounting on edges}

On a tree of blocks with finite alphabets, the recursion \eqref{eq:flow} processes each block once on the way up, from its own kernels and the functions $F_D$ of its child blocks, by sums over $\cX_B$ at every boundary configuration.
The means in \eqref{eq:tree-ledger} take one more pass, down the tree.
A graph whose nodes have at most one parent each is already a tree of blocks with one node in each.
Every graph collapses to a tree of blocks, in the extreme to a single block.
Taken term by term, the sums run over the joint states of each block with its boundary.
In every tree of blocks, some block with its boundary has more nodes than the treewidth of the moralized graph (Appendix~\ref{app:proofs}).
The recursion also returns $Z$, so however its sums are carried out, the accounting on edges costs at least as much as exact inference.

\subsection{Neighborhoods}
\label{sec:neighborhoods}

The accounting can also be confined to a part of the graph that contains the parents of each of its nodes, an ancestral set, called here a \emph{neighborhood}.

\begin{proposition}[Ancestral neighborhoods]
\label{prop:neighborhood}
Let $N$ be a nonempty proper subset of $V$ that contains the parents of each of its nodes, and suppose that the affinities of the blocks $N$ and $V\setminus N$ are finite.
Then the marginals $P^{(1)}_N,\dots,P^{(W)}_N$ on $\cX_N$ are labeled by the induced subgraph $G[N]$ with the kernels $k^{(i)}_v$, $v\in N$, and
\begin{equation}
\label{eq:neighborhood}
\mathsf{C}_{\balpha}\big(P^{(1:W)}\big) \;=\; \mathsf{C}_{\balpha}\big(P^{(1:W)}_N\big)-\log\EV_{P^{\star}_N}\big[e^{-c_{V\setminus N}}\big]
\end{equation}
where $P^{\star}_N$ is the global mixture of the marginals and $c_{V\setminus N}$ is the block term of $V\setminus N$.
\end{proposition}

Theorem~\ref{thm:main} therefore holds on $N$ with the site divergences and the local barycenter kernels of $G$, so the ledger of a neighborhood is read off from its own kernels.
Equation~\eqref{eq:neighborhood} is Corollary~\ref{cor:twostage} for the partition of $V$ into $N$ and $V\setminus N$: the part of the graph outside the neighborhood adds the free energy of its block term under the neighborhood's mixture.
At exponents in the simplex that amount is non-negative.
It is exactly the divergence lost when the $W$ laws are marginalized to $N$.
When $Z$ is finite, the marginal of $P^{\star}$ on $\cX_N$ is $P^{\star}_N$ tilted by $e^{-c_{V\setminus N}}$, so in general the mixture of the marginals is not the marginal of the mixture.
Growing the neighborhood by one block at a time gives another exact accounting, by forward increments, each computed from the kernels included so far (Appendix~\ref{app:forward}).

\subsection{A neighborhood of ALARM}
\label{sec:collapse-alarm}

Figure~\ref{fig:collapsed-ledger} works the accounting out on the ALARM network of Section~\ref{sec:eval-body-ai}, its published tables against tables refitted on 100 records, at exponents $(\tfrac12,\tfrac12)$.
The four node families with the largest terms $\EV_Q[c_v]$ in the network are those of lung ventilation, minute volume, alveolar ventilation and breathing pressure.
The neighborhood is the smallest set that contains these four nodes and the parents of each of its nodes.
It has 10 nodes, 13 edges and 147{,}456 joint states, and its accounting is computed by summing over every one of those states.
Its divergence is 0.2091 nats, against 0.4574 for the whole network.
Its node-local sum is 0.2615, so the interaction at the node families is 0.0524, 20\% of that sum.

Several nodes of the neighborhood have more than one parent, so its node families do not form a tree.
Wherever a block has several parent blocks, collapse them into one, together with any block on a directed path between two of them, and repeat until no block has two.
The result is the six blocks outlined in Figure~\ref{fig:collapsed-ledger}(b).
The interaction between the blocks is then 0.0325, of which 0.0204 is on the five edges and 0.0121 at the one fork.
The fork is block 3, which contains lung ventilation, and its child blocks are the other three of the four nodes.
From the bottom up, collapsing block 3 with its child blocks, the result with block 2, and that result with block 1 leaves three blocks, then two, then one, with interactions 0.0091, 0.0036 and zero.
Each of these last three collapses meets the hypothesis of Proposition~\ref{prop:collapse}(iv) on the graph being collapsed, so the interaction falls by exactly the amount absorbed by the collapsed block.
The first collapse, from the node families to six blocks, does not meet the hypothesis.
There the blocks absorb 0.0041, and the mean of the coarse ledger changes by $-0.0158$ when the states are drawn from $\bar Q$ in place of $Q$, which makes up most of the fall from 0.0524 to 0.0325.
The divergence is 0.2091 at every grain.

\section{Forward increments}
\label{app:forward}

This appendix extends Section~\ref{sec:tree} and Appendix~\ref{sec:neighborhoods}.

On a tree of blocks, the free energy on an edge depends on the kernels below the edge.
Growing a neighborhood block by block gives an accounting in the other direction, in which each term depends only on the kernels included so far.
Let $B_1,\dots,B_n$ be the blocks of a partition with an acyclic quotient, in a topological order, and let $N_j=B_1\cup\dots\cup B_j$, which contains the parents of each of its nodes.
Let $N_0$ be empty, let $\cX_{N_0}$ be a single point, and let $P^{\star}_{N_0}$ be the unit mass there.

\begin{corollary}[Forward increments]
\label{cor:forward}
Suppose that the affinities of the blocks $B_j$ and of the unions $N_j$ are finite, and set
\begin{equation}
\label{eq:forward}
\Gamma_j \;=\; -\log\EV_{P^{\star}_{N_{j-1}}}\big[e^{-c_{B_j}}\big],
\qquad j=1,\dots,n
\end{equation}
Then $\Gamma_1+\dots+\Gamma_j=\mathsf{C}_{\balpha}\big(P^{(1:W)}_{N_j}\big)$ for every $j$, so the $n$ increments sum to $\mathsf{C}_{\balpha}(P^{(1:W)})$.
If $\balpha\in\Delta([W])$, every $\Gamma_j$ is non-negative, and it vanishes if and only if the block kernels $k^{(i)}_{B_j}$ with $\alpha_i>0$ agree at $P^{\star}_{N_{j-1}}$-almost every boundary configuration.
\end{corollary}

The proof is in Appendix~\ref{app:proofs}.

The first increment is the first block's term, $\Gamma_1=c_{B_1}$.
On a path with one kernel per hypothesis at every step, taken one node at a time, the increments after the first are those of Corollary~\ref{cor:chain}.
Each increment is minus the logarithm of a ratio of successive partition functions, the ratio estimated by the mean incremental weight of sequential importance sampling~\cite{doucet2009tutorial}.
With the mixtures $P^{\star}_{N_j}$ as targets, the locally optimal proposal, the conditional law of $x_{B_j}$ under $P^{\star}_{N_j}$ given $x_{N_{j-1}}$, is the block barycenter $q_{B_j}$, and its incremental weight is the block affinity $e^{-c_{B_j}}$.
For two Bayesian networks on one graph, with finite alphabets, the squared Hellinger distance is at most the sum of the same distances between the marginals on each block with its boundary~\cite{daskalakis2017square}.
The proof takes the blocks in a topological order and peels off the last block at each step.
At $W=2$ and $\balpha=(\tfrac12,\tfrac12)$, $Z$ is one minus the squared Hellinger distance of the two laws, normalized as in that bound.
Each step of that proof then begins from \eqref{eq:neighborhood}, exponentiated, for the marginals on the blocks so far, with $N$ the union of the earlier blocks.
That argument gives a bound, while the increments of Corollary~\ref{cor:forward} sum to $\mathsf{C}_{\balpha}$ exactly.
For binary variables, the squared Hellinger distance between two Bayesian networks on one graph is also bounded by a sum over the entries of the nodes' conditional tables, each parent configuration weighted by the geometric mean of its two probabilities~\cite{cheng2018robust,canonne2017testing}.
The proof of that bound~\cite{cheng2018robust} contains the step \eqref{eq:forward}, with one node per block, as an equality, and then bounds one of its factors by one.

The excess of a block's mean term over its increment is the growth of the interaction.
With $\bar Q_{N_j}=\prod_{l\le j}q_{B_l}$, Theorem~\ref{thm:main}(iii) on $N_j$ and on $N_{j-1}$ gives
\begin{equation}
\label{eq:growth}
\EV_{\bar Q}[c_{B_j}]-\Gamma_j \;=\; \Div\big(\bar Q_{N_j}\big\|P^{\star}_{N_j}\big)-\Div\big(\bar Q_{N_{j-1}}\big\|P^{\star}_{N_{j-1}}\big)
\end{equation}
whenever the block terms have finite expectations under $\bar Q$, with the last term zero at $j=1$.
The excess can be negative: in the fork of Proposition~\ref{prop:collapse-raise}, taken one node at a time, adding $v$ makes the interaction positive and adding $w$ returns it to zero.

\paragraph{A promoter model.}
In Figure~\ref{fig:sequence-increments} both accountings are worked out on the contrast between the two classes of the TATA core-promoter task of Appendix~\ref{sec:eval-genomic}, core promoters with a TATA box against genomic windows that were selected for a TATA motif~\cite{zhou2023}.
The contrast is taken at exponents $(\tfrac12,\tfrac12)$, under order-2 position-specific kernels with a pseudo-count of 1 for each letter in each context.
A sequence model suits forward increments, because each of them needs only the positions already read.
The nodes are the 70 positions, and each position from the third on has the two positions before it as parents.
Every value is exact, by recursions forward and backward over the 16 states of two consecutive positions.
The increments $\Gamma_t$, one at each position, sum to the divergence, 1.771 nats.
The terms $\EV_Q[c_t]$ sum to 1.816 nats, and by \eqref{eq:growth} their total excess over the increments, 0.0447, is the interaction.
The largest increment is 0.171 nats, at the transcription start site.
No term falls below its increment, the largest excess at a position is 0.011 nats, and 75\% of the total excess lies in the TATA window, positions $-31$ to $-24$ from the start site~\cite{haberle2018eukaryotic}.

A node with two parents reads two edges, so the node families do not form a tree.
Collapsing the positions in consecutive pairs gives 35 blocks, and the parents of each pair lie in the preceding pair, so the blocks form a path.
Every fork coupling on a path is zero, so the interaction at this grain is the sum of the 34 edge gaps, 0.0231 nats.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/sequence-increments.pdf}
\caption{\textbf{On the TATA-promoter contrast, both accountings, forward by position and backward by pairs of positions, place most of the interaction at the TATA box.}
The contrast is the order-2 TATA-promoter track of Figure~\ref{fig:sequence-ledger}(a).
Every value is exact.
Positions are counted from the transcription start site, and the TATA window, positions $-31$ to $-24$~\cite{haberle2018eukaryotic}, is shaded in every panel.
(a) Each bar stacks the forward increment $\Gamma_t$ and the excess of the node-local term $\EV_Q[c_t]$ over the increment.
The increments sum to $\mathsf{C}=1.771$ nats and the node-local terms to $1.816$.
(b) The positions in consecutive pairs form a path of 35 blocks, read from the last block to the first.
Each bar stacks the drop in the mean of the free energy $F$ from a block to the one after it in the sequence and the gap on the edge between them, which together are the mean block term.
All means are under the coarse barycenter $\bar Q$.
The block terms sum to $1.794$.
(c) The excess of (a) on a finer axis.
The excesses sum to $\Div(Q\|P^{\star})=0.0447$, of which $75\%$ lies in the TATA window, against $34\%$ of the increments.
(d) The gap of (b) on a finer axis, drawn at the tail of the edge.
The gaps sum to $\Div(\bar Q\|P^{\star})=0.0231$, of which $63\%$ lies in the TATA window.}
\label{fig:sequence-increments}
\end{figure}

\section{Proofs}
\label{app:proofs}

\subsection{The factorization theorem}

\begin{proof}[Proof of Lemma~\ref{lem:tilt}]
Exchanging the two finite products and applying \eqref{eq:local} and \eqref{eq:site} node by node,
\[
\prod_{i}\prod_{v}k^{(i)}_v(x_v\mid x_{\pa(v)})^{\alpha_i}
=\prod_{v}\psi_v(x_v,x_{\pa(v)})
=\prod_{v}\zeta_v(x_{\pa(v)})\,q_v(x_v\mid x_{\pa(v)})
\]
which is $e^{-S(x)}Q(x)$ by the definitions of $S$ and $Q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{(i)} Integrating \eqref{eq:tilt} against $\nu$ gives $Z=\int Q e^{-S}d\nu=\EV_Q[e^{-S}]$, and $\mathsf{C}_{\balpha}=-\log Z$.
Dividing \eqref{eq:tilt} by $Z$ and comparing with \eqref{eq:pstar} gives $P^{\star}=Q e^{-S}/\EV_Q[e^{-S}]$, which is the stated density ratio.

\emph{(ii) and (iii)} From (i), $\log(dQ/dP^{\star}) = \log Z + S$ on the common support.
Taking expectations under $Q$ gives $\Div(Q\|P^{\star}) = \log Z + \EV_Q[S] = -\mathsf{C}_{\balpha}+\EV_Q[S]$, which rearranges to (iii) once $\EV_Q[S]=\sum_v\EV_Q[c_v(X_{\pa(v)})]$ is noted, this last by linearity since each summand of $S$ depends on $x$ only through $x_{\pa(v)}$.
Taking expectations under $P^{\star}$ of $\log(dP^{\star}/dQ)=-\log Z - S$ gives $\Div(P^{\star}\|Q) = -\log Z - \EV_{P^{\star}}[S] = \mathsf{C}_{\balpha}-\EV_{P^{\star}}[S]$,
which rearranges to (ii).

\emph{(iv)} Apply \eqref{eq:mixed-local} at the node $v$ with the parent configuration held fixed, kernels $k^{(i)}_v(\cdot\mid x_{\pa(v)})$, and $p=q_v(\cdot\mid x_{\pa(v)})$, whose terms are finite by hypothesis.
The slack $\Div(p\|q_v)$ vanishes at that choice,
and $-\log\zeta_v=c_v$, giving the stated identity.
When $\balpha\in\Delta([W])$ the entropy term drops and $c_v$ is the coincidence divergence of $W$ probability densities, so $c_v\ge0$, with equality exactly when the densities with $\alpha_i>0$ agree, by the equality case of H\"older's inequality.
A density with $\alpha_i=0$ enters only through its support, which is shared by the $W$ kernels at that parent configuration.

\emph{(v)} By (i) and Jensen's inequality applied to the convex function $e^{-\cdot}$, $\EV_Q[e^{-S}]\ge e^{-\EV_Q[S]}$, so $\mathsf{C}_{\balpha}\le\EV_Q[S]$.
Also $\EV_Q[e^{-S}]\le e^{-\operatorname{ess\,inf}_Q S}$, giving the lower bound.
Neither step reads the exponent vector: $Q$ is a probability measure and $S$ is real-valued whenever the affinities are finite and positive, so the envelope is not confined to the simplex.

\emph{(vi)} $\Div(Q\|P^{\star})=0$ if and only if $Q=P^{\star}$, and by (i) this holds if and only if $e^{-S}/\EV_Q[e^{-S}]=1$ holds $Q$-almost surely, that is if and only if $S$ is $Q$-almost surely constant.
In that case (i) gives $\mathsf{C}_{\balpha}=-\log e^{-S}=\sum_v c_v$.
The same equality makes $\Div(P^{\star}\|Q)$ vanish simultaneously.

\emph{(vii)} Add the two identities obtained in the proof of (ii) and (iii).

\emph{(viii)} Applying \eqref{eq:mixed-local} at node $v$ with $p=r_v$ and summing under $\EV_{P^{\star}}$ gives
\[
\EV_{P^{\star}}[S] + \Div(P^{\star}\|Q)
= \sum_{v\in V}\EV_{P^{\star}}\Big[\sum_i\alpha_i\Div\big(r_v\|k^{(i)}_v\big)+(A-1)\Ent(r_v)\Big]
\]
where the left side used Lemma~\ref{lem:chainrule} applied to $Q$, which is labeled by $G$ with kernels $q_v$.
By (ii) the left side is $\mathsf{C}_{\balpha}$.
\end{proof}

\subsection{Supporting results}

\begin{proof}[Proof of Lemma~\ref{lem:chainrule}]
Both identities are the standard chain rules, using that $P$ labeled by $G$ has $P(x_v\mid x_{<v})=k_v(x_v\mid x_{\pa(v)})$ for every topological order, since $\pa(v)\subseteq\{u: u<v\}$ and the factorization over $G$ makes $x_v$ conditionally independent of the remaining predecessors given $x_{\pa(v)}$.
\end{proof}

\subsection{Locality and sampling}

\begin{proof}[Proof of Corollary~\ref{cor:sampling}]
In \eqref{eq:qexpect}, the first equality is Theorem~\ref{thm:main}(i) and the second is the identity $\Div(Q\|P^{\star})=\log Z+\EV_Q[S]$ from the proof of (ii) and (iii).
For the remaining two, Theorem~\ref{thm:main}(i) gives $dP^{\star}/dQ = e^{-S}/\EV_Q[e^{-S}]$, so
\[
\EV_{P^{\star}}[S]=\frac{\EV_Q[Se^{-S}]}{\EV_Q[e^{-S}]},
\qquad
\EV_Q\big[(dP^{\star}/dQ)^2\big]=\frac{\EV_Q[e^{-2S}]}{\EV_Q[e^{-S}]^{2}}
\]
Substituting the first into $\Div(P^{\star}\|Q)=\mathsf{C}_{\balpha}-\EV_{P^{\star}}[S]$ from the proof of (ii), and the second into $\chi^{2}(P^{\star}\|Q)=\EV_Q[(dP^{\star}/dQ)^2]-1$, gives the two equalities in \eqref{eq:qexpect2}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sampling-cost}]
The edgewise barycenter $Q = \prod_v q_v$ is labeled by $G$, so drawing $x_v$ from $q_v(\cdot \mid x_{\pa(v)})$ at each node in a topological order produces a draw with law $Q$.
Producing the vector $q_v(\cdot \mid x_{\pa(v)})$ at the single configuration realized by the draw requires $\psi_v(y, x_{\pa(v)})$ for each $y \in \cX_v$, which is $W|\cX_v|$ kernel evaluations, and the sum $\zeta_v(x_{\pa(v)})$ over $\cX_v$.
The parent configuration enters only as an argument of those evaluations.
\end{proof}

\subsection{Vanishing of the interaction}

\begin{proof}[Proof of Corollary~\ref{cor:design-free}]
Write $\delta_v$ for the common kernel at $v \in D$.
Then $\zeta_v(x_{\pa(v)}) = \int_{\cX_v} \prod_i \delta_v(x_v \mid x_{\pa(v)})^{\alpha_i}\,d\nu_v = \int_{\cX_v} \delta_v(x_v \mid x_{\pa(v)})^{A}\,d\nu_v = 1$ when $A = 1$, since $\delta_v(\cdot \mid x_{\pa(v)})$ is a probability density with respect to $\nu_v$.
Hence $c_v = -\log \zeta_v = 0$ for every parent value, which is flatness, so such nodes drop from $S$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:markov-insufficient}]
Take finite alphabets with counting measure, and $\balpha\in\Delta([W])$ with at least two positive entries, so $A=1$.
The collider $u_1\to v\leftarrow u_2$ asserts one conditional independence, that $X_{u_1}$ and $X_{u_2}$ are independent, so a law on $\cX_V$ is Markov with respect to $G$ exactly when its marginal on $(x_{u_1},x_{u_2})$ is a product.
Suppose first that the kernels at $v$ have site divergence $c_v(x_{u_1},x_{u_2})=f(x_{u_1})+g(x_{u_2})$.
The roots contribute constants $c_{u_1}$ and $c_{u_2}$.
On finite alphabets $Z<\infty$ and every expectation below is finite.
By Theorem~\ref{thm:main}(i), $P^{\star}$ has density $e^{-S}/\EV_Q[e^{-S}]$ with respect to $Q=q_{u_1}q_{u_2}q_v$, and $q_v$ sums to one over $\cX_v$, so the marginal of $P^{\star}$ on the parents is proportional to $q_{u_1}(x_{u_1})e^{-f(x_{u_1})}\,q_{u_2}(x_{u_2})e^{-g(x_{u_2})}$.
That marginal is a product, so $P^{\star}$ is Markov with respect to $G$.
By Theorem~\ref{thm:main}(i) and~(iii),
\[
\Div(Q\|P^{\star}) \;=\; \EV_Q[S]-\mathsf{C}_{\balpha} \;=\; \EV_{Q}[c_v] + \log\EV_{Q}\big[e^{-c_v}\big]
\]
which is the gap in Jensen's inequality for $e^{-\cdot}$ applied to $f(X_{u_1})+g(X_{u_2})$ under $q_{u_1}\otimes q_{u_2}$, strictly positive whenever that sum is not almost surely constant.

Such kernels exist.
Let $\cX_v=\mathcal{Y}_1\times\mathcal{Y}_2$ and let hypothesis $i$ have strictly positive kernels $p_i$ at $u_1$, $r_i$ at $u_2$, and $k^{(i)}_v(y_1,y_2\mid x_{u_1},x_{u_2})=a_i(y_1\mid x_{u_1})\,b_i(y_2\mid x_{u_2})$ at $v$ with $a_i$ and $b_i$ strictly positive, so the laws are labeled by $G$.
The affinity at $v$ is then the product of the affinities of the $a_i$ and of the $b_i$, so $f$ and $g$ are their site divergences.
Take $\cX_{u_1}=\{0,1\}$, let the $a_i(\cdot\mid 0)$ coincide, and let two of the $a_i(\cdot\mid 1)$ with positive exponent differ.
Then $f(0)=0$, $f(1)>0$ by the equality case of H\"older's inequality, and $q_{u_1}$ charges both values, so $f(X_{u_1})$ is not constant; since $X_{u_1}$ and $X_{u_2}$ are independent under $Q$, neither is $f(X_{u_1})+g(X_{u_2})$, and the interaction is strictly positive.

On the two-node graph $u\to v$, which asserts no conditional independence, every law is Markov, and the same computation gives $\Div(Q\|P^{\star})=\EV_{q_u}[c_v]+\log\EV_{q_u}\big[e^{-c_v(X_u)}\big]$, strictly positive whenever $c_v(X_u)$ is not $q_u$-almost surely constant.
\end{proof}

\subsection{Special cases}

\begin{proof}[Proof of Corollary~\ref{cor:twostage}]
The graph has one source $u$ and one sink $v$ with $\pa(v)=\{u\}$, so $S(x)=c_u+c_v(x_u)$ and $Q(x)=q_u(x_u)q_v(x_v\mid x_u)$.
The marginal of $Q$ on $\cX_u$ is $q_u$. Since $S$ depends on $x$ only through $x_u$, integrating \eqref{eq:tilt} against $\nu$, as in the proof of Theorem~\ref{thm:main}(i) and with no hypothesis on $Z$, gives $\mathsf{C}_{\balpha}=-\log\EV_{q_u}[e^{-c_u-c_v(X_u)}]=c_u-\log\EV_{q_u}[e^{-c_v(X_u)}]$.
When $Z<\infty$ the last expectation is finite, and so is the mean of the negative part of $c_v(X_u)$, since $e^{-y}\ge\max(-y,0)$.
Jensen's inequality for the strictly convex function $e^{-\cdot}$ then gives $-\log\EV_{q_u}[e^{-c_v(X_u)}]\le\EV_{q_u}[c_v(X_u)]$, with equality exactly when $c_v(X_u)$ is $q_u$-almost surely constant.
An infinite mean makes the inequality strict, since the left side is finite.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:chain}]
Write $Z_t$ for the partition function of the length-$t$ prefix laws.
Applying Lemma~\ref{lem:tilt} to the prefix graph and separating the last factor,
$Z_{t+1}=\int\prod_i (P^{(i)}_t)^{\alpha_i}\zeta(x_t)\,d\nu = Z_t\EV_{P^{\star}_t}[\zeta(X_t)]$,
where $P^{\star}_t\propto\prod_i (P^{(i)}_t)^{\alpha_i}$ is the prefix mixture.
For $\balpha\in\Delta([W])$, Theorem~\ref{thm:main}(iv) gives $\zeta(x)\le1$ pointwise with equality exactly when the kernels with $\alpha_i>0$ agree at $x$, so $-\log\EV_{P^{\star}_t}[\zeta(X_t)]\ge0$ with equality if and only if $\zeta(X_t)=1$ holds $P^{\star}_t$-almost surely.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tensor}]
With no edges every $\pa(v)$ is empty, so each $c_v$ is a constant, $S$ is constant and $Z=e^{-S}$ is finite; Theorem~\ref{thm:main}(vi) gives $\mathsf{C}_{\balpha}=\sum_v c_v$.
For $n$ identical factors the sum has $n$ terms, each equal to $\mathsf{C}_{\balpha}(\pi_1,\dots,\pi_W)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:nonadaptive}]
If $k^{(i)}_v$ does not depend on $x_{\pa(v)}$ then neither does $\zeta_v$, so $c_v$ is the constant $\mathsf{C}_{\balpha}(m^{(1)}_v,\dots,m^{(W)}_v)$.
Hence $S$ is constant, $Z=e^{-S}$ is finite, and Theorem~\ref{thm:main}(vi) applies.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:renyi-lane}]
At $W=1$ and $\balpha = (A)$, \eqref{eq:local} and \eqref{eq:site} read $\psi_v = k_v^{A}$, $\zeta_v = \int_{\cX_v} k_v^{A}\,d\nu_v$ and $q_v = k_v^{A}/\zeta_v$.
With $\Ent_A(p) = (1-A)^{-1}\log\int p^{A}\,d\nu$, the identity $-\log \int p^{A}\,d\nu = (A-1)\Ent_A(p)$ gives both equalities in \eqref{eq:renyi}, at the node and at the joint law.
Theorem~\ref{thm:main} holds at every $W \ge 1$ and every real exponent vector at which $Z<\infty$, so it holds with these objects whenever $\int P^{A}\,d\nu<\infty$.
At $A = 1$ every $\zeta_v$ is $1$, so $q_v = k_v$ and every $c_v$ is zero, hence so is $\mathsf{C}_{(1)}$.
Under counting measure and at $A \ne 1$, a site divergence vanishes if and only if $\Ent_A(k_v(\cdot \mid x_{\pa(v)})) = 0$, which for a R\'enyi entropy of any order holds exactly at a point mass.
\end{proof}

\subsection{Composition regimes and a criterion}

\begin{proof}[Proof of Proposition~\ref{prop:jensen}]
With $k^{(i)}_v(x_v\mid x_{\pa(v)})=h(x_v)\exp\big(\langle\theta_v+\beta_i,T(x_v)\rangle-\Lambda(\theta_v+\beta_i)\big)$,
raising to $\alpha_i$ and multiplying over $i$ gives
\[
\psi_v(x_v,x_{\pa(v)}) = h(x_v)^{A}\exp\Big(\big\langle A\,\theta_v+\textstyle\sum_i\alpha_i\beta_i,\,T(x_v)\big\rangle-\sum_i\alpha_i \Lambda(\theta_v+\beta_i)\Big)
\]
At $A=1$ the carrier is $h$ and the exponent is $\langle\theta_v+\bar\beta,T(x_v)\rangle$, so integrating against $\nu_v$ produces $\exp\big(\Lambda(\theta_v+\bar\beta)-\sum_i\alpha_i \Lambda(\theta_v+\beta_i)\big)$.
Taking $-\log$ gives \eqref{eq:jensengap}.
For $A\neq1$ the carrier is $h^{A}$ and the pooled parameter is $A\theta_v+\bar\beta$, so the second term of \eqref{eq:jensengap} is replaced by the log-partition function of the carrier $h^{A}$ evaluated at $A\theta_v+\bar\beta$.
Differentiating in $\theta$ gives $\sum_i\alpha_i \Lambda'(\theta+\beta_i)-\Lambda'(\theta+\bar\beta)$, the Jensen gap of $\Lambda'$,
whose second-order Taylor expansion about $\theta$ is $\tfrac12 \Lambda'''(\theta)\operatorname{Var}_{\balpha}(\beta)$ with remainder of order $\|\beta\|^{3}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:gaussian}]
At $v$ the $W$ kernels are Gaussian with common variance $\sigma_v^2$ and means $b_v+m^{(i)}_v$, writing $b_v=\sum_{u\in\pa(v)}B_{vu}x_u$ for the parent contribution.
Put $M_1=\sum_i\alpha_i m^{(i)}_v$ and $M_2=\sum_i\alpha_i (m^{(i)}_v)^2$.
With $y=x_v-b_v$,
\[
\sum_i\alpha_i\big(y-m^{(i)}_v\big)^2 \;=\; A\Big(y-\frac{M_1}{A}\Big)^{2} - \frac{M_1^2}{A} + M_2
\]
so the Gaussian integral defining $\zeta_v$ converges exactly when $A>0$, and evaluating it leaves
\begin{equation}
\label{eq:gauss-site}
c_v \;=\; \frac{M_2-M_1^2/A}{2\sigma_v^2} \;+\; \frac{A-1}{2}\log(2\pi\sigma_v^2) \;+\; \tfrac12\log A
\end{equation}
Every occurrence of $b_v$ has canceled, so $c_v$ does not depend on the parents at all, $S$ is constant, $Z=e^{-S}$ is finite, and Theorem~\ref{thm:main}(vi) gives $\mathsf{C}_{\balpha}=\sum_v c_v$.
At $A=1$ the last two terms of \eqref{eq:gauss-site} vanish and $M_2-M_1^2=\sum_i\alpha_i(m^{(i)}_v-\bar m_v)^2$, which is the display.
\end{proof}

\subsection{The granularity of the node family}

\begin{proof}[Proof of Proposition~\ref{prop:no-edge-split}]
Take binary parents, the reference $x^{\circ}=(0,0)$, the point $x=(1,1)$, and exponents in the interior of $\Delta([3])$.
Choose three kernels that coincide at every parent configuration except $(1,1)$, where they are not all equal: then $c_v$ vanishes except at $(1,1)$, where it is strictly positive by Theorem~\ref{thm:main}(iv), so $\Delta_v=c_v(1,1)>0$.
Kernels that coincide except at $(1,0)$ give instead $\Delta_v=-c_v(1,0)<0$.
Any function $f(x_{u_1})+g(x_{u_2})$ has mixed second difference zero, so in either case $c_v$ admits no such representation.
\end{proof}

\subsection{Collapsing the graph}

\begin{proof}[Proof of Proposition~\ref{prop:collapse}]
Write $\nu_B=\bigotimes_{v\in B}\nu_v$.
Integrate $\prod_{v\in B}k^{(i)}_v$ over the nodes of $B$ in a reverse topological order of $G$: each node's variable then occurs in its own kernel alone, which integrates to one.
So $k^{(i)}_B$ is a probability kernel on $\cX_B$ that reads the other coordinates only through $x_{\partial B}$.
The same argument shows that $Q_B$ is also such a kernel.
The $W$ kernels $k^{(i)}_B$ share a support at every boundary configuration, because the kernels at each node do.
Regrouping the product over $V$ by blocks gives $P^{(i)}=\prod_Bk^{(i)}_B$.
Since $\partial B$ lies in the parent blocks of $B$, the laws are labeled by the acyclic quotient.

\emph{(i)} Exchanging products as in Lemma~\ref{lem:tilt}, with $x_{\partial B}$ held fixed,
\[
\prod_{i}\big(k^{(i)}_B\big)^{\alpha_i}=\prod_{v\in B}\psi_v=Q_B\,e^{-S_B}
\]
Integrating against $\nu_B$ gives $\zeta_B=\EV_{Q_B}[e^{-S_B}]$, which is positive because $S_B$ is finite, and finite by hypothesis.
The two formulas are \eqref{eq:site} at the node $B$ of the quotient.

\emph{(ii)} The divergence, $Z$ and $P^{\star}$ depend only on the laws, so the first equality is Theorem~\ref{thm:main}(i) on the quotient.
By (i), $\bar Q=\prod_BQ_B\,e^{c_B-S_B}=Q\,e^{\bar S-S}$.

\emph{(iii)} Theorem~\ref{thm:main}(i), on $G$ and on the quotient, gives
\begin{equation}
\label{eq:two-tilts}
\log\frac{Q}{P^{\star}}=S-\mathsf{C}_{\balpha},
\qquad
\log\frac{\bar Q}{P^{\star}}=\bar S-\mathsf{C}_{\balpha}
\end{equation}
so $\Div(Q\|P^{\star})=\EV_Q[S]-\mathsf{C}_{\balpha}$ and $\Div(\bar Q\|P^{\star})=\EV_{\bar Q}[\bar S]-\mathsf{C}_{\balpha}$.
Under $Q=\prod_BQ_B$ the law of $x_B$ given the blocks before it in a topological order of the quotient is $Q_B(\cdot\mid x_{\partial B})$.
Lemma~\ref{lem:chainrule} on the quotient, with $R=Q$ and $P=\bar Q$, gives
\begin{equation}
\label{eq:absorbed}
\sum_B\EV_Q\big[\Div(Q_B\|q_B)\big]=\Div(Q\|\bar Q)
\end{equation}
and $\Div(Q\|\bar Q)=\EV_Q[S-\bar S]=\EV_Q[S]-\EV_Q[\bar S]$ by (ii).
Combining the three relative entropies gives (iii).

\emph{(iv)} Let $V_1$ be the union of the blocks that contain an edge of $G$, and $V_0$ the union of the others.
For any block $B$, a node of $\partial B$ is the tail of an edge that leaves its own block, so by hypothesis it lies in $V_0$.
Hence $\bar S$ is a function of $x_{V_0}$.
If $B\subseteq V_0$, every parent of a node of $B$ lies in $\partial B$, so $S_B$ is a function of $x_{\partial B}$, and (i) gives $c_B=S_B$ and $q_B=Q_B$.
Integrating $x_{V_1}$ out of $Q$ and of $\bar Q$ therefore leaves the same law $\prod_{B\subseteq V_0}Q_B$ on $x_{V_0}$, because no boundary meets $V_1$ and each kernel $Q_B$ or $q_B$ with $B\subseteq V_1$ integrates to one.
So $\bar S$ has the same law under $Q$ as under $\bar Q$.
By \eqref{eq:two-tilts} the mean of $\log(\bar Q/P^{\star})$ under $Q$ is therefore $\Div(\bar Q\|P^{\star})$.
The mean of $\log(Q/\bar Q)$ under $Q$ is $\Div(Q\|\bar Q)$.
The negative part of the logarithm of a density ratio has mean at most $1/e$ under the law in the numerator, so the two means, each in $[0,\infty]$, add: $\Div(Q\|P^{\star})=\Div(Q\|\bar Q)+\Div(\bar Q\|P^{\star})$.
By \eqref{eq:absorbed} this is (iv).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:collapse-raise}]
Let all three variables be binary, let $\balpha=(\tfrac12,\tfrac12)$, and write $\mathrm{Ber}(p)$ for the law on $\{0,1\}$ with mass $p$ at $1$.
Give the two hypotheses the kernels $\mathrm{Ber}(0.3)$ and $\mathrm{Ber}(0.6)$ at $u$.
At $v$ let them be $\mathrm{Ber}(0.2)$ and $\mathrm{Ber}(0.7)$ when $x_u=0$, and $\mathrm{Ber}(0.4)$ for both when $x_u=1$.
At $w$ let them be $\mathrm{Ber}(0.5)$ for both when $x_u=0$, and $\mathrm{Ber}(0.2)$ and $\mathrm{Ber}(0.7)$ when $x_u=1$.
Every kernel charges both values, so the two laws are labeled by the fork.
With $d=-\log(\sqrt{0.14}+\sqrt{0.24})>0$, the site divergences are $c_v(0)=d$, $c_v(1)=0$, $c_w(0)=0$ and $c_w(1)=d$.
So $S=c_u+d$ is constant.
Theorem~\ref{thm:main}(vi) then gives $Q=P^{\star}$ and $\Div(Q\|P^{\star})=0$.

On the quotient $\{u,v\}\to\{w\}$, Proposition~\ref{prop:collapse}(i) gives $q_{\{u,v\}}(x_u,x_v)=\tilde q_u(x_u)\,q_v(x_v\mid x_u)$ with $\tilde q_u\propto q_u\,e^{-c_v}$.
The block $\{w\}$ has the barycenter $q_w$, so $\bar Q$ and $Q=P^{\star}$ differ only in the law of $x_u$, and
\[
\Div(\bar Q\|P^{\star})=\Div(\tilde q_u\|q_u)
\]
This is positive, because $q_u$ charges both values and $c_v$ is not constant. Its value is 0.00266 nats.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tree}]
Write $U(B)$ for the union of all the blocks at or below $B$.
The boundary of a block below $B$ lies in that block's parent block, which is in $U(B)$, so $\partial U(B)=\partial B$.
Collapsing the blocks in $U(B)$ into one leaves a forest, so $U(B)$ is a block of a partition with an acyclic quotient, and its affinity is
\[
\zeta_{U(B)}(x_{\partial B})=\int\prod_{v\in U(B)}\psi_v\;d\nu_{U(B)}
\]

\emph{(i)} The sets $U(D)$, $D\in\mathrm{ch}(B)$, are disjoint, and $\prod_{v\in U(D)}\psi_v$ reads the coordinates outside $U(D)$ only through $x_{\partial D}$, which lies in $B$.
By Tonelli's theorem and $\prod_{v\in B}\psi_v=\zeta_B\,q_B$,
\begin{equation}
\label{eq:message}
\zeta_{U(B)}=\int\prod_{v\in B}\psi_v\prod_{D\in\mathrm{ch}(B)}\zeta_{U(D)}\;d\nu_B=\zeta_B\,\EV_{q_B}\Big[\prod_{D\in\mathrm{ch}(B)}\zeta_{U(D)}\Big]
\end{equation}
At a block with no child block, $F_B=c_B=-\log\zeta_{U(B)}$.
By induction from the leaves, \eqref{eq:flow} and \eqref{eq:message} give $F_B=-\log\zeta_{U(B)}$ at every block, which is the block term of $U(B)$.
The sets $U(B)$ over the blocks $B$ with no parent block partition $V$, and no boundary of a block in one of them meets another, so $Z=\prod_B\zeta_{U(B)}$ and $\mathsf{C}_{\balpha}=\sum_BF_B$ over these blocks.

With one variable $x_B$ and one factor $\prod_{v\in B}\psi_v$ at each block, \eqref{eq:message} is the update of the sum-product algorithm, and $\zeta_{U(D)}=e^{-F_D}$ is the message that the factor of $D$ sends to the variable of its parent block.

\emph{(ii)} By \eqref{eq:gap-coupling}, $\log\EV_{q_B}[e^{-\sum_DF_D}]=K_B+\sum_D\log\EV_{q_B}[e^{-F_D}]=K_B+\sum_D\big(J_{B\to D}-\EV_{q_B}[F_D]\big)$.
Substituting this in \eqref{eq:flow} gives (ii).

\emph{(iii)} Jensen's inequality for the strictly convex function $e^{-\,\cdot}$ gives $\log\EV_{q_B}[e^{-F_D}]\ge-\EV_{q_B}[F_D]$, with equality exactly when $F_D$ is $q_B$-almost surely constant.

\emph{(iv)} Fix a topological order of the blocks and a block $B$.
Every block comes after its parent block, so the blocks after $B$ are the disjoint union of the sets of blocks in $U(D)$, where $D$ runs over the blocks after $B$ whose parent block is $B$ or comes before $B$, or that have no parent block.
Integrating $\prod_v\psi_v$ over the blocks after $B$ therefore leaves $\prod_v\psi_v$ over $B$ and the blocks before it, times the product of these $\zeta_{U(D)}$.
Integrating over $B$ as well replaces the factors $\prod_{v\in B}\psi_v\prod_{D\in\mathrm{ch}(B)}\zeta_{U(D)}$ by $\zeta_{U(B)}$ and leaves the other factors, which do not involve $x_B$.
The conditional law of $x_B$ under $P^{\star}$ is the ratio of the two, and by \eqref{eq:message}
\[
\frac{\prod_{v\in B}\psi_v\prod_{D\in\mathrm{ch}(B)}\zeta_{U(D)}}{\zeta_{U(B)}}=\frac{q_B\,e^{-\sum_DF_D}}{\EV_{q_B}\big[e^{-\sum_DF_D}\big]}=r_B
\]
So $\log(q_B/r_B)=\sum_DF_D+\log\EV_{q_B}[e^{-\sum_DF_D}]$, whose mean under $q_B$ is $\sum_DJ_{B\to D}+K_B$ by \eqref{eq:gap-coupling}.

\emph{(v)} By (iv), $P^{\star}$ is labeled by the quotient with the kernels $r_B$, and under $\bar Q$ the law of $x_B$ given the blocks before it is $q_B(\cdot\mid x_{\partial B})$.
Lemma~\ref{lem:chainrule} on the quotient, with $R=\bar Q$ and $P=P^{\star}$, gives $\Div(\bar Q\|P^{\star})=\sum_B\EV_{\bar Q}[\Div(q_B\|r_B)]$, which is (v) by (iv).
Both sides of (v) may be infinite: by (iv) the bracket in (v) is a relative entropy, so its mean exists in $[0,\infty]$.
\end{proof}

\paragraph{The size of the blocks.}
A tree decomposition of an undirected graph attaches a set of its nodes to each vertex of a tree, so that every node and every edge lies inside some set and the sets that contain a given node are connected in the tree.
The treewidth is the size of the largest set, minus one, at its least over all tree decompositions.
An edge of the moralized graph joins a node to one of its parents, or two parents of one node.
Let $\mathcal{B}$ be a tree of blocks, and attach the set $B\cup\partial B$ to each block $B$.
A node $v\in B$ and its parents lie in $B\cup\partial B$, so every node and every edge of the moralized graph lies inside one of these sets.
The sets that contain a given node of $B$ are that of $B$ and those of some child blocks of $B$, which are adjacent to $B$ in the quotient, so they are connected.
Joining the trees of the quotient by edges that close no cycle therefore gives a tree decomposition of the moralized graph, so its largest set has more nodes than the treewidth.
Summing over $\cX_B$ at every boundary configuration takes as many terms as $B\cup\partial B$ has joint states, which is the size of the table that a junction tree with the same sets keeps there.
A tree of blocks is a tree-partition of the moralized graph, a notion introduced independently by Seese and by Halin~\cite{wood2009treepartitionwidth}.
The boundary of a block lies in its parent block, so twice the size of the largest block is at least the treewidth plus one, a bound credited to Seese in~\cite{wood2009treepartitionwidth}.

\begin{proof}[Proof of Proposition~\ref{prop:neighborhood}]
No edge of $G$ enters $N$ from $V\setminus N$, so the quotient of $G$ by the partition $\{N,V\setminus N\}$ has at most the edge from $N$ to $V\setminus N$, and $\partial N$ is empty.
Integrating $P^{(i)}$ over $x_{V\setminus N}$ removes the kernels at $V\setminus N$, as in the proof of Proposition~\ref{prop:collapse}, so $P^{(i)}_N=\prod_{v\in N}k^{(i)}_v$.
These densities share a support and every $v\in N$ keeps its parents in $G[N]$, so they are labeled by $G[N]$.
At the node $N$ of the quotient the site divergence is the constant $\mathsf{C}_{\balpha}(P^{(1:W)}_N)$ and the local barycenter kernel is $P^{\star}_N$.
Both block affinities are positive, as in the proof of Proposition~\ref{prop:collapse}(i), and finite by hypothesis.
If no edge of $G$ runs from $N$ to $V\setminus N$, add that edge to the quotient: the laws are labeled by the larger graph as well, with a kernel at $V\setminus N$ that does not read $x_N$.
Corollary~\ref{cor:twostage} on the quotient is then \eqref{eq:neighborhood}, with both sides equal to $-\infty$ when $Z$ is infinite.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:forward}]
Let $2\le j\le n$.
The set $N_{j-1}$ contains the parents of each of its nodes.
It is a nonempty proper subset of $N_j$ with complement $B_j$.
The boundary of $B_j$ lies in $N_{j-1}$, so its block term is the same in $G[N_j]$ as in $G$.
Descending from $j=n$, where $N_n=V$, Proposition~\ref{prop:neighborhood} on $G[N_j]$ labels the marginals on $N_{j-1}$ by $G[N_{j-1}]$ with the kernels of $G$, and gives $\mathsf{C}_{\balpha}(P^{(1:W)}_{N_j})=\mathsf{C}_{\balpha}(P^{(1:W)}_{N_{j-1}})+\Gamma_j$.
Also $\mathsf{C}_{\balpha}(P^{(1:W)}_{N_1})=c_{B_1}=\Gamma_1$, and summing gives the first claim.
If $\balpha\in\Delta([W])$, Theorem~\ref{thm:main}(iv) at the node $B_j$ of the quotient gives $c_{B_j}\ge0$, with equality at a boundary configuration exactly when the block kernels with $\alpha_i>0$ agree there.
So the mean of $e^{-c_{B_j}}$ in \eqref{eq:forward} is at most one, with equality if and only if $c_{B_j}=0$ at $P^{\star}_{N_{j-1}}$-almost every boundary configuration.
\end{proof}

\subsection{Grouping the laws}

\begin{proof}[Proof of Proposition~\ref{prop:grouping}]
\emph{(i)} By definition $M_g=e^{\mathsf{C}_g}\prod_{i\in g}(P^{(i)})^{\alpha_i/A_g}$, so
\[
\prod_gM_g^{A_g}=e^{\sum_gA_g\mathsf{C}_g}\prod_{i=1}^{W}(P^{(i)})^{\alpha_i}
\]
Integrating against $\nu$ and taking minus the logarithm gives the identity.
Dividing each side by its integral gives the mixture.

\emph{(ii)} Every $A_g$ is positive, so the exponents $\alpha_i/A_g$ of a group lie in a simplex, and so do $\mathbf{A}$ and, by hypothesis, $\balpha$.
At exponents in a simplex, H\"older's inequality makes the divergence of probability densities non-negative.

\emph{(iii)} Fix a group $g$ and write $\phi_v(x_v,x_{\pa(v)})=\prod_{i\in g}k^{(i)}_v(x_v\mid x_{\pa(v)})^{\alpha_i/A_g}$, so that $\prod_v\phi_v=\prod_{i\in g}(P^{(i)})^{\alpha_i/A_g}$.
Fix a topological order of $G$.
The parents of a node are pairwise joined, so all of them but the last in this order are parents of the last.
From the last node back, set
\[
\mu_v(x_{\pa(v)})=\int_{\cX_v}\phi_v\prod_{w}\mu_w\,d\nu_v
\]
with $w$ ranging over the nodes whose last parent is $v$.
Each such $\mu_w$ reads only $x_v$ and coordinates of $x_{\pa(v)}$.
By induction from the last node back, $\mu_v\le1$ by H\"older's inequality, and $\mu_v>0$ because the $W$ kernels at $v$ share a support.
So $\phi_v\prod_w\mu_w/\mu_v$ is a probability kernel at $v$, with the support shared by the $W$ kernels.
In the product of these kernels over all nodes, the function $\mu_v$ of every node with a parent cancels.
Of the functions $\mu_v$, only those of the nodes without a parent are left, and these are constants, so the product is proportional to $\prod_v\phi_v$.
The product of these kernels along $G$ integrates to one, so it is $M_g$.
Every $M_g$ is positive exactly on the common support of the laws.
\end{proof}

\section{Localizing disagreement in genomic models}
\label{app:genomic-examples}

These examples extend Section~\ref{sec:evaluation}.

\subsection{Regulatory sequence}
\label{sec:eval-body-sequence}

Kernel families fitted per class on five human regulatory-sequence datasets are hypotheses labeled by a position graph in which each position's parents are the $k$ preceding positions.
The datasets are three promoter tasks (promoter, non-promoter) and a splice task (donor, acceptor, neither) from the genome-understanding evaluation suite~\cite{zhou2023}, and an enhancer task (enhancer, negative control) from~\cite{gresova2023genomicbenchmarks}.
Two promoter tasks use core promoters, with and without a TATA box, while the third uses 300-base promoters.
Transfer matrices over the $4^{k}$ parent states give every term exactly (Figure~\ref{fig:sequence-ledger}).
The node-local terms place the splice and core-promoter contrasts at their defining elements: the acceptor and donor dinucleotides of a splice junction; the TATA box about 30 bases upstream of the transcription start site and the initiator at the start site of TATA-free promoters~\cite{haberle2018eukaryotic}.
In enhancers they pick out no position in particular.
In TATA promoters at order two, the largest single term falls at the start site, but the TATA box has the larger share of the node-local sum.
Splice classes differ almost entirely in where bases sit, while enhancers differ from their negative controls almost entirely in which bases occur (Figure~\ref{fig:sequence-ledger}(b)).
The interaction vanishes at order zero, where the graph has no edges.
For most contrasts it grows with the order.
In every contrast the interaction is at most a few percent of the node-local sum, so the node-local audit of Theorem~\ref{thm:main}(iii) is nearly exact on these models (Appendix~\ref{sec:eval-genomic}).
Appendix~\ref{app:forward} works the forward increments out on the TATA-promoter contrast.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/sequence-ledger.pdf}
\caption{\textbf{On fitted regulatory-sequence models, the node-local terms of the splice and core-promoter contrasts peak at the splice junction, the TATA box and the transcription start site.}
The hypotheses are order-$k$ kernels fitted per class and labeled by the position graph (top left), in which each position has the $k$ positions before it as parents; the box marks one node family at $k=2$.
Every value is exact.
The interaction is a few percent of the node-local sum at most.
(a) The share of the node-local sum $\EV_Q[S]$ at each position under order-2 position-specific kernels, for splice sites (within 60 bases of the junction, with the acceptor's AG and the donor's GT marked), TATA and TATA-free promoters (from the transcription start site, TSS) and enhancer windows. The line over the TATA track is $\EV_{P^{\star}}[c_v]$, the term weighted by the global mixture, divided by the same sum.
(b) The divergence under position-specific and under composition-only order-0 kernels; the 300-base promoters are a third promoter task.
(c) The interaction $\Div(Q\|P^{\star})$ as a percentage of $\EV_Q[S]$ under position-shared kernels, against the order $k$.}
\label{fig:sequence-ledger}
\end{figure}

\subsection{A reference gene regulatory network}
\label{sec:eval-body-grn}

The CollecTRI collection of curated transcription-factor targets~\cite{mullerdott2023expanding} becomes a directed acyclic graph once the transcription factors are its sources and every other target keeps its annotated regulators.
Its hypotheses are the cell types of a benchmark that measures gene expression and chromatin accessibility in the same bone-marrow cells~\cite{luecken2021sandbox}, each fitted as a detection rate per regulator and a logistic kernel per target (Figure~\ref{fig:grn-ledger}).
The graph has 677 regulators and 2{,}981 targets.
One target's 181 regulators put the treewidth of the moralized graph at 181 or more, so the divergence comes from ancestral draws of the edgewise barycenter, whose error is graded against exact enumeration on 16-regulator sub-networks (Appendix~\ref{sec:eval-grn}).
Three contrasts are reported: CD14$^{+}$ monocytes against naive B cells, proerythroblasts against erythroblasts, and CD14$^{+}$ against CD16$^{+}$ monocytes.
Their divergences exceed the floor set by two disjoint samples of one cell type by factors of 8.5 to 23, and the floor set by two of its donors by factors of 2.3 to 6.2.
The regulators' own detection accounts for 16 to 21 percent of the node-local sum, and the targets' detection given the regulators for the remaining share.
Almost all of the target part is present where no regulator is detected: it lies in the targets' baseline detection, since the fitted regulator weights differ between cell types barely more than between two samples of one.
The target families with the largest terms include canonical markers of the cell types compared, among them MS4A1, which encodes CD20, against naive B cells and FCGR3A, which encodes CD16, between two monocyte subsets.
The interaction is under one percent of the node-local sum in each of the three cell-type contrasts, so on these fitted kernels the divergence is nearly the node-local sum.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/grn-ledger.pdf}
\caption{\textbf{On a reference gene regulatory network, most of each cell-type contrast lies in the target genes' baseline detection.}
The hypotheses are cell types of a bone-marrow single-cell benchmark, each fitted as a detection rate per regulator and a logistic kernel per target on the network of curated transcription-factor targets.
(a) The divergence of three contrasts and of two floors, two disjoint samples of one cell type and two of its donors; the 95\% bootstrap intervals, over the ancestral draws alone, are narrower than the markers.
(b) For the same three contrasts and two floors, the node-local sum split into the regulators' own detection, the targets' site divergences where no regulator is detected, and the remainder of the target part.
(c) The target families with the largest terms between CD14$^{+}$ monocytes and naive B cells (right), each joined to up to three of its annotated regulators (left), those whose own detection differs most; color is the site-divergence term of each node.
(d) Every target family's term $\EV_Q[c_t]$ down to $10^{-4}$ nats, in decreasing order, for the three contrasts and the two floors.}
\label{fig:grn-ledger}
\end{figure}

\FloatBarrier
\section{Knockdowns grouped along a network of gene function}
\label{sec:grouping-knockdowns}

We use the split in Section~\ref{sec:grouping} to test groups proposed independently of the expression measurements.
The part kept is the divergence between group mixtures in Proposition~\ref{prop:grouping}(i).

In a pooled screen by CRISPR interference, each cell has one gene knocked down, and the cell's transcripts are counted.
The cells of a knockdown are draws from one law, so a screen compares as many laws as it has knockdowns.
A network of gene function proposes groups for them, and the part kept shows how much of the difference between the knockdowns survives when each group is treated as one.

Two screens of K562 leukemia cells are read~\cite{replogle2022mapping}, one of genes essential for growth and one of all expressed genes, from which the strongest knockdowns are taken.
Each knockdown's law is fitted, on at most 2{,}000 expressed genes, each at three levels of expression, to one tree over the genes that is learned from unperturbed cells~\cite{chow1968approximating}.
Half of each knockdown's cells, drawn at random, are scored, and the other half helps to set strength aside.
All exponents are equal.
On a tree, every divergence in the split takes one pass of the recursion \eqref{eq:flow}.
Knockdowns differ first in how strongly they act, so strength is set aside before any grouping.
Each law loses its component along the mean response to all knockdowns.
It then loses the part predicted from the size of its effect, the counts per cell, the number of cells and the gene's mean effect on growth in cancer lines.
The divergence is estimated at 11.05 nats among the 1{,}188 knockdowns of the first screen and at 3.72 among the 784 of the second, and 5.82 and 2.45 nats are left once strength is set aside.
The shares below are shares of what is left.

The network is co-essentiality: two genes are near when the same cancer cell lines depend on them for growth~\cite{tsherniak2017defining,wainberg2021genome}.
It is computed here without the line that is screened and uses no transcripts.
Ward linkage on this network joins the knockdowns into a hierarchy, which is cut at a quarter as many groups as knockdowns.
The gain of the network is the share kept by its groups less the share kept when knockdowns that are alike trade places, a shuffle that leaves the sizes of the groups as they are.
Knockdowns count as alike, in turn, by the divergence that each has left, by each of the four measures of strength, and by the responses that go with strength, the directions along which the laws vary with these measures in the cells that are not scored.
A rule for judging the gain was fixed before any network was scored.
Its main condition is that the gain over each of these six kinds of shuffles exceed a margin by two standard errors.
The margin is 5 points, hundredths of the divergence left, above 300 knockdowns and 10 below.
Over the first of these kinds, the network must also gain more, by two standard errors, than groups formed by the measures of strength.
The rule must be met in the main run of a screen and in two repeats: one on genes at least a megabase apart, so that the result does not rest on neighbors on a chromosome, and one with the counts of every cell drawn down to the same depth.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/intervention-grouping.pdf}
\caption{\textbf{In K562 cells and in T cells, knockdowns grouped along the co-essentiality network keep more of what tells them apart than matched shuffles do.}
(a), (b) The divergence kept between the groups of two K562 screens once strength is set aside, in nats and on each panel's own scale, as the knockdowns are joined, from each on its own (left) to a single group (right).
The gray line is the mean over the shuffles and the gray band covers their central 95\%, for the kind of shuffles over which the network gains least, the one among knockdowns alike in the responses that go with strength.
The pale bands around two of the curves span two standard errors on either side.
The thin vertical line marks a quarter as many groups as knockdowns.
(c) The gain at that line over the kind of shuffles, among the six, for which the gain less two standard errors is smallest, in percent of the divergence left and with two standard errors on either side, for each knockdown screen and, except in RPE1, its two repeats.
The third row reads the first screen along the map of genetic interactions in HAP1 cells.
The short bar in each row marks the margin, 5 points above 300 knockdowns and 10 below, which the whole whisker must clear.
Standard errors come from a jackknife over cells, and that of a gain adds the spread over the shuffles.
Table~\ref{tab:intervention-runs} lists every run.}
\label{fig:intervention-grouping}
\end{figure}

In the first screen, the 297 groups of the network keep 40.0\% of the divergence, against 24.3\% when knockdowns with as much left trade places.
The smallest gain, over the shuffles among knockdowns alike in the responses that go with strength, is 8.8 points with a standard error of 0.7 (Figure~\ref{fig:intervention-grouping}(a)).
In the second screen, 196 groups keep 39.5\% against 25.6\%, with a smallest gain of 9.6 points and a standard error of 0.7 (Figure~\ref{fig:intervention-grouping}(b)).
The rule is met in both screens and in all four repeats (Figure~\ref{fig:intervention-grouping}(c)).
The two screens share 388 scored knockdowns.
Among the other 396 of the second, neither condition holds: the gain is 4.3 points with a standard error of 2.0, while groups formed by the four measures of strength together gain 9.7.
For scale, groups learned from the other half of each screen's own cells keep 69.2\% and 42.2\%, and groups along curated pathways and complexes 52.4\% and 39.3\%~\cite{milacic2024reactome,tsitsiridis2023corum}.
Groups formed by the size of the effect alone keep 40.1\% and 33.0\%, but about as much, 36.5\% and 33.1\%, when knockdowns with as much left trade places.
So a share is read against its own shuffles (Table~\ref{tab:intervention-shuffles}).

The result repeats in primary cells.
In CD4$^+$ T cells of four donors, two of them scored, eight hours after stimulation~\cite{zhu2026genomescale}, 182 groups of 730 knockdowns of essential genes along the same network keep 34.9\% of what is left, against 26.2\% when knockdowns with as much left trade places.
The gain is again smallest over knockdowns alike in the responses that go with strength, 8.1 points with a standard error of 1.0, and this run meets the rule in full.
Its two repeats meet it for the other five kinds of shuffles, while over this kind their gains, 6.6 and 6.1 points with standard errors of 1.0 and 0.8, fall just short (Figure~\ref{fig:intervention-grouping}(c)).
The responses are read here from single genes.
When they are read from pairs of genes as well, only the repeat a megabase apart clears the margin in T cells, and the first K562 screen falls just short at equal depth.
In T cells, groups learned from the other two donors keep 36.4\%, groups along curated pathways and complexes 32.6\%, and groups formed by the size of the effect alone 38.0\%, against 36.1\% when knockdowns with as much left trade places.

A second network is the map of genetic interactions in HAP1 cells~\cite{billmann2026global}, on which two genes are near when, across screens of cells that already lack another gene, their losses change growth beyond expectation in the same way.
It pairs genes that share a pathway or complex less often than co-essentiality does (Appendix~\ref{sec:eval-interventions}).
Among the 1{,}153 knockdowns of the first screen with a profile on this map, its groups keep 31.3\%, against 23.7\% when knockdowns with as much left trade places.
Its gain clears the margin over five of the six kinds of shuffles in the main run, and over none of them in the two repeats.
On the second screen, where one run was made, its groups keep 31.6\% against 25.0\%, and the rule is not met.

Along co-essentiality, the gain in two smaller screens stays below the margin of 10 points set for their size.
Over the six kinds of shuffles it runs from 3.6 to 6.1 points among 139 knockdowns in H1 stem cells, and from 0.2 to 2.4 among 60 in RPE1 cells (Figure~\ref{fig:intervention-grouping}(c)).
Groups along curated pathways and complexes gain little there as well, keeping 32.2\% in H1 and 25.8\% in RPE1 against 27.0\% and 23.5\% when knockdowns with as much left trade places.
The margin of 10 points is also missed when 225 drugs are grouped by shared targets, with gains of 3.1 to 4.3 points.
Each drug is read from one well of a pool of cancer lines~\cite{zhang2025tahoe}, so one law is one well and the divergence also includes the differences between wells.
Appendix~\ref{sec:eval-interventions} gives the protocol, every run and the groups behind these shares.

\section{Evaluation detail}
\label{sec:evaluation-detail}

This appendix extends Sections~\ref{sec:vanishing}, \ref{sec:granularity}, \ref{sec:eval-body-cost} and~\ref{sec:evaluation} and Appendices~\ref{app:genomic-examples} and~\ref{sec:grouping-knockdowns}.
Wall-clock times are single-machine measurements.

\subsection{Real regulatory sequence classes}
\label{sec:eval-genomic}

\begingroup
\sloppy
Kernel families fitted to real regulatory sequence classes supply the theorem's hypotheses directly.
Each class of a labeled dataset yields order-$k$ Markov kernels over the four-letter alphabet, either position-specific or position-shared, so all classes are labeled, in the sense of Section~\ref{sec:setup}, by the graph in which each position's parents are the $k$ preceding positions.
Every term of Theorem~\ref{thm:main} is then computed exactly by transfer matrices over the $4^{k}$ parent states, with no sampling and no approximation.
Five human datasets are used.
Two core-promoter tasks, for promoters with and without a TATA box, and a 300-base promoter task all come from the genome-understanding evaluation suite~\cite{zhou2023}.
A three-class splice task from the same suite (donor, acceptor, neither) is the multi-way case.
The fifth dataset, the human\_enhancers\_cohn set of~\cite{gresova2023genomicbenchmarks}, sets enhancer windows against negative controls.
Each promoter task sets promoters against non-promoters.
In the task with a TATA box the non-promoters are genomic windows that contain a TATA motif, in the task without one they are promoter sequences in which segments were replaced by random bases, and the 300-base task pools both kinds.
Kernels are fitted on the shipped training splits by Laplace-smoothed counts, from 4{,}904 to 47{,}356 sequences per task, with no sequence dropped for alphabet violations and no fitted family underperforming its order-zero counterpart on the held-out split.
The smoothing constant is a pseudo-count of 1 for each letter in each context.
The core-promoter task with a TATA box is also fitted at smoothing constants of a tenth and 10.
For each kernel family, order and smoothing constant at which a task is fitted, the task has one contrast of its classes against one another and one contrast of each class against the task's pooled data.
The orders run from zero to two in the position-specific family and from zero to five in the position-shared family.
A position-shared family of order $k$ keeps position-specific kernels of lower order at its first $k$ positions.
Every contrast takes uniform exponents.

\paragraph{The localization of class information.}
The per-position attribution $\EV_Q[c_v]$ locates the differences among each task's classes along the sequence; the shares below are those of the class-against-class contrasts under position-specific order-zero kernels.
On the splice task the profile is extreme: 86\% of the total attribution falls in the top tenth of positions, peaked at the central junction, indices 198 to 201 of the 400-base window.
There the acceptor dinucleotide AG (indices 198--199) occurs in 0.99 of the acceptor training sequences.
The donor dinucleotide GT (indices 200--201) occurs in 0.98 of the donor training sequences.
On TATA-containing core promoters, 59\% of the attribution falls in the top tenth of positions and the profile peaks 29 bases upstream of the transcription start site, inside the canonical TATA window~\cite{haberle2018eukaryotic}; the peak does not move as the smoothing constant varies over two orders of magnitude.
At order two, the order of Figure~\ref{fig:sequence-ledger}(a), the largest term is at the start site at each of these smoothing constants.
On the TATA-free counterpart the concentration drops to 30\% and the peak sits within two bases of the start site, at the initiator element.
Enhancer windows are the opposite extreme: 13\% against the 10\% of a perfectly uniform profile, so the information that separates enhancers from negative controls is spread along the whole window.
The estimator behind all four profiles is one counting pass per class and one exact recursion per contrast.

\paragraph{Position against composition.}
Computing each contrast under a position-specific and under a position-shared family separates two kinds of class information.
On the splice task the three-way divergence under position-specific order-zero kernels is 2.77 nats, while the position-shared value is 0.036 nats: the classes differ by where bases sit and barely at all by which bases occur.
Enhancers invert this, at 1.49 against 1.46 nats, so nearly all enhancer information is compositional.
The promoter tasks fall between these extremes.
Under position-shared kernels the 300-base promoter contrast grows steadily with order, from 0.72 nats at order zero to 1.60 at order five. At each order above zero, class information beyond composition is added to this contrast by one more preceding base.

\paragraph{The loss from locality on fitted sequence models.}
In every contrast with context, at order one or more, the interaction term is positive and small: it is 4.3\% of the node-local sum at its largest (TATA promoters, order-2 position-specific kernels at the lightest smoothing).
It is below 1\% in 134 of those 154 contrasts.
The node-local audit of Theorem~\ref{thm:main}(iii) is therefore nearly exact on this substrate.
The decompositions of Theorem~\ref{thm:main}(ii) and (iii) nearly coincide.
At order zero, in either family, the chain has no edges, so the interaction vanishes across all 44 such contrasts, the case of Corollary~\ref{cor:tensor}.
Above order zero, context couples adjacent node families.
The interaction grows with the order $k$ in 40 of the 44 series of contrasts that differ only in $k$.

\paragraph{The half-variance approximation to the interaction.}
Among the 154 contrasts whose interaction does not vanish, 152 have $\tfrac12\operatorname{Var}_Q(S)$ within 10\% of the exactly computed $\Div(Q\|P^{\star})$, so the second-order term of the expansion \eqref{eq:cumulant} accounts for essentially the entire interaction on this substrate.
The two exceptions have the largest and the fourth-largest ratio of interaction to node-local sum.
They contrast one class of the TATA-promoter task with the pooled data under position-specific order-2 kernels, at the two lighter smoothings; the class-against-class contrasts at the same order and smoothing stay within 10\%.
In the two exceptions, the half-variance overshoots the interaction by 17\% and 13\%.
The local ledger of these two contrasts is strongly skewed under $Q$, with skewness 2.3 and 2.2.
Together, the third- and fourth-order terms of \eqref{eq:cumulant} account for 96\% and 98\% of the two overshoots.

\paragraph{The sampling estimator against exact truth on real data.}
On the 300-base promoter task under position-shared kernels of order two, the exact divergence is 1.409 nats.
With 100,000 ancestral draws from the edgewise barycenter, the estimate has an error of $8.4\times10^{-5}$, against a self-reported standard error of $1.4\times10^{-4}$.
That self-report agrees with the value computed from the exact $\chi^{2}(P^{\star}\|Q)$ to three digits.
The interaction is recovered to $2.6\times10^{-7}$, inside its own reported standard error of $4.3\times10^{-6}$.
The whole run, including dataset loading and 198 exact contrasts, takes 44 seconds on a CPU.
\endgroup

\subsection{A reference gene regulatory network}
\label{sec:eval-grn}

\begingroup
\sloppy
The CollecTRI collection of curated transcription-factor targets~\cite{mullerdott2023expanding} lists signed regulator-to-target interactions for 1{,}186 human transcription factors; the release used here names 1{,}176 single factors once its complex entries are set aside.
Its regulator-to-regulator layer, among 1{,}055 of those factors, contains one strongly connected component of 746, so no acyclic orientation of it is principled, and that layer is left out: every transcription factor is a source. Every other target keeps its annotated regulators.
The hypotheses are cell types of the bone-marrow multiome benchmark of~\cite{luecken2021sandbox}, read from its gene-expression modality.
Cells with fewer than 1{,}000 transcripts are dropped, the remaining cells are thinned at random to exactly 1{,}000, and a gene's state is whether it is detected.
The cells of each type are subsampled to 1{,}500. A regulator's kernel is its detection rate smoothed by a pseudo-count of $0.5$ on each of its two states.
A target's kernel is a logistic model of its detection given the states of its regulators, fitted by maximum likelihood with a penalty of half the squared norm of its regulator weights and none on its intercept.
A target detected in none or all of a group's cells keeps a smoothed detection rate, as a regulator does.
Genes detected in at least 1\% of the cells of some group enter the graph, apart from 351 targets whose regulators all fall below that threshold.
The graph then has 677 regulators, 2{,}981 targets and 13{,}128 edges; 58\% of the targets have two or more regulators.
Every contrast weights its cell types equally.

\paragraph{The sampler against exact truth.}
One target has 181 regulators, and moralization joins that family of 182 nodes into a clique, so the treewidth is at least 181; a min-degree elimination order reaches width 300.
The divergence is therefore available only from ancestral draws of the edgewise barycenter, $16{,}384$ for each contrast. The sampler is graded where an exact value exists.
For each contrast, the 16 regulators with the most targets and every target they regulate form a sub-network of 1{,}994 targets whose $2^{16}$ regulator configurations are enumerated exactly, with kernels refitted on the same cells.
A contrast's readings are reported only when its sampled divergence lies within two of its own standard errors of the enumerated value, a rule fixed before the run.
The three cell-type contrasts and the two floors reported below lie at 0.4 to 1.8 standard errors.

\paragraph{Each contrast against its floors.}
Two floors are measured on groups of the same size: two disjoint random samples from the 9{,}175 CD14$^{+}$ monocytes, which set the within-type floor, and the CD14$^{+}$ monocytes of the two donors that contribute the most of them.
The within-type floor is $\mathsf{C}=1.554$ nats and the two-donor floor is $5.824$.
Monocytes against naive B cells give $36.17$, 23 times the within-type floor.
Proerythroblasts against erythroblasts give $15.10$, which is 9.7 times the within-type floor, 13.5 nats above that floor and 2.6 times the two-donor floor.
The CD14$^{+}$ against the CD16$^{+}$ monocyte subsets give $13.29$, which is 8.5 times the within-type floor, 11.7 nats above that floor and 2.3 times the two-donor floor.
The bootstrap intervals, narrower than $0.02$ nats, measure only the Monte Carlo error of the draws; the within-type floor measures the error of fitting the kernels.
The within-type floor's per-target terms rise with the number of annotated regulators (Pearson correlation 0.74), so a heavily annotated target has a larger floor.
The two-donor floor's largest target terms include mitochondrial transcripts (MT-CO1, MT-ATP6, MT-ND3), hemoglobin transcripts (HBB, HBD, HBA1) and interferon-responsive genes such as TYMP and EPSTI1.
The mitochondrial and hemoglobin transcripts account for 9.4\% of its target part.

\paragraph{Regulators against targets.}
The local ledger separates the regulators' own states from the targets' detection given them, because the two are different node families.
The regulators' families account for 16\% to 21\% of the node-local sum in the three cell-type contrasts, and the targets' families for the remaining share.
Evaluated where no regulator is detected, the targets' site divergences already give 96\% to 98\% of the target part.
That part lies in the targets' baseline detection: pooling the fitted regulator weights across the two cell types changes it by 3.5\% at the largest, while pooling the targets' intercepts reduces it to between 1.0 and 1.6 nats, the size of the within-type floor's whole target part.
At a depth of 1{,}000 transcripts, a group's median regulator is detected in 2.8\% to 4.3\% of its cells.
A fitted weight's spread is its standard deviation over the two fits, half the absolute difference of its two values.
Between cell types the weights vary by a median spread of 0.14 to 0.16, barely more than between the two samples of the within-type floor, at 0.13.
Against naive B cells, the regulators whose own detection separates the cell types most are BACH2, EBF1 and PAX5, and the target families with the largest terms are AFF3, FCRL1, VCAN, ARHGAP26, LRMDA, IGHM and MS4A1, which encodes CD20.
Between the two monocyte subsets the leading target families are MTSS1, VCAN and FCGR3A, which encodes CD16, and between proerythroblasts and erythroblasts they are SLC4A1, HBD, HEMGN, CDK6 and CA2.
The 15 largest target terms account for 16\% to 18\% of each contrast's target part, so the contrast is spread over many targets.
Monocytes against naive B cells exceed both floors at every rank of the ordered target terms except the last five, where targets undetected in both cell types give zero.

\paragraph{The interaction and the estimator's report.}
The interaction $\Div(Q\|P^{\star})$ is between 0.38\% and 0.86\% of the node-local sum in the three cell-type contrasts, or 0.06 to 0.18 nats.
On the within-type floor it is 4.3\%, or 0.07 nats.
On these fitted kernels the node-local audit of Theorem~\ref{thm:main}(iii) is therefore nearly exact.
Half the variance of the local ledger under $Q$ exceeds the interaction by 15\% to 31\%, so at these dispersions the second-order term of the cumulant expansion~\eqref{eq:cumulant} overstates the interaction.
The strain on the estimator is the relative variance of its weights $e^{-S}$.
The estimator reports that strain through $\chi^{2}(P^{\star}\|Q)$, between 0.09 and 0.29 in those contrasts, with effective sample fractions from 0.78 to 0.91.
The effective sample fraction is the effective sample size of the $N$ draws under the weights $e^{-S}$, divided by $N$.
It equals $1/(1+\hat\chi^{2})$ for the plug-in estimate $\hat\chi^{2}$ of $\chi^{2}(P^{\star}\|Q)$.

\paragraph{The scope of the reading.}
Every value is exact or sampled for the fitted kernels, so it measures a difference between fitted models.
Within each fitted model the regulators are independent, because the regulator-to-regulator layer was left out.
A detection state is a coarse reading of expression.
Thinning equalizes transcript totals but not their allocation across genes: mean regulator detection is 0.070 in erythroblasts, 0.082 in proerythroblasts and 0.100 in CD14$^{+}$ monocytes, so a global shift in detection contributes to the erythroid contrast.
\endgroup

\subsection{Published network topologies}
\label{sec:eval-bnrepo}

\begingroup
\sloppy
Published Bayesian networks put the accounting on real topologies at scale.
Seven networks from the repository hosted with the bnlearn package~\cite{scutari2010bnlearn} span 27 to 1{,}041 nodes, among them the ALARM monitoring network~\cite{beinlich1989alarm} and MUNIN, the largest.
The hypotheses at each network are its published conditional probability tables against tables refitted on $n$ records for $n\in\{10^{2},10^{3},10^{4}\}$, the first $n$ of one sample of $10^{4}$ ancestral draws, and against a refit on a conditioned subgroup of that sample.
On two networks a three-way contrast sets the published tables, the refit at $n=10^{3}$ and the subgroup refit against one another.
Every contrast takes uniform exponents.
A refit adds a pseudo-count of 1 to the count of each outcome at each parent configuration.
On ALARM four further refits combine a pseudo-count of a tenth or of 10 with 100 or 1{,}000 records.
Except where stated, every table is mixed with the uniform law at weight $10^{-6}$ because the published networks contain structural zeros and Section~\ref{sec:setup} requires a common support.
On the largest network, further refits at $n=10^{3}$ vary that weight from $10^{-8}$ to $10^{-4}$ or the pseudo-count from a tenth to 10.
The ledger then attributes estimation error and subgroup shift to node families, each family's share estimated from draws of the edgewise barycenter; the terms of Figure~\ref{fig:ai-ledger}(a) and of the known-answer check below are exact.

\paragraph{Exact truth at up to 1{,}041 nodes.}
Computing $\mathsf{C}_{\balpha}$ exactly means summing $\prod_i (P^{(i)})^{\alpha_i}$ by variable elimination on the moralized graph, the computation that Section~\ref{sec:locality} identifies as exponential in the treewidth.
Min-fill elimination succeeds on every network here, with frontier tables of up to $1.7\times10^{7}$ states against node-family tables of at most $1{,}188$.
That is a separation of more than four orders of magnitude in the objects handled.
At the network with the largest frontier table the separation reaches five orders of magnitude.
At these widths both routes remain cheap in absolute terms.
Elimination takes at most 2.5 seconds per contrast, after a min-fill ordering that is computed once per network and takes 3.2 seconds at the longest.
The sampler's median time per contrast is 2.4 seconds at the longest.
Every sampled estimate of the divergence below is therefore judged against exact truth, at every network including the largest.
The same comparison is repeated in Appendix~\ref{sec:eval-grid} on directed grids, whose treewidth grows at a fixed node family.

\paragraph{Coverage and diagnostics of the estimator.}
Across the 34 sampled contrasts, the 95\% interval from 4{,}096 ancestral draws covers the exact divergence in every one, with a worst normalized deviation of 1.6 standard errors, while the orthogonal route that samples one hypothesis and reweights covers it in 30 of 34, where a nominal 95\% interval covers about 32 on average.
On the two hardest contrasts, the largest networks against their weakest refits, $\chi^{2}(P^{\star}\|Q)$ rises to 13 and 23 and the effective sample fraction falls to 7\% and 4\%, so the diagnostic flags the strain, while the estimates stay within 0.2\% of exact truth (26.03 against 25.98 nats at the thousand-node network).

\paragraph{The per-family attribution.}
Estimation error concentrates where a family's records are spread over many parent configurations: the rank correlation between $\EV_Q[c_v]$ and the family's number of parent configurations has median 0.85 (range 0.67 to 0.95) across the refit contrasts of all seven networks.
The total estimation divergence falls by more than 5-fold per decade of training data on every one of the seven networks, with a median of 7.5 across the 14 decade steps.
The 223-node network gives 1.63 nats at $n=10^{2}$, 0.189 at $10^{3}$ and 0.0185 at $10^{4}$; that last decade is the largest relative drop measured.
The ledger therefore doubles as a sample-size audit.
On ALARM a subgroup shift localizes: refitting on the draws with hypovolemia present moves the attribution first to the hypovolemia family (the shifted mechanism) and to its two child families (the mechanisms that read the shifted node).
These families are found without inference over the graph.
This reading can be checked against a known answer on all seven networks.
Each subgroup consists of the records that share one value of a root, a node with no parents: the first value listed for the first root in the network's file.
Keeping them changes one kernel of the law that generated the records, the root's marginal, so the family that should receive the shift's divergence is known in advance.
With every family's term $\EV_Q[c_v]$ computed exactly, by elimination, the root's term ranks first on six of the seven networks.
On the seventh, WIN95PTS, 99.5\% of the records share the value, so the root's marginal barely changes; the root's term is 0.0018 nats, second to the 0.0037 nats of a family with seven parents.
Against a refit on as many unconditioned records, the terms of the root's child families rise in total on every network, because the subgroup has no record at the root's other values and the child families' refitted tables rest on the pseudo-count there.
The terms of the families other than the root and its children sum to between 0.89 and 1.02 times their sum under that refit.

\paragraph{The limit of the local audit.}
The interaction share $\Div(Q\|P^{\star})/\EV_Q[S]$, computed exactly by variable elimination, falls with $n$ on six of the seven networks, reaching a few percent or less by $n=10^{4}$.
The exception is the largest network, the one with 55{,}000 structural zeros, whose share ranges from 45\% to 58\% over the sample sizes tried; at $n=10^{3}$, varying the uniform law's weight from $10^{-8}$ to $10^{-4}$ or the refit's pseudo-count from 0.1 to 10 gives shares from 45\% to 61\%.
There the node-local sum roughly doubles the true divergence; by Theorem~\ref{thm:main}(iii) the excess is exactly the interaction term.
An interaction this large is itself a diagnostic: per-family auditing of this network is not trustworthy at any training size tried, up to $10^{4}$ draws.
On ALARM the share falls with $n$ at a pseudo-count of a tenth, from 14.1\% on 100 records to 5.8\% on 1{,}000, as it does at a pseudo-count of 1; at a pseudo-count of 10 it rises, from 11.6\% to 16.9\%.
\endgroup

\subsection{Ensembles of trained language models}
\label{sec:eval-lm}

\begingroup
\sloppy
Trained autoregressive language models are competing kernels on a common token sequence.
Fixing a token sequence, each model supplies a conditional law over the vocabulary at each position given the preceding tokens.
A set of models is then a set of hypotheses labeled, in the sense of Section~\ref{sec:setup}, by the complete directed acyclic graph of the token order, and the edgewise barycenter is their per-position geometric ensemble.
The site divergences are computed exactly over the whole vocabulary at 25{,}600 positions of real text, 200 windows of the WikiText-103 test split~\cite{merity2016pointer} scored after a 64-token context.
The ensembles, 13 in all, are drawn from two model families, Pythia and GPT-2~\cite{biderman2023pythia,radford2019language}, together with DistilGPT2, distilled from GPT-2 small by a procedure similar to the one introduced for DistilBERT~\cite{sanh2019distilbert}. The ensembles cover pairs trained for the same number of tokens with and without deduplication of the training data, pairs of consecutive sizes, three- and four-model ensembles, unequal exponents, and one exponent vector off the simplex.
Each of the two pairs of models trained with and without deduplication is taken at exponents $(\tfrac12,\tfrac12)$, $(\tfrac14,\tfrac34)$ and $(\tfrac34,\tfrac14)$, which gives six ensembles, the six deduplication pairs.
Two three-model ensembles take the two 160-million models and the 410-million model trained without deduplication, one at uniform exponents and one at the vector $(1,1,-1)$ off the simplex, and a third takes DistilGPT2, GPT-2 small and GPT-2 medium.
The four-model ensemble takes the two 160-million and the two 410-million models.
Every other ensemble takes uniform exponents.

\paragraph{The composition of ensemble disagreement.}
At exponents $(\tfrac12,\tfrac12)$, two models trained on deduplicated and non-deduplicated data differ by 0.092 nats per token at 160 million parameters and 0.085 at 410 million.
Up to 410 million parameters, two models differing instead by capacity differ by more: 0.154 nats across each of the 70-to-160 and the 160-to-410 million steps, falling to 0.091 across the 410-million-to-1-billion step.
Training-data deduplication and a capacity step are therefore comparable perturbations at these scales, with capacity the larger of the two until the last rung, whose 0.091 nats falls between the two values for deduplication.
The attribution of Theorem~\ref{thm:main}(iv) identifies which model the ensemble sits furthest from.
In the three-model ensemble of two 160-million models and one 410-million model at uniform exponents, the larger model accounts for 0.075 nats against 0.052 for each of the smaller two.
In the ensemble of DistilGPT2, GPT-2 small and GPT-2 medium, GPT-2 small accounts for the least, 0.030 against 0.068 and 0.073, so the barycenter sits nearest GPT-2 small.
GPT-2 small is both the middle model in size and the model DistilGPT2 was distilled from, so this ensemble does not separate size from distillation.

\paragraph{The distribution of disagreement along the text.}
Averaged over windows, disagreement is flat in position within the scored span.
In every ensemble, none of four position bins departs by more than 3\% from the ensemble's mean, which is within two standard errors of a bin mean over the 200 windows, so context length moves disagreement by at most a few percent at this scale.
The site immediately after a punctuation token shows 12 to 22\% less divergence than the other sites in each of the 12 ensembles on the simplex.
The ledger localizes that agreement with no syntactic annotation of the text.

\paragraph{A substantial interaction on the deduplication pairs.}
The six deduplication pairs are the ensembles with the smallest $\chi^{2}(P^{\star}\|Q)$.
Their largest $\chi^{2}(P^{\star}\|Q)$ is 4.2, against 5.8 for the next ensemble.
On them, ancestral sampling of the edgewise barycenter, 256 draws of 64 tokens from each of 16 contexts, puts the interaction term between 9 and 16\% of the node-local sum, with a median of 12\%.
The fitted sequence models of Appendix~\ref{sec:eval-genomic} never exceed 4.3\% by the same measure, the share of the node-local sum.
On every published network of Appendix~\ref{sec:eval-bnrepo} except the largest, that share falls to a few percent or less by the largest training size.
The interaction is therefore substantial on each of the six deduplication pairs, so on them the node-local audit of Theorem~\ref{thm:main}(iii) never reduces to a near-exact accounting with a negligible correction.
The cumulant expansion agrees: truncated after its second-order term, the series \eqref{eq:cumulant} misses the divergence by 2.6 to 6.3\% on those six ensembles, against at most 0.74\% in all 198 sequence-model contrasts.

\paragraph{The sampler's diagnostics.}
The sampler is not uniformly trustworthy on this substrate.
Its self-diagnosis orders the ensembles by strain.
The sampler is least strained on the six deduplication pairs.
It is more strained on the three capacity pairs and more strained still on the three- and four-model ensembles on the simplex, in $\chi^{2}$ and in the effective sample fraction alike (Table~\ref{tab:lm-sampler}).
\begin{table}[tbp]
\centering
\caption{\textbf{By its own diagnostics, the sampler is least strained on the six deduplication pairs.}
The divergence $\chi^{2}(P^{\star}\|Q)$ and the effective sample fraction for each group of ensembles.}
\label{tab:lm-sampler}
\begin{tabular}{lcc}
\toprule
Ensembles & $\chi^{2}(P^{\star}\|Q)$ & Effective sample fraction \\
\midrule
Six deduplication pairs & 1.0 to 4.2 & 19 to 49\% \\
Three capacity pairs & 5.8 to 22 & 4 to 15\% \\
Three- and four-model ensembles on the simplex & 34, 74 and 181 & 2.9, 1.3 and 0.5\% \\
\bottomrule
\end{tabular}
\end{table}
The strain follows the dispersion of the local ledger under the edgewise barycenter: ordering the 13 ensembles by $\operatorname{Var}_Q(S)$ orders them by $\chi^{2}$ as well.
At the exponent vector off the simplex the estimate is degenerate: the tilt weight concentrates on a single draw, so the sampled divergence at that vector measures only that concentration.
The orthogonal route of Appendix~\ref{sec:eval-bnrepo}, importance sampling from one hypothesis $P^{(i)}$, reweights its draws, with a weight dispersion equal to the relative variance $\chi^{2}(P^{\star}\|P^{(i)})$ of the importance weights.
That route is weaker still on this substrate, with weight dispersions from 14 to about 3{,}400.
By overlap of confidence intervals, it agrees with the primary route in 7 of the 13 ensembles.
Its six disagreements are three of the four ensembles with the largest $\chi^{2}(P^{\star}\|Q)$, the capacity step from 160 to 410 million, and the two deduplication pairs weighted one to three, in which the model it samples receives a quarter of the exponent weight.
Every interaction share and every miss of the truncated cumulant series reported for this substrate is drawn from the six deduplication pairs.
The teacher-forced attribution of the earlier paragraphs involves no sampling at all and is exact.
\endgroup

\subsection{Competing retrosynthesis policies on recorded routes}
\label{sec:eval-retro}

\begingroup
\sloppy
Single-step retrosynthesis policies are competing kernels on a route.
A recorded retrosynthetic route is a directed acyclic graph whose nodes are molecules, and whose node alphabet is a fixed library of $46{,}092$ reaction templates.
A policy supplies a conditional law over that library at each molecule, so a set of policies is a set of hypotheses labeled by the route in the sense of Section~\ref{sec:setup}.
Two single-step policies published with a public route benchmark~\cite{genheden2022paroutes} serve as the hypotheses, one for each of that benchmark's two route corpora.
The two policies index the same template library, verified as identical sets of $46{,}092$ template hashes listed in the same order, so their outputs align template by template.
The site divergences are computed exactly over the whole library at the $28{,}951$ molecules of the first corpus's $10{,}000$ reference routes that have a recorded disconnection, teacher-forced on those disconnections.

\paragraph{An asymmetry between the two hypotheses.}
The two policies are not symmetric with respect to the routes scored here.
Each policy was trained on its corpus's training library, the benchmark's reaction set less the reactions of that corpus's reference routes.
The first corpus's training library therefore shares no reaction with its own reference routes.
The second corpus's training library shares $18{,}338$ of the $28{,}951$ recorded reactions.
These shared reactions are the leaked reactions.
Over all $28{,}951$ recorded reactions, the first policy recovers the recorded disconnection at rank one on $0.539$ of them and within its top 10 on $0.892$; the second reaches $0.667$ and $0.943$.
The second policy has seen most of these reactions during training, so part of its higher rate may be memorization.
The mean site divergence over all nodes can therefore reflect in part the second policy's training on the leaked reactions.
Except where a value is stated over another set of nodes, each value below is taken over the subset of $10{,}613$ nodes whose recorded reaction is in neither training library.
These are the leakage-free nodes.
The other nodes are the nodes with leakage.

\paragraph{Disagreement and the number of precursors.}
At equal exponents the mean site divergence is $0.0450$ nats over the leakage-free nodes, against $0.0911$ over all nodes.
Sorting by the number of precursors exposed by the recorded disconnection orders the mean divergence monotonically: $0.0390$ nats where one precursor is exposed, $0.0479$ where two are, and $0.0658$ where three or more are, on $3{,}791$, $6{,}636$ and $186$ nodes.
On average, compared with a disconnection that exposes a single precursor, one that exposes two precursors separates the two policies by $1.23$ times as much, and one that exposes three or more precursors by $1.69$ times.
The same comparison computed over all nodes gives $1.59$ and $2.68$.
Including the nodes with leakage multiplies the excess of each ratio over one by about two and a half.
Over all nodes and over the leakage-free nodes alike, the policies disagree most, on average, at disconnections that expose three or more precursors.

\paragraph{Training on the leaked reactions.}
The leaked reactions are not a random sample of the recorded reactions.
The gap between the all-node and the leakage-free ratios can therefore come from the second policy's training on the leaked reactions or from other differences between those reactions and the reactions at the leakage-free nodes.
To separate the two, the second policy's network is retrained for $100$ epochs, once on its own training library and once on that library less the leaked reactions, the reduced training library.
Both retrainings follow the published architecture, loss, optimizer and batch size, with a fixed learning-rate schedule in place of the published plateau schedule.
Neither the reduced training library nor the first policy's training library contains a recorded reaction.
The gaps of the network retrained on the reduced training library, paired with the first policy, therefore come from the other differences.
The share of a gap due to training on the leaked reactions is the fall in that gap when those reactions are removed from training, as a fraction of the gap.
For the network retrained on its own training library, paired with the first policy, the gaps are $0.38$ at two precursors and $1.12$ at three or more, against $0.36$ and $1.00$ for the published pair.
Of that network's gaps, training on the leaked reactions accounts for a share of $0.86$ at two precursors and $0.63$ at three or more.
Over resampled routes, for one training run of each network, the 95\% intervals are $0.74$ to $1.01$ and $0.31$ to $0.89$.
The other differences account for the remaining share of each gap.
At three or more precursors, where $186$ nodes are leakage-free, the interval includes one half, so either share may be the larger.
Without sorting by the number of precursors, the network retrained on its own training library, paired with the first policy, has a mean site divergence $0.0765$ nats higher at the nodes with leakage than at the leakage-free nodes.
The share of that gap due to training on the leaked reactions is $1.02$, with a 95\% interval of $1.00$ to $1.05$ over resampled routes, again for one training run of each network.
Removing those reactions from training therefore removes the whole gap in the mean but only part of the ratio gap at three or more precursors.

The split of the gap in the mean was fixed before the networks were retrained.
The split of the ratio gaps was chosen after its values were seen.
The rule fixed in advance for the gap in the mean sets two thresholds on a factor, computed for the network retrained on the reduced training library, paired with the first policy.
It is the factor by which including the nodes with leakage multiplies the excess of each ratio over one.
A factor within $0.25$ of one is read as tracing the published pair's factor to training on the leaked reactions, and a factor within $0.4$ of the published pair's as tracing it to the other differences.
For the network retrained on the reduced training library, the factor is $1.23$ at two precursors and $2.72$ at three or more, against $2.58$ and $2.45$ for the published pair.
Over resampled routes, for one training run of that network, the factor's 95\% intervals are $0.99$ to $1.65$ and $1.2$ to $14$.
The factor meets the first threshold at two precursors and the second at three or more, so neither threshold holds at both numbers of precursors.
The intervals also include factors more than $0.25$ from one at two precursors and factors within $0.25$ of one at three or more.
The same rule reads the gap in the mean as coming from training on the leaked reactions only if the interval of its share due to training starts at $0.85$ or above.
It also requires the factor's point value to lie within $0.25$ of one at two precursors and at three or more.
The share's interval starts at $1.00$, but at three or more precursors the factor's point value is $2.72$, so the rule does not read the gap in the mean as coming from training on the leaked reactions.
As a reference chosen after the retrained networks' values were seen, the factor for the network retrained on its own training library, paired with the first policy, is $2.74$ at two precursors and $4.90$ at three or more.
At three or more precursors the factor of $2.72$ for the network retrained on the reduced training library lies between one and that $4.90$.

\paragraph{The sign outside the simplex.}
Outside the simplex a site divergence can be negative: at exponents $(1.5,-0.5)$ every site divergence is negative, with mean $-0.1557$ nats over the leakage-free nodes.
The sign is forced at these exponents, where a site divergence is minus one half of the R\'enyi divergence of the first policy's law from the second's, of order equal to the first exponent.

\paragraph{Scope on this substrate.}
The quantities read here are the local ledger and its dependence on how many precursors a disconnection exposes, both exact.
The interaction term is not among them.
Sampling the edgewise barycenter ancestrally on this substrate means applying a sampled template to obtain the next molecule, a chemistry operation not performed by a teacher-forced ledger.
The strata above are sorted by a node's out-degree, the number of its children, whereas the node family of Section~\ref{sec:granularity} consists of a node and its parents.
A route tree has in-degree at most one, so $\{v\}\cup\pa(v)$ has at most two elements at every node of every stratum, its moralized graph is itself, and its treewidth is one.
No node has two parents, so the mixed second difference of that section does not arise anywhere in a route.
In chemistry, a step that joins two fragments is called a convergent coupling; in a route, whose edges run from a molecule to its precursors, those fragments are the children of one node.
\endgroup

\subsection{Cost separation at fixed node family}
\label{sec:eval-grid}

\begingroup
\sloppy
None of the substrates above moves the treewidth with the node family held fixed.
The $m\times m$ directed grid separates the two by construction: every node takes as parents the neighbor above and the neighbor to its left where they exist, so the in-degree is at most two and a node family never exceeds eight states, while the moralized graph has treewidth $m$.
Sweeping $m$ therefore moves the treewidth and the number of nodes $m^{2}$ while the size of a node family stays bounded.
Three hypotheses are placed on each grid of binary nodes.
At each configuration of a node's parents, the hypotheses share two standard normal logits, one per state, while each adds its own standard normal perturbations scaled by a disagreement scale $\delta(m)=\tfrac12(36/m^{2})^{p}$ following one of three tracks: constant in $m$ ($p=0$), falling as $|V|^{-1/2}$ ($p=\tfrac12$), and falling as $|V|^{-1}$ ($p=1$).
Each track takes the uniform exponents $(\tfrac13,\tfrac13,\tfrac13)$.
The $|V|^{-1/2}$ track is repeated at the exponents $(1,1,-1)$ off the simplex.
Five seeds at each of nine sizes on these four settings give 180 instances, each with an exact evaluation and an independent estimate from $65{,}536$ ancestral draws; at $m=6$ the three tracks share one disagreement scale, so their simplex instances coincide there.

\paragraph{The exact reference.}
The exact reference is computed by passes along the grid: each pass visits the nodes one at a time, row by row, and updates a table over the $2^{m}$ states of the interface, the $m$ nodes visited most recently.
A tilted transfer made of such passes gives exponential moments of $S$ under $Q$, among them $\EV_Q[e^{-S}]$, and two further passes give the first three moments of $S$ under $Q$ and under $P^{\star}$.
The reference delivers $\mathsf{C}_{\balpha}$, the node-local sum, both interaction terms, and the cumulants of the local ledger, at every size in the sweep.
A second implementation that enumerates all $2^{m^{2}}$ joint states agrees with it at $m\in\{4,5\}$, so the interface route is checked against an independent exact computation before it is used at the larger sizes.
Every estimate reported below is therefore graded against an exact value, including at the sizes where enumeration is not run.

\paragraph{The measured cost separation.}
The costs of enumeration, the interface route and ancestral sampling separate as predicted by the theory.
Full-joint enumeration takes $0.011$ seconds at $m=4$ and $7.08$ at $m=5$; at $m=6$ it would need three arrays over the $2^{36}$ joint states, half a tebibyte each, so it is run only at the two smallest sizes.
From $m=8$ on, no enumeration of the joint states is feasible.
The exact interface route survives the whole sweep, at a cost growing from $0.0063$ seconds at $m=4$ to $32.5$ at $m=18$; the timing includes a second run of the transfer that checks the first numerically.
Each of its passes updates all $2^{m}$ interface states at each of the $m^{2}$ nodes.
Over the four largest sizes, $m=12$ to $18$, the ratio $t/(m^{2}2^{m})$ of the time in seconds to the number of updates in a pass ranges from $2.5\times10^{-7}$ to $3.8\times10^{-7}$.
The sampler's cost per draw grows linearly in the number of nodes, at a fitted log-log exponent of $1.000$ with $R^{2}=0.9998$.
The exact cost is exponential in the treewidth, while the sampling cost is linear in the size of the graph at a fixed node family.
That is the cost claim of Section~\ref{sec:locality}, measured on a family of grids where the two quantities, the treewidth and the size of a node family, have been pulled apart.

\paragraph{Ledger dispersion and estimator health.}
The dispersion of the local ledger under the edgewise barycenter governs the accuracy of the estimate, as the three tracks show.
On the constant-disagreement track the median ledger variance over the five seeds rises from $0.010$ at $m=4$ to $0.207$ at $m=18$ as more sites contribute; the median effective sample fraction falls from $0.990$ to $0.819$.
On the two shrinking tracks the variance falls and the effective sample fraction rises toward one.
The degradation is gradual and the diagnostic reports it while it happens, so the estimator does not fail silently on the track designed to strain its accuracy.
Across all 180 instances the interval covers the exact value $95.6\%$ of the time against a nominal $95\%$.
The realized error is $0.66$ self-reported standard errors at the median and $2.93$ at the worst instance.

\paragraph{The truncation error and the third cumulant.}
Appendix~\ref{sec:regimes} reads the interaction through the cumulant expansion \eqref{eq:cumulant}, whose second-order truncation leaves $\tfrac16\kappa_3^{Q}(S)$ as the leading omitted term.
Here the truncation gap and the third cumulant are both computed exactly.
The gap $|\Div(Q\|P^{\star}) - \tfrac12\operatorname{Var}_Q(S)|$ matches $\tfrac16|\kappa_3^{Q}(S)|$ at a median ratio of $1.002$ across the 180 instances, within 20\% on 87\% of them.
On this family the second-order regime criterion is therefore quantitatively trustworthy where the third cumulant is small.
The relative truncation error is the gap divided by $\Div(Q\|P^{\star})$.
Pooled over the sizes of each simplex track, the relative truncation error is under $2\%$ at the median.
Among the simplex instances, it peaks at $13\%$, at the strongest disagreement scale.
Off the simplex, one instance reaches $18.5\%$.

\paragraph{Seed dispersion.}
Seed-to-seed variation exceeds the within-instance intervals in every one of the 36 combinations of size and setting.
The per-size values above are therefore medians, over the five seeds of a track for the ledger variance and the effective sample fraction and over all 20 instances at a size for the timings.
The calibration figures count instances, each graded against its own exact value.
The grid family fixes the structure, but the kernels drawn onto it differ from seed to seed.
\endgroup

\subsection{Sampling cost at growing in-degree}
\label{sec:eval-indegree}

\begingroup
\sloppy
The cost of a draw from a barycenter kernel (Proposition~\ref{prop:sampling-cost}) is compared in Section~\ref{sec:locality} with the cost of tabulating the kernel.
The draw is timed here against the nominal size of the tabulation.
A parametric kernel at in-degree 10 places the sampler where exact enumeration over the parent configurations is still feasible, so the sampler is graded against exact truth there before draws from kernels of the same parametric form are timed where no exact reference is available.
The node is binary.
Two hypotheses are compared at exponents $(\tfrac12,\tfrac12)$.
Under each, the probability that the node takes the value 1 is logistic in an intercept plus a weighted sum of the parents' values.
The intercepts are $0.1$ and $-0.2$.
Each hypothesis draws its own weights, independent normals of mean zero and standard deviation $0.6$, or $0.6/\sqrt{M}$ at in-degree $M$ in the timed draws.
Each parent counts the copies of an allele of frequency $0.3$, so it takes the values 0, 1 and 2 with probabilities $0.49$, $0.42$ and $0.09$, independently of the other parents.

\paragraph{The sampler against exact truth.}
Exact enumeration over the $59{,}049$ configurations gives the divergence outright.
Ancestral sampling recovers it from $400{,}000$ draws with an error of $4.2\times10^{-6}$, at a reported standard error of $3.0\times10^{-4}$.
The estimate therefore sits within its own standard error of exact truth.

\paragraph{The cost of a draw at growing in-degree.}
Drawing $100{,}000$ samples at in-degrees $10$, $100$, $1{,}000$ and $10{,}000$ takes under 30 seconds at the largest, with the wall time rising by under a factor of 15 at each decade.
The nominal tabulated kernels at those in-degrees range over $3^{10}$, $3^{100}$, $3^{1000}$ and $3^{10000}$ parent configurations.
The measured cost grows far more slowly than the nominal table size over the whole range swept.

\paragraph{The limit of the measurement.}
The sweep times only the sampler.
It supplies no exact reference above in-degree 10.
The costs of exact evaluation, and of the conditionals of Theorem~\ref{thm:main}(viii), are those given in Section~\ref{sec:locality}.
\endgroup

\subsection{Cost separation on a pedigree}
\label{sec:eval-pedigree}

\begingroup
\sloppy
Among the substrates above, only the grid of Appendix~\ref{sec:eval-grid} moves the treewidth with the node family held fixed, by an imposed construction.
A pedigree separates them for a reason internal to the domain.
Every genotype other than a founder's has exactly two parents, the genotypes of the individual's mother and father, so a node family has at most three members, each with three genotypes, however large or however inbred the kindred.
Meanwhile the co-parents married in the moralized graph and the loops of consanguinity drive its treewidth up without bound.
This is the classical obstruction to exact pedigree computation.
The ancestral sampler of Section~\ref{sec:locality} never encounters it, because its cost at each node is set by that node's family.

\paragraph{The segregation models and the pedigrees.}
Each individual has zero, one or two copies of a risk allele of frequency $0.2$.
Under every model a founder's genotype follows Hardy--Weinberg proportions and a child's follows Mendelian transmission from its parents' genotypes, so a segregation model is set by the probability of the phenotype at each number of copies.
The dominant model gives $(0.02,0.80,0.80)$ and the recessive model $(0.02,0.02,0.80)$; two further models, close to each other, give $(0.02,0.41,0.80)$ and $(0.02,0.38,0.74)$.
A 14-member pedigree starts from two founding couples and runs two generations; six larger ones start from three couples over two and three generations, then from 4, 5, 6 and 7 couples over four to seven generations.
In each generation of a pedigree the current members are shuffled and paired off in that order.
Each pair has two children.
The members of the next generation are the children together with the first half, rounded down, of the shuffled members, so relatives can mate.
Relatives mate in each of the six larger pedigrees.
A check against exact enumeration on the 14-member pedigree sets the dominant model against the recessive one.

\paragraph{The sampler against exact truth.}
On the 14-member pedigree, where enumeration over the $3^{14}$ genotype assignments is still feasible, the ancestral sampler returns $\mathsf{C}_{\balpha} = 1.352$ against the exact $1.350$.
The difference is $1.5\times10^{-3}$, inside the reported standard error of $2.2\times10^{-3}$.
The sampler passes this check, at $400{,}000$ draws, before it is run on the six larger pedigrees at $30{,}000$ draws per contrast.

\paragraph{Elimination width against family size.}
Across the six consanguineous pedigrees of $20$ to $432$ members the largest node family has three members at every one, while the width of a min-fill elimination order of the moralized graph climbs $3, 4, 9, 18, 34, 55$.
Exact inference by the standard min-fill junction tree must therefore materialize a single table of $3^{\text{width}+1}$ genotype states.
That table grows from $81$ entries to $3^{56}\approx 5.2\times10^{26}$, beyond the memory of any machine.
A certified minor-min-width lower bound places the treewidth of the largest at $14$ or more.
Cheaper elimination orders exist, but finding an optimal one is NP-hard.
The lower bound does not rule out a junction tree on the largest pedigree whose largest table has $3^{15}\approx1.4\times10^{7}$ entries, so the separation measured by this sweep is from the min-fill route, the standard exact route.
The ancestral sampler builds no table wider than three states and visits each node once, so by Proposition~\ref{prop:sampling-cost} its cost per node does not follow the treewidth, which grows with the kindred.

\paragraph{The effective sample fraction on two contrasts.}
The effective sample fraction measures how evenly the weights $e^{-S}$ spread over the draws.
On the contrast between the two close segregation models, the realistic one for a study design, the fraction falls only from $1.000$ to $0.995$ across the whole sweep, so the weights stay nearly even at a scale out of reach of the standard exact route.
On the strong contrast between the dominant and the recessive model it falls from $0.241$ to $0.006$ as the kindred grows.
The two models differ only in the heterozygote's penetrance, the probability that a heterozygous individual shows the phenotype, so every heterozygous individual adds a site divergence to the ledger.
The ledger's dispersion under the barycenter grows with the kindred.
The effective sample fraction falls accordingly, as it does on the constant-disagreement track of the grid family of Appendix~\ref{sec:eval-grid}.

\paragraph{The scalable quantity.}
The divergence between two segregation models over an entire kindred is made scalable by the sampler.
It is taken between their joint laws of genotypes and phenotypes, here at the exponents $(\tfrac12,\tfrac12)$.
By data processing it is an upper bound on the same divergence between the laws of the phenotypes alone, $1.350$ against $0.406$ on the 14-member pedigree.
It is a study-design quantity that exact elimination, which on a pedigree is called peeling, cannot deliver along the min-fill order on the largest looped pedigrees of the sweep.
It is not a LOD score, which is the base-10 logarithm of a likelihood ratio evaluated at one observed dataset and so lacks the integral form of Theorem~\ref{thm:main}.
\endgroup

\subsection{Random kernels on small graphs}
\label{sec:eval-motifs}

\begingroup
\sloppy
The size of the interaction $\Div(Q\|P^{\star})$ is compared across five small graphs: the collider, the fork, a four-node chain, the diamond, and a six-node graph with three merge nodes, on which one, two, three, three and four site divergences depend on a parent.
Every node takes two or three states: in the alphabetical order of the nodes, $(3,2,3)$ on the collider, where $A$ and $B$ point to $C$, and on the fork, where $A$ points to $B$ and $C$.
In the same order, the nodes take $(3,3,2,3)$ states on the chain $A\to B\to C\to D$ and $(2,3,2,3)$ on the diamond, where $A$ points to $B$ and $C$ and both point to $D$.
The six-node graph has edges $A\to C$, $B\to C$, $A\to D$, $C\to E$, $D\to E$, $B\to F$ and $E\to F$, and its nodes take $(2,3,2,2,3,2)$ states in the same order.
Each graph receives 300 random kernel families for three hypotheses at exponents $(0.2,0.5,0.3)$, every conditional law obtained by adding $0.001$ to independent Gamma weights of shape $0.35$ and scale $1$, one per outcome, and normalizing, so that site divergences vary strongly with their parents.
Every quantity is computed by exact enumeration.
In each of 17 resamples of the kernel families, the mean interaction rises with the number of parent-dependent site divergences.
Averaged over the resamples, the mean interaction rises from about $0.04$ nats on the collider to about $0.15$ on the six-node graph.
Across the resamples, the correlation between the number of parent-dependent site divergences and the mean interaction ranges from $0.92$ to $0.97$.
\endgroup

\subsection{Knockdowns grouped along networks of gene function}
\label{sec:eval-interventions}

\begingroup
\sloppy
\paragraph{The screens.}
The two K562 screens are separate experiments of one laboratory~\cite{replogle2022mapping}, the first of them read from the harmonized copy of~\cite{peidli2024scperturb}.
The first knocks down 2{,}057 essential genes, and the second 9{,}866 genes across the genome, among them 2{,}053 of the first.
A knockdown can be scored if it has enough cells for the noise check below and if the Cancer Dependency Map~\cite{tsherniak2017defining,dempster2021chronos} gives a growth effect of its gene in every cancer line, because the network and one measure of strength are read from these effects.
In the first screen, 186 knockdowns have no such effect and 683 have too few cells, which leaves 1{,}188.
In the second screen, 7{,}473 knockdowns have such a growth effect and at least 100 cells, and the 2{,}000 that change their cells' transcripts most are taken, with the size of that change read from cells that are not scored.
Of these 2{,}000, the 784 with the 200 cells that the noise check asks of this screen are scored.
Of the 784 that are scored, 388 are scored in the first screen as well.
Smaller screens of H1 stem cells and of RPE1 cells are read as well.
The H1 screen, the training set of the Virtual Cell Challenge of 2025~\cite{arcinstitute2025vcatlas,roohani2025virtual}, has only 150 knockdowns, and in the RPE1 screen, from the study of the K562 screens, only 60 of 2{,}393 knockdowns can be scored.
The screen of primary CD4$^+$ T cells~\cite{zhu2026genomescale} knocks down 12{,}779 genes in cells of four healthy donors.
The state eight hours after stimulation is read there, for the genes of the essential library used by earlier screens of cell lines~\cite{nadig2025transcriptome,replogle2022mapping}.
A knockdown's cells are pooled over its guide RNAs.
The main runs score 116{,}051 cells in the first K562 screen, 111{,}781 in the second, 188{,}171 in T cells, 86{,}280 in H1 and 19{,}866 in RPE1.

\paragraph{The laws.}
The cells of every knockdown are cut at random into two halves.
One half is scored.
The other helps to set strength aside and gives the groups listed as ``other half'' in Table~\ref{tab:intervention-runs}.
Half of the unperturbed cells, the training cells, are used to choose the genes that are read and to learn their levels and the tree.
The other half gives the control law.
A gene can be read if its symbol is unique, if at least half of these training cells show it, and if it has a growth effect in every line of the Dependency Map.
The gene must also not be the target of any knockdown that is taken from the screen and has at least 100 cells, whether that knockdown is scored or not, so no knockdown is recognized by its own transcript.
The knockdowns taken are the 2{,}000 in the second K562 screen and all the knockdowns in the first K562 screen, in H1 and in RPE1.
In T cells they are the knockdowns of the essential library that have such a growth effect and at least 50 cells in each half of the four donors.
Of the genes that meet these conditions, the 2{,}000 most abundant are read, and the second K562 screen has only 1{,}415.
A gene's level in a cell is the third of the training cells into which the gene's share of that cell's transcripts falls.
In T cells the cells are halved by donor, two donors in each half, because cells of one donor with the same guide can descend from one infected cell.
There each gene that is read is shown by at least half of the training cells of every donor.
The thirds are those of the cell's own donor.
The tree is the maximum spanning tree of the mutual information between the levels of two genes~\cite{chow1968approximating}.
A knockdown's law on that tree has the level frequencies of its own cells at every gene and at every edge, mixed with a fifth of the frequencies of all scored cells together, so that every level has positive probability.

\paragraph{Setting strength aside.}
Strength is measured by the size of an effect, the mean logarithm of the counts per cell, the logarithm of the number of cells, and the mean growth effect of the gene over the lines of the Dependency Map.
The size of an effect is computed from the chi-square distance between the level frequencies of single genes in the knockdown's cells and in the control cells, added over the genes, less the part that a finite number of cells adds by chance.
It is the root of the absolute value of this corrected distance, with its sign.

Let $P^{(0)}$ be the control law and $\ell=\log(P^{\star}/P^{(0)})$ the mean response, with $P^{\star}$ the global mixture of all knockdowns.
First, each law $P^{(i)}$ is replaced by the law proportional to $P^{(i)}e^{-t_i\ell}$, with $t_i$ chosen so that $\ell$ has the same mean as under $P^{\star}$.
By the Pythagorean identity of relative entropy~\cite{csiszar1975idivergence}, $\Div(P^{\star}\|P^{(i)})$ is exactly the relative entropy to the new law plus that from the new law to $P^{(i)}$.
Second, the logarithms of the new laws are regressed on 18 contrasts, the normal scores of the four measures with their squares, cubes and products, and the fitted part is removed.
The size and the counts are read here from the half of the cells that is not scored.
Both steps multiply a law by functions of single genes and edges, so every law stays labeled by the tree.
Table~\ref{tab:intervention-checks} gives the share of the divergence that each step takes in the main runs of the two K562 screens and of the T cells.
In each of them, the second step takes at least four times what the same regression would take on measures dealt out at random.

\paragraph{The estimates.}
A divergence fitted to $n$ cells a knockdown is too large by a term of order $1/n$.
Every value is therefore twice the value at all scored cells, less the mean of the values at the two halves of them, less the average of the same quantity over labels reshuffled within batches.
Standard errors come from a jackknife that leaves out an eighth of every knockdown's cells at a time.
The error of a gain adds the standard deviation over the shuffles in quadrature.

\paragraph{The repeats.}
A screen is repeated a megabase apart and at equal depth.
A megabase apart, the knockdowns are taken in the order of their genes along each chromosome, a knockdown is kept if its gene starts at least a megabase after the last one kept, and genes without a known position are left out.
At equal depth, the counts of every cell are drawn down to the 20th percentile of the unperturbed training cells, and cells below it are left out.
The counts per cell that measure strength stay those before the draw.

\paragraph{The noise check.}
Two halves of a knockdown's scored cells are draws from one law, so joining them should lose nothing.
Before a network is scored, the joins of all these halves must lose at most 10\% of the divergence among the halves, with two standard errors added.
The divergence among the joined pairs must also lie within 10\% of the one among the laws fitted to all scored cells at once.
The number of cells asked of a knockdown is the smallest of 100, 150, 200 and 300 at which a screen and its two repeats pass.
It is 100 in the first K562 screen and in H1, 150 in T cells, half of them in each pair of donors, and 200 in the second K562 screen.
RPE1 passes at 300 cells in its main run.
At 300 cells, its repeat a megabase apart fails the check and its repeat at equal depth has too few cells left, so RPE1 has no repeats.
In every run, the divergence left is more than 10 standard deviations of a reshuffle above zero, and the share kept by the network has a standard error of at most five points.

\paragraph{The networks.}
Co-essentiality is computed from the growth effects of the Dependency Map, release 2026Q1, over about 1{,}200 cancer cell lines, without the line that is screened.
As in~\cite{wainberg2021genome}, the first four principal components of the olfactory receptor genes are removed and the covariance between the lines is whitened.
Reactome pathways~\cite{milacic2024reactome} together with CORUM complexes~\cite{tsitsiridis2023corum}, and the biological processes of the Gene Ontology~\cite{ashburner2000gene,geneontology2026} in version 7.0 of the database of~\cite{subramanian2005gene}, serve as curated references.
There a gene is represented by the vector of its memberships in the sets of 2 to 200 genes.
Genes that share no set are joined at random.
Every hierarchy is a Ward linkage and is cut at a quarter as many groups as knockdowns.
The groups learned from the other half of the cells come from the level frequencies of single genes in that half, along the principal directions whose eigenvalues exceed those found with reshuffled labels.

A second network takes the place of co-essentiality on the two K562 screens.
The map of genetic interactions in HAP1 cells~\cite{billmann2026global} records, for 17{,}804 genes, how far the loss of the gene changes growth beyond expectation in 298 screens of cells that already lack another gene.
Two genes are near when these 298 scores are correlated.
The map has a profile for 1{,}153 of the 1{,}188 knockdowns of the first screen and for 770 of the 784 of the second.
Among the 1{,}153 most alike pairs of the first screen, 29.5\% share a pathway or complex, against 44.4\% for co-essentiality and 4.5\% of all pairs.

\paragraph{The shuffles.}
A shuffle exchanges knockdowns within blocks and leaves the hierarchy as it is.
In five kinds of shuffles, a block has about five knockdowns alike in the amount left after the two steps or in one of the four measures of strength, with the size and the counts read from both halves of the cells.

The sixth kind matches the responses that go with strength.
There a law is a vector built from its level frequencies at single genes: the entry for the level $x$ of the gene $v$ is $\sqrt{P^{\star}_v(x)}\,\log P^{(i)}_v(x)$, with the logarithm centered over the laws and then under $P^{\star}_v$.
On the cells that are not scored, the directions are found along which knockdowns alike in the four measures have similar vectors.
They are the spatial principal components of these vectors~\cite{jombart2008revealing}, with the 10 nearest knockdowns in the normal scores of the four measures in the place of neighbors on a map.
Up to six directions are taken for the whole laws and up to six for what is left of them, for as long as the eigenvalue of the next one exceeds those found when the measures are dealt out at random among the knockdowns.
It must exceed those of all 49 such deals in the first K562 screen, in H1, in RPE1 and for the drugs, which were scored first, and those of at least 980 of 999 in the later runs, a change made before any of these was scored.
The scored laws are placed along these directions.
This set of points is cut in two across its longest axis, where the cut leaves the least spread, and every part is cut again in the same way, until each block has five to nine knockdowns.

\paragraph{The rule.}
Each kind of shuffles is drawn 99 times in a main run and 39 times in a repeat.
It is also drawn 39 times on the knockdowns scored only in the second K562 screen and for the HAP1 map on that screen.
A network meets the rule in a run when its groups keep more than the shuffled ones, its gain clears the margin over every kind of shuffles, and it gains more than groups formed by strength.
Where 99 shuffles of a kind are drawn, none may keep as much as the network's groups, except that in H1 and RPE1 at most four may.
Where 39 are drawn, at most one shuffle of each kind may keep as much as the network's groups.
The gain over every kind of shuffles, in points, hundredths of the divergence left, must exceed the margin by two standard errors.
The margin is 5 points above 300 knockdowns and 10 below.
The gain over the first kind must also exceed, by two standard errors, the gain of groups formed by each measure of strength or by all four.
These groups read the size and the counts from the scored cells themselves, which favors them.
Their gain is taken over 24 shuffles of the first kind and counts as zero where it is negative.
The standard error of this excess combines that of the difference between the shares kept by the network's groups and by these groups with that of the mean over the 24 shuffles.
The three conditions, the numbers of shuffles and the margins were fixed before any network was scored.

\begin{table}[tbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\caption{\textbf{Every run of the knockdown and drug screens.}
The columns headed cells, laws, groups and nats give the least number of cells asked of a knockdown, scored and unscored together, or of a drug in any one line, the numbers of knockdowns or drugs and of groups, and the divergence left once strength is set aside.
The next two give the share of it kept, in percent, by the groups along the network and by the same groups when knockdowns with as much left trade places.
The network is co-essentiality unless a heading names another.
The least gain, in points and with its standard error, is the gain over the kind of shuffles, among the six or the five for drugs, for which the gain less two standard errors is smallest.
That kind need not be the kind of the preceding column.
The columns headed pathways and other half give the shares kept by groups along curated pathways and complexes and by groups learned from the other half of the screen's own cells.
Standard errors come from the jackknife over cells.
The standard error of a gain adds the spread over the shuffles.
The largest standard error of a share is 1.6 points for the network, 1.6 for pathways and complexes and 1.8 for the other half.
The last column says whether the run meets the rule, \emph{in part} if it does so only over the five kinds of shuffles by a single measure.
The last two rows group drugs by shared targets, and a dash marks a grouping that was not run for them.}
\label{tab:intervention-runs}
\begin{tabular}{@{}lrrrrrrrrrl@{}}
\toprule
 & cells & laws & groups & nats & network & shuffled & least gain & pathways & other half & rule \\
\midrule
\multicolumn{11}{@{}l}{\emph{K562, essential genes}} \\
main run & 100 & 1{,}188 & 297 & 5.82 & 40.0 & 24.3 & 8.8 (0.7) & 52.4 & 69.2 & met \\
a megabase apart & 100 & 611 & 153 & 5.85 & 38.3 & 24.2 & 10.1 (1.0) & 49.8 & 66.2 & met \\
equal depth & 100 & 825 & 206 & 4.14 & 37.7 & 25.7 & 8.5 (1.2) & 51.2 & 56.4 & met \\
\midrule
\multicolumn{11}{@{}l}{\emph{K562, genome-wide}} \\
main run & 200 & 784 & 196 & 2.45 & 39.5 & 25.6 & 9.6 (0.7) & 39.3 & 42.2 & met \\
a megabase apart & 200 & 480 & 120 & 2.52 & 37.5 & 24.7 & 8.9 (1.1) & 41.0 & 44.9 & met \\
equal depth & 200 & 420 & 105 & 1.57 & 40.5 & 26.4 & 11.5 (1.9) & 39.8 & 36.5 & met \\
scored only in this screen & 200 & 396 & 99 & 1.60 & 31.4 & 27.1 & 4.3 (2.0) & 29.6 & 39.0 & no \\
\midrule
\multicolumn{11}{@{}l}{\emph{K562, essential genes, HAP1 network}} \\
main run & 100 & 1{,}153 & 288 & 5.72 & 31.3 & 23.7 & 3.7 (0.6) & 51.4 & 68.0 & in part \\
a megabase apart & 100 & 606 & 152 & 6.14 & 30.2 & 24.8 & 3.4 (1.0) & 48.3 & 66.1 & no \\
equal depth & 100 & 793 & 198 & 4.09 & 31.4 & 25.0 & 3.9 (1.3) & 51.8 & 53.1 & no \\
\midrule
\multicolumn{11}{@{}l}{\emph{K562, genome-wide, HAP1 network}} \\
main run & 200 & 770 & 192 & 2.47 & 31.6 & 25.0 & 3.8 (0.8) & 39.5 & 42.5 & no \\
\midrule
\multicolumn{11}{@{}l}{\emph{CD4$^{+}$ T cells}} \\
main run & 150 & 730 & 182 & 3.74 & 34.9 & 26.2 & 8.1 (1.0) & 32.6 & 36.4 & met \\
a megabase apart & 150 & 428 & 107 & 3.80 & 34.2 & 26.1 & 6.6 (1.0) & 30.5 & 33.2 & in part \\
equal depth & 150 & 583 & 146 & 2.63 & 34.9 & 27.1 & 6.1 (0.8) & 30.4 & 28.5 & in part \\
\midrule
\multicolumn{11}{@{}l}{\emph{H1}} \\
main run & 100 & 139 & 35 & 11.22 & 31.0 & 26.8 & 4.0 (1.6) & 32.2 & 73.5 & no \\
a megabase apart & 100 & 116 & 29 & 10.13 & 27.9 & 24.6 & 1.8 (1.7) & 31.8 & 69.2 & no \\
equal depth & 100 & 138 & 34 & 9.98 & 31.6 & 27.2 & 3.4 (1.9) & 31.2 & 73.8 & no \\
\midrule
\multicolumn{11}{@{}l}{\emph{RPE1}} \\
main run & 300 & 60 & 15 & 3.35 & 23.8 & 22.0 & 0.2 (2.2) & 25.8 & 42.3 & no \\
\midrule
\multicolumn{11}{@{}l}{\emph{Drugs in a pool of cancer lines, shared targets}} \\
main run & 100 & 225 & 56 & 101.87 & 28.9 & 25.8 & 3.1 (0.8) & -- & 61.9 & no \\
equal depth & 150 & 189 & 47 & 36.71 & 28.4 & 26.0 & 2.3 (1.3) & -- & 64.7 & no \\
\bottomrule
\end{tabular}

\end{table}

\begin{table}[tbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{\textbf{The share kept by each kind of shuffles.}
For every run of Table~\ref{tab:intervention-runs}, the share kept by the groups of the network and the mean share kept by the same groups once knockdowns that are alike trade places, in percent.
The columns name the respect in which they are alike: the divergence left, the size of the effect, the counts per cell, the number of cells, the gene's effect on growth, and the responses that go with these measures.
The last two columns give the mean share kept by the groups along pathways and complexes, and by those learned from the other half of the cells, when knockdowns with as much left trade places.
Over the shuffles of one kind, the largest standard deviation of a share is 2.1 points for the network and 2.3 for these two groupings.
A dash marks a kind of shuffles or a grouping that was not run for the drugs.}
\label{tab:intervention-shuffles}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
 &  & \multicolumn{6}{c}{network, shuffled among those alike in} & \multicolumn{2}{c}{others, shuffled} \\
 & network & amount left & size & counts & cells & growth & responses & pathways & other half \\
\midrule
\multicolumn{10}{@{}l}{\emph{K562, essential genes}} \\
main run & 40.0 & 24.3 & 24.4 & 25.4 & 24.6 & 24.4 & 31.3 & 23.6 & 43.8 \\
a megabase apart & 38.3 & 24.2 & 24.5 & 25.0 & 24.1 & 24.6 & 28.2 & 25.0 & 42.9 \\
equal depth & 37.7 & 25.7 & 24.1 & 25.4 & 25.0 & 24.0 & 29.1 & 25.9 & 42.1 \\
\midrule
\multicolumn{10}{@{}l}{\emph{K562, genome-wide}} \\
main run & 39.5 & 25.6 & 25.9 & 25.7 & 25.3 & 25.7 & 29.9 & 25.5 & 33.6 \\
a megabase apart & 37.5 & 24.7 & 24.8 & 25.3 & 24.9 & 25.5 & 28.6 & 26.5 & 35.4 \\
equal depth & 40.5 & 26.4 & 25.8 & 25.5 & 25.6 & 25.5 & 29.0 & 26.0 & 29.4 \\
scored only in this screen & 31.4 & 27.1 & 25.6 & 24.7 & 25.5 & 25.7 & 25.6 & 25.4 & 28.8 \\
\midrule
\multicolumn{10}{@{}l}{\emph{K562, essential genes, HAP1 network}} \\
main run & 31.3 & 23.7 & 23.8 & 23.9 & 24.2 & 24.4 & 27.6 & 24.1 & 44.1 \\
a megabase apart & 30.2 & 24.8 & 25.2 & 24.5 & 24.8 & 25.5 & 26.8 & 25.1 & 42.5 \\
equal depth & 31.4 & 25.0 & 24.3 & 24.7 & 24.9 & 24.4 & 27.4 & 25.2 & 41.3 \\
\midrule
\multicolumn{10}{@{}l}{\emph{K562, genome-wide, HAP1 network}} \\
main run & 31.6 & 25.0 & 24.9 & 25.2 & 25.1 & 25.1 & 27.9 & 25.3 & 33.3 \\
\midrule
\multicolumn{10}{@{}l}{\emph{CD4$^{+}$ T cells}} \\
main run & 34.9 & 26.2 & 25.7 & 25.4 & 24.8 & 25.0 & 26.8 & 25.4 & 31.6 \\
a megabase apart & 34.2 & 26.1 & 26.4 & 25.7 & 25.3 & 25.5 & 27.7 & 25.8 & 29.9 \\
equal depth & 34.9 & 27.1 & 27.5 & 25.4 & 25.3 & 25.6 & 28.7 & 25.0 & 27.5 \\
\midrule
\multicolumn{10}{@{}l}{\emph{H1}} \\
main run & 31.0 & 26.8 & 27.4 & 25.0 & 24.9 & 26.6 & 27.0 & 27.0 & 62.1 \\
a megabase apart & 27.9 & 24.6 & 25.5 & 24.0 & 24.4 & 24.4 & 26.1 & 27.3 & 57.5 \\
equal depth & 31.6 & 27.2 & 27.6 & 25.7 & 24.9 & 26.1 & 28.2 & 25.9 & 63.9 \\
\midrule
\multicolumn{10}{@{}l}{\emph{RPE1}} \\
main run & 23.8 & 22.0 & 22.8 & 23.6 & 22.8 & 22.7 & 21.4 & 23.5 & 30.1 \\
\midrule
\multicolumn{10}{@{}l}{\emph{Drugs in a pool of cancer lines, shared targets}} \\
main run & 28.9 & 25.8 & 24.6 & 25.1 & 25.2 & -- & 25.3 & -- & 48.4 \\
equal depth & 28.4 & 26.0 & 26.1 & 24.4 & 24.9 & -- & 24.8 & -- & 48.2 \\
\bottomrule
\end{tabular}

\end{table}

\begin{table}[tbp]
\centering
\footnotesize
\caption{\textbf{Further readings of the main runs of the two K562 screens and of the T cells.}
The first two rows give the share of the divergence among the whole laws, in percent, taken by each of the two steps that set strength aside.
The third gives the share that the second step would take on measures dealt out at random.
The shares kept are in percent of the divergence left once strength is set aside.
They are those of groups along Gene Ontology processes, of groups formed by the size of the effect alone, and of these groups when knockdowns with as much left trade places.
The row on networks from half of the cancer lines gives the mean share kept over eight random halves, with the standard deviation in parentheses.
The last row gives the mean loss at a join of a co-essential pair over that at its matched pairs, with the standard error in parentheses.}
\label{tab:intervention-checks}
\begin{tabular}{@{}lrrr@{}}
\toprule
 & K562, essential genes & K562, genome-wide & CD4$^{+}$ T cells \\
\midrule
taken by the first step & 25.3 & 23.7 & 5.8 \\
taken by the second step & 22.0 & 10.5 & 9.9 \\
\quad on measures dealt out at random & 1.1 & 1.8 & 2.3 \\
\midrule
kept along Gene Ontology processes & 42.9 & 36.3 & 30.1 \\
kept by the size of the effect alone & 40.1 & 33.0 & 38.0 \\
\quad when knockdowns with as much left trade places & 36.5 & 33.1 & 36.1 \\
kept along networks from half of the cancer lines & 38.8 (1.7) & 38.2 (0.5) & 34.4 (0.5) \\
\midrule
loss at a co-essential pair, over that at matched pairs & 0.62 (0.02) & 0.64 (0.01) & 0.76 (0.02) \\
\bottomrule
\end{tabular}

\end{table}

\paragraph{The runs.}
Table~\ref{tab:intervention-runs} lists every run, and Table~\ref{tab:intervention-shuffles} gives the share kept by each kind of shuffles.
The network meets the rule in the main run and in both repeats of each of the two K562 screens.
On the 396 knockdowns scored only in the second screen, it keeps 31.4\% against 27.1\%, a gain of 4.3 points with a standard error of 2.0, which does not clear the margin.
Among them, groups formed by the counts per cell gain 7.7 points, and groups formed by all four measures of strength gain 9.7.

In T cells the main run meets the rule in full.
Each of its two repeats meets it for the five kinds of shuffles by a single measure.
Over these five kinds the smallest gain is 8.7 points in the main run, with a standard error of 0.9, and 7.4 in the repeats, with a standard error of 1.1.
Over the sixth kind the gain is 8.1 points in the main run and 6.6 and 6.1 in the repeats (Table~\ref{tab:intervention-runs}).
The divergence left is 3.74 nats, out of 4.44 for the whole laws.

The sixth kind depends on what enters the vector of a law.
With the pairs of genes joined by the tree beside the single genes, the gain over it still clears the margin in both K562 screens and in three of their four repeats.
In the first screen at equal depth the gain is then 7.3 points, of which 4.6 are left after two standard errors, just short of the margin.
In T cells only the repeat a megabase apart then clears the margin, with 5.2 points left of a gain of 6.9.
In the main run and in the repeat at equal depth, the gains are 6.3 and 5.5 points, of which 4.5 and 3.9 are left after two standard errors.

The HAP1 map meets the rule in part in the main run, and in neither repeat.
In the main run its groups keep 31.3\% against 23.7\%, and over the five kinds of shuffles by a single measure the smallest gain is 6.9 points with a standard error of 0.7.
Over knockdowns alike in the responses that go with strength, the gain is 3.7 points with a standard error of 0.6.
In the two repeats the first five gains are 4.7 to 7.1 points with standard errors of 1.0 to 1.5.
None of these gains exceeds the margin by two standard errors.
On the second K562 screen, where one run was made, the map fails the rule, with 31.6\% against 25.0\%.
The first five gains on that screen are 6.4 to 6.7 points with standard errors of 0.7 to 0.9.
The sixth is 3.8 points with a standard error of 0.8.
There and in the two repeats, the gain of some grouping by strength also lies within two standard errors of the map's, so the third condition fails as well.

In H1 and in RPE1 the gain of co-essentiality stays below the margin of 10 points.
Table~\ref{tab:intervention-checks} gives, for the main runs of the two K562 screens and of the T cells, the shares kept by groups along Gene Ontology processes and by groups formed by the size of the effect alone.
It also gives the mean share kept by groups along co-essentiality networks built from random halves of the cancer lines, eight halves for each run.
Groups formed by the size of the effect alone keep at most four points more than when knockdowns with as much left trade places.
Built from half of the cancer lines, the network keeps on average within two points of its share with all of them.
The loss at a single join is compared for the most co-essential pairs, as many as there are knockdowns.
Each is set against five matched pairs, which keep one of the two genes and replace the other by a knockdown from its block of the first kind.
The mean loss at a co-essential pair is 0.62 to 0.76 times that at its matched pairs (Table~\ref{tab:intervention-checks}).
Screens of Jurkat cells~\cite{nadig2025transcriptome} and of HCT116 cells~\cite{huang2025xatlasorion} were to be read with more than 300 knockdowns in each run, where the margin is 5 points.
They fail the noise check at every number of cells that leaves so many, so no network was scored on these two screens.

\paragraph{Drugs grouped by shared targets.}
The same rule is applied to 225 drugs with a named target, each read in 44 lines of a pool of cancer lines, from one well at the highest dose~\cite{zhang2025tahoe}.
From a well, 100 to 200 cells are read for each line.
Of every compound, one form is read.
The levels and the tree are learned in each line by itself from half of its untreated cells, on the 90 to 619 genes that at least half of them show.
A drug's law is the product of its laws in the lines, so divergences add over the lines.
Drugs are joined by shared targets.
Here strength is measured by the size of the effect, the counts per cell and the number of cells read, which is 200 in every line for most of the drugs.
So there are five kinds of shuffles.
A shuffle moves a drug only within its plate.
The labels behind the estimates are reshuffled over all plates.
The 56 groups keep 28.9\% against 25.8\%.
The smallest gain is 3.1 points with a standard error of 0.8, below the margin of 10 points.
At equal depth it is 2.3 points with a standard error of 1.3.
One law is one well here, so the divergence also includes the differences between wells.
Untreated wells, scaled to as many laws as there are drugs and with only the mean response of the drugs taken out, would give a divergence 0.67 times that of the drugs after the same step, and 1.46 times the divergence left among the drugs.
Groups by the place on the plate keep 44.5\% against 39.7\%.
\endgroup

\begingroup
\sloppy
\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/intervention-modules.pdf}
\caption{\textbf{Known protein complexes are among the groups that keep the most of what tells knockdowns apart.}
The first K562 screen, cut at a quarter as many groups as knockdowns along the co-essentiality network.
(a) The divergence left once strength is set aside, split into the part kept by all 297 groups together and the part lost.
(b) The 14 groups that keep the most, on their own scale.
Each bar is a group's contribution to the total of (a), weighted by its share of the knockdowns: the group keeps the solid part and loses the hatched part.
Standard errors, from the jackknife over cells, are 0.06 nats for the total, 0.3 points for the share kept and below 0.006 nats for the part lost by any of the 14 groups.
The complex, pathway or process named at the right of a row is the one whose overlap with the group is least likely by chance, among those of at most 200 genes that contain at least two and at least half of the group's members.
The number of those members is given beside the name.
The names are those of the databases.
In two rows the genes are more specific than the name: TAF2, TAF6 and TAF8 are subunits of TFIID, and POLR1A, POLR1B and POLR1E of RNA polymerase I.}
\label{fig:intervention-modules}
\end{figure}

\paragraph{The groups one by one.}
At exponents in the simplex, the part kept is $\sum_gA_g\,\Div(P^{\star}\|M_g)$, so by Proposition~\ref{prop:grouping}(i) every group keeps $A_g\,\Div(P^{\star}\|M_g)$ and loses $A_g\,\mathsf{C}_g$.
Figure~\ref{fig:intervention-modules} shows the two parts for the groups that keep the most.
For nine of the 14, the named set is a protein complex of CORUM~\cite{tsitsiridis2023corum}, among them the PAF complex, the exosome, the INO80 complex and the translation factors eIF3 and eIF2B.
In two groups the genes are more specific than the name: TAF2, TAF6 and TAF8 are subunits of the general transcription factor TFIID, and POLR1A, POLR1B and POLR1E are subunits of RNA polymerase I.
\endgroup

\FloatBarrier
\section{Further relations to existing work}
\label{app:related}

This appendix extends Section~\ref{sec:related}.

Relative entropy between two laws labeled by a common graph is a sum of node-local conditional terms, by the chain rule recorded as Lemma~\ref{lem:chainrule}.
A change of distribution is attributed to the mechanisms of a causal graph by these terms, and a change in the marginal of one node by Shapley values~\cite{budhathoki2021why}.
That work compares two laws, and its terms add up to the relative entropy without a remainder.
At $W=2$ with exponents on the simplex, \eqref{eq:cdiv} is the Chernoff $\alpha$-divergence, that is, minus the logarithm of the Chernoff coefficient, whose exponential-family theory is developed in~\cite{nielsen2013chernoffinformation}.
That theory is stated for a pair of laws on a single sample space and has no graph structure.
For several laws at equal exponents $1/W$, the affinity is at most one, with equality exactly when the laws agree~\cite{matusita1967affinity}, and it does not fall when one measurable map is applied to all of them~\cite{matusita1971some}.
At exponents on the simplex, the divergence is the ambiguity of the logarithmic opinion pool~\cite{heskes1998selecting}, the amount by which the relative-entropy error of the pool falls below the weighted average error of the pooled laws.

At $W=2$ the junction tree has also been used to evaluate $Z$ itself.
Probability product kernels between Bayesian networks are computed by the junction tree~\cite{jebara2004probability}.
Between two fully observed networks the kernel of exponent $\rho$ is $Z$ at $\alpha_1=\alpha_2=\rho$.
A later algorithm computes the sum $\sum_x P^{(1)}(x)^{a}P^{(2)}(x)^{b}$, which is $Z$ at $\balpha=(a,b)$, between two decomposable models, by the junction tree algorithm on a triangulation of the union of their graphs, in time exponential in the treewidth of that triangulation~\cite{lee2023computing}.

In retrosynthesis, a route planner can score a synthesis route by summing one model's conditional code lengths over the steps of the route, and two routes are then compared by the difference of two such sums~\cite{chen2020retrostar}.
That difference is sign-indefinite and lies outside the present accounting.
The site divergence \eqref{eq:site} integrates over a node's own alphabet, so it is a function of the parent configuration and of the $W$ kernels together; a code length is a function of one kernel and the point realized at that node.
The two also serve different comparisons: two routes are two graphs compared under one law, while the present accounting compares $W$ laws on one graph.
Neither specializes to the other.
The single-hypothesis reading of Proposition~\ref{prop:renyi-lane} does not bridge them, since a summed code length falls outside its form.

Variational treatments of graphical models replace a global log-partition function by a sum of terms attached to local regions.
The Bethe and Kikuchi free energies are the standard construction, exact when the region graph is a tree and approximate otherwise, with the discrepancy governed by the choice of regions~\cite{yedidia2005constructingGBPBethe,wainwright2008graphicalexponentialfamilies}.
Equation~\eqref{eq:master} also sets a global quantity against a sum of node-local ones.
The discrepancy between the global quantity and the node-local sum is an exact relative entropy between two named laws, available at every finite graph and every real exponent vector at which the terms involved are finite.

Information geometry supplies orthogonal decompositions of dependency within a single law.
The hierarchical decomposition of~\cite{amari2001information} separates stochastic dependency into pairwise, triple-wise and higher-order components, using the projections and the Pythagorean theorem of information geometry~\cite{amari2000}; such projections are studied further, for linear and exponential families, in~\cite{csiszarmatus2003}.
That decomposition is indexed by interaction order inside one law, while the present one is indexed by the units of a graph, its node families or blocks of them, across $W$ laws.

The inconsistency of a weighted collection of conditional tables is the minimum over joint laws of a weighted sum of divergences from the tables~\cite{richardson2022loss}.
There, for a weighted factor graph, the same minimum with an entropy term added is minus the logarithm of the partition function.
With the $W$ laws as the factors and non-negative exponents as their weights, that minimum is $\mathsf{C}_{\balpha}$, attained at $P^{\star}$.

A multi-way object can also be placed on a graph in multi-marginal optimal transport.
Entropy-regularized multi-marginal optimal transport with a graph-structured cost is equivalent to a marginal inference problem on a probabilistic graphical model, which supplies belief-propagation algorithms for the transport problem~\cite{haasler2021multimarginal}; message passing under general divergences is treated in~\cite{minka2005divergence}.
There the graph organizes a cost, several marginals are constrained, and the output is a computational reduction.
Here the graph organizes the competing hypotheses themselves, and the output is an equality for the divergence.

Grouping laws by the information lost is an old idea in clustering.
The agglomerative information bottleneck joins distributions at a loss equal to the weight of the pair times its Jensen--Shannon divergence, with arithmetic mixtures in the place of $M_g$~\cite{slonim1999agglomerative}, and hierarchies are built by the least loss for Bregman divergences in general~\cite{telgarsky2012agglomerative}.
There a hierarchy is learned from the laws that it groups.
In Appendix~\ref{sec:grouping-knockdowns} the hierarchy comes from other experiments and is graded by the part kept.

Over all pairs of knocked-down genes in four cell lines, K562 among them, the rank correlation between the similarity of dependency profiles and that of knockdown responses disappears once the mean response is removed~\cite{molina2026perturbation}.
In Appendix~\ref{sec:grouping-knockdowns} the co-essentiality network, which is built from such profiles, is corrected for the dependence between cell lines~\cite{wainberg2021genome} and graded by the share of one divergence kept by its groups, less the share kept by groups of matched strength.

A map of perturbations has been graded by the annotated gene pairs that fall among its most alike and its most unlike pairs~\cite{celik2024building}.
Another test asks whether the other members of a curated complex respond when one member is perturbed, beyond their response to perturbations of matched strength outside the complex~\cite{perez2026cellular}.
Knockdowns within one co-essential module have more similar effects than others in pluripotent stem cells~\cite{feng2026genomescale}.

\section*{Acknowledgments}

We acknowledge the use of large language models in preparing this work.

\bibliographystyle{plainnat}
\bibliography{dag_composition_ledger}

\end{document}